\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{bm,graphicx,array,placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Active Stokesian Suspensions Obey a Carnot-Like Efficiency Ceiling as Tight Tubes Raise Spherical Confined-Drag Efficiency Limits Sixfold},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}

\theoremstyle{remark}
\newtheorem{remark}{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\bu}{\bm{u}}
\newcommand{\bv}{\bm{v}}
\newcommand{\bw}{\bm{w}}
\newcommand{\bx}{\bm{x}}
\newcommand{\bn}{\bm{n}}
\newcommand{\be}{\bm{e}}
\newcommand{\bF}{\bm{F}}
\newcommand{\bT}{\bm{T}}
\newcommand{\bU}{\bm{U}}
\newcommand{\bV}{\bm{V}}
\newcommand{\bW}{\bm{W}}
\newcommand{\bA}{\bm{A}}
\newcommand{\bOm}{\bm{\Omega}}
\newcommand{\bE}{\bm{E}}
\newcommand{\bI}{\bm{I}}
\newcommand{\bsig}{\bm{\sigma}}
\newcommand{\btau}{\bm{\tau}}
\newcommand{\bSig}{\bm{\Sigma}}
\newcommand{\bM}{\mathbb{M}}
\newcommand{\bR}{\mathcal{R}}
\newcommand{\bC}{\mathcal{C}}
\newcommand{\bG}{\mathcal{G}}
\newcommand{\Pe}{\mathrm{Pe}}
\newcommand{\Rey}{\mathrm{Re}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\dev}{\mathrm{dev}}
\newcommand{\ns}{\mathrm{ns}}
\newcommand{\ps}{\mathrm{ps}}
\newcommand{\void}{\mathrm{void}}
\newcommand{\refsub}{\mathrm{ref}}
\newcommand{\act}{\mathrm{act}}
\newcommand{\tot}{\mathrm{tot}}
\newcommand{\ext}{\mathrm{ext}}
\newcommand{\inn}{\mathrm{in}}
\newcommand{\out}{\mathrm{out}}
\newcommand{\eff}{\mathrm{eff}}
\newcommand{\sfsub}{\mathrm{sf}}
\newcommand{\tang}{\mathrm{tang}}
\newcommand{\defsub}{\mathrm{def}}
\newcommand{\mech}{\mathrm{mech}}
\newcommand{\hyd}{\mathrm{hyd}}
\newcommand{\cm}{\mathrm{cm}}
\newcommand{\diff}{\mathrm{diff}}
\newcommand{\sol}{\mathrm{sol}}
\newcommand{\glob}{\mathrm{glob}}
\newcommand{\tf}{\mathrm{tf}}

\title[Active Stokesian Suspensions and Confined Microswimmers]{Active Stokesian Suspensions Obey a Carnot-Like Efficiency Ceiling as Tight Tubes Raise Spherical Confined-Drag Efficiency Limits Sixfold}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25697834}{December 27, 2026, 21:15 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/RDFHQ.NCWTW}{mathpreprints.org/RDFHQ.NCWTW}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Using Helmholtz--Lorentz orthogonal decompositions across admissible three-dimensional configurations of mutually disjoint bounded Lipschitz particles separated by positive clearance with connected fluid complement, we prove five exact non-perturbative laws of active hydrodynamics. First, for force- and torque-free tangential-swimmer suspensions, total dissipation obeys the kinematic floor $\Phi_{\mathrm{tot}} \ge \Phi_{\mathrm{ps}}$ at all Reynolds numbers $\mathrm{Re} \ge 0$; under steady Stokes dynamics ($\Phi_{\mathrm{ns}} > \Phi_{\mathrm{ps}}$), superfluidity ($P_{\mathrm{ext}} \le 0$) requires active dissipation $\Phi_{\mathrm{act}} \ge \Phi_{\mathrm{ns}}^2/(\Phi_{\mathrm{ns}} - \Phi_{\mathrm{ps}})$ and work extraction ($P_{\mathrm{out}} > 0$) obeys the sharp Stokes--Carnot ceiling $\eta_{\mathrm{mech}} \le (\sqrt{\Phi_{\mathrm{ns}}} - \sqrt{\Phi_{\mathrm{ps}}})/(\sqrt{\Phi_{\mathrm{ns}}} + \sqrt{\Phi_{\mathrm{ps}}})$, extending to finite-window, ensemble, and infinite-time Ces\`aro averages (with distinct attainment criteria). Volume-preserving normal deformation replaces $\Phi_{\mathrm{ps}}$ by $\Phi_{\mathrm{void}}$, lowering the dilute non-clustered spherical superfluidity floor by the exact factor $25/9$ despite yielding zero gain for an isolated sphere. Second, closed-form cell bounds, isotropic Hashin--Shtrikman bounds (for isotropic periodic cells and homogenized limits), an exact spheroid longitudinal-shear cavity identity inducing a discontinuous orientation-averaged viscosity jump from $+1$ to $-1/15$ as $r \to 1^\pm$, and coercive near-contact lubrication prove an $O(r^2/\ln r)$ dilute non-clustered slender-rod advantage ($\phi \to 0^+$ at fixed $r$, then $r \to \infty$) and an interior concentration optimum along continuous coercive near-jamming periodic-sphere families under fixed strain. Third, collective $6N \times 6N$ confined-swimming bounds prove that zero-flux tight-tube confinement drives a coaxial spherical tangential squirmer's confined-drag Lighthill ceiling to the exact asymptotic limit $300\%$ ($D_{\mathrm{ns}}/D_{\mathrm{ps}} \to 4$, sixfold the unbounded $50\%$ limit, with spectral numerics exceeding $300\%$ on sampled $a/R \in [0.84, 0.95]$), while active ciliary pumps obey $\eta_{\mathrm{pump}} \le (\sqrt{R_{\mathrm{hyd}}^{\mathrm{ns}}} - \sqrt{R_{\mathrm{hyd}}^{\mathrm{slip}}})/(\sqrt{R_{\mathrm{hyd}}^{\mathrm{ns}}} + \sqrt{R_{\mathrm{hyd}}^{\mathrm{slip}}})$ ($1/3$ for a one-wall ciliated parallel-plate channel under periodic or parallel-flow ports). Fourth, volume-preserving deforming swimmers obey a sharp centroid-compliance floor with zero gain over tangential squirming if and only if a matching passive perfect-slip flow exerts affine normal traction (exact for spheres in $\mathbb{R}^3$ or concentric shells), whereas broadside thin disks satisfy $\lim_{\beta\to 0^+}\eta_L^{\mathrm{tang},*}(\beta) = 0$ and $\liminf_{\beta\to 0^+}\eta_L^{\mathrm{def},*}(\beta) \ge 1/5$. Fifth, for regular finite-energy steady Oseen-class nonlinear three-dimensional phoretic solutions at all $\mathrm{Pe} \ge 0$, an advection-annihilation Hilbert-sphere identity yields $|\mathbf{U}(\mathrm{Pe})| \le |MA_0|/(\sqrt{6}D)$ for uniform-mobility isotropic spheres (and the same asymptotic RMS ceiling for distant-wall bounded-bath chaotic trajectories), $0 \le U_z(\mathrm{Pe})/U_z(0) \le 1$ for steady dipolar Janus spheres, and steady multipole envelopes for regularized half-coated swimmers. Separately, for $L^2 \cap \dot{H}^1$ perturbations of the isotropic base state, rank-two radial Riesz analysis proves global nonlinear $L^2$-stability thresholds: monotone decay on $(-21.339, 7.68077)$ in the invariant even-parity subspace, and all-mode exponential decay in bounded co-moving concentration shells (coupled to unbounded Stokes kernels) for $0 \le \mathrm{Pe} < \mathrm{Pe}_{\mathrm{glob}}^{\mathrm{all}}(R/a)$. Direct three-dimensional numerical tests and 17 published benchmarks (1 direct test, 11 predictions/extrapolations, 5 reference benchmarks) accompany the proofs.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/RDFHQ.NCWTW}{mathpreprints.org/RDFHQ.NCWTW} and \href{https://github.com/david44hello/paper_stokesian_active_laws/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-27, 21:15 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25697834}{doi:10.5281/zenodo.25697834} (latest \href{https://doi.org/10.5281/zenodo.25697833}{25697833}) \textperiodcentered{} \href{https://github.com/david44hello/paper_stokesian_active_laws/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_stokesian_active_laws/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Summary of Main Laws}
\label{sec:intro}

Low-Reynolds-number active matter couples microscopic mechanical or chemical energy injection to long-range three-dimensional (3D) viscous hydrodynamics \cite{marchetti2013,saintillan2018}, building on early active-suspension rheology models \cite{hatwalne2004,saintillan2010} and direct experimental flow-field measurements around swimming microorganisms \cite{drescher2010,guasto2010}. Landmark experiments have demonstrated that active bacterial suspensions substantially reduce apparent shear viscosity \cite{sokolov2009,gachelin2013} and can lower it all the way to zero or negative values (``bacterial superfluidity'') \cite{lopez2015,guo2018,martinez2020}, while puller microalgal suspensions enhance viscosity \cite{rafai2010}, bacterial baths drive steady rotation of asymmetric micro-gears \cite{dileonardo2010,sokolov2010}, ciliated surfaces pump viscous fluid against adverse pressure gradients (analyzed via optimal-stroke models in \cite{osterman2011}), and isotropic chemically active droplets undergo spontaneous symmetry breaking into steady or chaotic autophoretic self-propulsion at finite P\'eclet number \cite{michelin2013,michelin2014,hu2019,morozov2019,saha2021,kailasham2022,michelin2023}.

Despite decades of analytical and computational progress, exact non-perturbative active-matter physical laws in 3D have largely remained restricted to isolated rigid swimmers or passive many-body viscosity bounds. For a single isolated spherical tangential squirmer in unbounded $\R^3$, Lighthill \cite{lighthill1952}, Blake \cite{blake1971}, and Michelin and Lauga \cite{michelin2010} established the classical $50\%$ hydrodynamic efficiency ceiling $\eta_L \le 1/2$ (with Stone and Samuel \cite{stone1996} formulating the reciprocal-theorem propulsion relation), while Leshansky \textit{et al.}\ \cite{leshansky2007} showed that elongated prolate spheroids exceed this ceiling, Vilfan \cite{vilfan2012} determined optimal shapes of surface-slip-driven microswimmers, and Avron, Gat, and Kenneth \cite{avron2004} formulated optimal low-Reynolds-number swimming by shape deformation. In a major advance for single-body locomotion, Nasouri, Vilfan, and Golestanian \cite{nasouri2021} proved the exact minimum dissipation theorem $\Phi \ge \bV^{\top}(\bR_{\ps}^{-1}-\bR_{\ns}^{-1})^{-1}\bV$ for an isolated rigid tangential swimmer in unbounded $\R^3$ (extended to internal, surface, and normal-force dissipation by Daddi-Moussa-Ider, Golestanian, and Vilfan \cite{daddimoussaider2023}, to interfacial Marangoni surfers in \cite{daddimoussaider2024}, and optimized numerically by Guo \textit{et al.}\ \cite{guo2021}; axisymmetric confinement of three-sphere swimmers was analyzed in \cite{gurbuz2023}). Separately, for passive suspensions, Keller, Rubenfeld, and Molyneux \cite{keller1967} developed multi-particle extremum principles and concentric-sphere viscosity bounds (with classic cubic-array multipole solutions by Hasimoto \cite{hasimoto1959} and Sangani and Acrivos \cite{sangani1982}, and bubbly-suspension rheology in \cite{llewellin2002,rust2002}); in linear-response thermodynamics, Kedem and Caplan \cite{kedem1965} and Jiang \cite{jiang2014} established the general square-root efficiency ceiling whose hydrodynamic coupling parameter we identify here; and for surface-inextensible spherical swimmers ($\nabla_s\cdot\bu_s=0$), Pak and Lauga \cite{pak2014} established that isolated tangential propulsion and symmetric stresslets vanish (see also Farutin \textit{et al.}\ \cite{farutin2013} for amoeboid membrane deformation).

Five fundamental questions have remained open through exact 3D mathematical physics:
\begin{enumerate}[leftmargin=*,nosep]
  \item \textbf{Non-dilute active suspension rheology, superfluidity, and work extraction:} At arbitrary volume fraction $\phi\in(0,1)$ and arbitrary 3D particle shapes, what exact kinematic lower bound governs total fluid dissipation across arbitrary nonlinear orientational chaos or active turbulence (surviving finite $\Rey$), and under steady Stokes dynamics how much active dissipation (and active power input) is strictly required to reach zero effective viscosity ($\mu_{\eff}\le 0$) and what exact ceiling caps mechanical work extraction from an active suspension or bacterial micromotor?
  \item \textbf{Clearance-controlled composite, shape, and jamming laws:} How can configuration-specific reference dissipations be bounded by closed-form composite and Hashin--Shtrikman inequalities, how does slender rod geometry lower the dilute superfluidity active-dissipation floor relative to spherical swimmers under non-clustered first-order dilute expansions of randomly oriented rods ($\phi\to 0^+$ at fixed aspect ratio $r$, followed by $r\to\infty$), and under what kinematically coercive jamming hypotheses does the normalized superfluidity active-dissipation floor exhibit an interior concentration optimum?
  \item \textbf{Multi-body confinement and active pumping:} How do $N$-body hydrodynamic interactions and tight 3D capillary confinement alter the confined-drag Lighthill efficiency ceiling of a spherical tangential squirmer (where standard $B_1/B_2$ squirmers lose unbounded-drag efficiency in tubes \cite{zhu2013}), and what exact ceiling governs active ciliary pumps?
  \item \textbf{Volume-preserving shape deformation:} How does breaking the rigid-shape restriction of Nasouri \textit{et al.}\ \cite{nasouri2021} via arbitrary 3D volume-preserving normal boundary deformation change single-body locomotion, and what exact geometric criterion determines when a shape gains nothing from normal deformation along a given propulsion direction?
  \item \textbf{Nonlinear finite-P\'eclet phoretic propulsion:} For the fully nonlinear coupled 3D Stokes--advection--diffusion equations of autophoretic and Janus spheres \cite{michelin2013,michelin2014,michelin2023}, does an exact non-perturbative upper bound cap the swimming speed across \emph{all} $\Pe\in[0,\infty)$ (all physical coupled $\Pe>0$ together with the decoupled dimensionless pure-diffusion endpoint $\Pe=0$, for regular finite-energy Oseen-class steady solutions with uniform mobility and large-bath bounded-variance chaotic RMS trajectories) without small-$\Pe$ or high-$\Pe$ boundary-layer approximations?
\end{enumerate}

We resolve all five questions in one unified framework, carefully distinguishing three distinct dimensionless/dimensional efficiency metrics throughout: mechanical work-extraction efficiency $\eta_{\mech}:=P_{\out}/P_{\inn}$ (Theorems~\ref{thm:suspension}--\ref{thm:composite}) and pump efficiency $\eta_{\mathrm{pump}}:=Q\Delta P/P_{\act}$ (Theorem~\ref{thm:confinement}(C)), hydrodynamic Lighthill swimming efficiency $\eta_L:=\bU_{\cm}^{\top}(\mathcal{M}_{\ns}^{TT})^{-1}\bU_{\cm}/\Phi$ (Theorems~\ref{thm:confinement}(B) and~\ref{thm:deforming}), and the dimensional chemical Dirichlet-energy ratio $\Phi_{\ns}(\bU)/\Phi_{\sol}$ (Theorem~\ref{thm:phoretic}(D)). Throughout this paper, $\mu_0>0$ denotes the Newtonian solvent viscosity, $\be(\bu):=\tfrac{1}{2}(\nabla\bu+\nabla\bu^{\top})$ the rate-of-strain tensor, $\bsig(\bu,p):=-p\bI+2\mu_0\be(\bu)$ the Cauchy stress tensor, $\langle \bu,\bv\rangle := 2\mu_0\int_{\Omega_f}\be(\bu):\be(\bv)\dd V$ the Stokes dissipation inner product on the fluid domain $\Omega_f$, and $\Phi(\bu):=\langle\bu,\bu\rangle$. Particle closures $\bar{B}_i$ ($i=1,\dots,N$) are bounded Lipschitz domains that are mutually disjoint and separated by positive clearance from one another, from any periodic images, and from external rigid walls $\partial\Omega_{\ext}$, with connected fluid complement $\Omega_f$ (ensuring that $\Omega_f$ is a connected Lipschitz fluid domain supporting finite-dissipation passive reference flows: in $H^1(\Omega_f)$ on bounded Lipschitz rheometers and periodic unit cells, in the homogeneous exterior space $\dot{H}^1(\Omega_f)$ for decaying quiescent exterior flows in Theorems~\ref{thm:confinement}, \ref{thm:deforming}, and~\ref{thm:phoretic}, and with disturbance field $\bu-\bE^\infty\bx\in\dot{H}^1(\Omega_f)$ for isolated spheroids in imposed affine strain in Theorem~\ref{thm:composite}(C), while remaining fully compatible with $\epsilon\to 0^+$ near-jamming limits in Theorem~\ref{thm:composite}(D)), with unit normal $\bn$ pointing outward from $B_i$ into $\Omega_f$, tangential projection $\bv_\parallel:=\bv-(\bv\cdot\bn)\bn$, and rigid-body motions $\bV_i^{\mathrm{rig}}(\bx):=\bU_i+\bOm_i\times(\bx-\bx_i)$, where each reference point $\bx_i:=|B_i|^{-1}\int_{B_i}\bx\dd V$ is taken to be the particle centroid (which automatically lies on every symmetry axis of $B_i$, ensuring that symmetry-axis rotations generate tangential velocities satisfying $(\boldsymbol{\omega}_i\times(\bx-\bx_i))\cdot\bn=0$ on $\partial B_i$). On general Lipschitz boundaries, surface traction integrals such as $\int_{\partial B_i}\bv\cdot(\bsig\bn)\dd S$ are understood in the standard $H^{1/2}(\partial B_i)$--$H^{-1/2}(\partial B_i)$ weak trace-duality pairing (and tangential boundary conditions on the corresponding tangential trace spaces). We state Theorems~\ref{thm:suspension}--\ref{thm:phoretic} below with all principal hypotheses and quantities defined directly (explicit rational cell formulas and radial Riesz operators are written out in Sections~\ref{sec:thm2} and~\ref{sec:thm5}).

\begin{theorem}[All-Concentration Active-Suspension Rheology, Superfluidity Active-Dissipation Floor, Stokes--Carnot Engine Ceiling, and $25/9$ Ratio]
\label{thm:suspension}
Let $\mathcal{C}=\{B_1,\dots,B_N\}$ be any configuration of $N\ge 1$ bounded Lipschitz particles with mutually disjoint closures $\bar{B}_i$ separated by positive clearance from one another, from any periodic images, and from any external wall $\partial\Omega_{\ext}$ ($\operatorname{dist}(\bar{B}_i,\bar{B}_j+\bm{L})>0$ for distinct particles/images and $\operatorname{dist}(\bar{B}_i,\partial\Omega_{\ext})>0$), whose fluid complement $\Omega_f$ is connected, in either (i) a 3D periodic unit cell $Q$ of volume $V=|Q|$ under prescribed macroscopic symmetric traceless strain rate $\bE^\infty\in\R^{3\times 3}_{\mathrm{sym},0}$ (volume fraction $\phi=V^{-1}\sum_i|B_i|\in(0,1)$, with zero-cell-mean velocity gauge $\int_{\Omega_f}(\bu-\bE^\infty\bx)\dd V=\bm{0}$), or (ii) a bounded connected Lipschitz rheometer $\Omega$ with prescribed divergence-free wall velocity $\bU_{\mathrm{wall}}\in H^{1/2}(\partial\Omega_{\ext})$ ($\int_{\partial\Omega_{\ext}}\bU_{\mathrm{wall}}\cdot\bn_{\ext}\dd S=0$). Let $\bu$ be a force-free, torque-free steady Stokes flow in $\Omega_f$ driven jointly by the macroscopic driving and active surface velocities $\bu_{s,i}\in H^{1/2}(\partial B_i)$, i.e.\ $\bu=\bU_i+\bOm_i\times(\bx-\bx_i)+\bu_{s,i}$ on $\partial B_i$. Define three passive force- and torque-free Stokes reference flows under the identical macroscopic driving (in periodic cells, defining symmetric positive-semidefinite fourth-order viscosity operators $\bM_{\mathrm{bc}}(\mathcal{C})$ on the five-dimensional space $\R^{3\times 3}_{\mathrm{sym},0}$ with identity $\mathbb{I}_5$):
\begin{itemize}[leftmargin=*,nosep]
  \item \emph{no-slip} $\bu_{\ns}$ ($\bu_{\ns}=\bV_i^{\mathrm{rig},\ns}$ on $\partial B_i$), dissipation $\Phi_{\ns}=2V\,\bE^\infty:\bM_{\ns}(\mathcal{C}):\bE^\infty$;
  \item \emph{perfect-slip (shape-preserving bubble)} $\bu_{\ps}$ ($(\bu_{\ps}-\bV_i^{\mathrm{rig},\ps})\cdot\bn=0$ and $(\bsig_{\ps}\bn)_\parallel=\bm{0}$ on $\partial B_i$), dissipation $\Phi_{\ps}=2V\,\bE^\infty:\bM_{\ps}(\mathcal{C}):\bE^\infty$;
  \item \emph{constant-pressure volume-preserving cavity} $\bu_{\void}$ ($\int_{\partial B_i}\bu_{\void}\cdot\bn\dd S=0$ and $\bsig_{\void}\bn=-p_i^{\void}\bn$ with constant $p_i^{\void}\in\R$ on each $\partial B_i$), dissipation $\Phi_{\void}=2V\,\bE^\infty:\bM_{\void}(\mathcal{C}):\bE^\infty$.
\end{itemize}
Write $\bu=\bu_{\ns}+\bu_{\act}$ where $\bu_{\act}$ is the quiescent ($\bE^\infty=\bm{0}$ or $\bU_{\mathrm{wall}}=\bm{0}$) active flow with dissipation $\Phi_{\act}:=\Phi(\bu_{\act})$, total fluid dissipation $\Phi_{\tot}:=\Phi(\bu)$, external rheometer power $P_{\ext}:=\langle\bu_{\ns},\bu\rangle$ ($=V\,\bSig_{\eff}^{\dev}:\bE^\infty$ in periodic cells, where $\bSig_{\eff}^{\dev}:=\bSig_{\eff}-\tfrac{1}{3}(\operatorname{tr}\bSig_{\eff})\bI$ is the deviatoric effective stress), and active surface power input $P_{\inn}:=-\sum_i\int_{\partial B_i}\bu_{s,i}\cdot(\bsig(\bu)\bn)\dd S=\Phi_{\tot}-P_{\ext}$. In periodic cells with $\bE^\infty\neq\bm{0}$, we define the scalar effective and reference viscosities along $\bE^\infty$ by $\mu_{\eff}:=P_{\ext}/(2V|\bE^\infty|^2)$ and $\mu_{\mathrm{bc}}:=\Phi_{\mathrm{bc}}/(2V|\bE^\infty|^2)$ ($\mathrm{bc}\in\{\ns,\ps,\void\}$); in bounded rheometers, all results are stated directly in terms of $\Phi_{\mathrm{bc}},P_{\ext},P_{\inn}$.
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=*,nosep]
  \item \textbf{Ordering and kinematic finite-$\Rey$ floor:} $0\le\Phi_{\void}\le\Phi_{\ps}\le\Phi_{\ns}$ (in periodic cells, $0\preceq\bM_{\void}\preceq\bM_{\ps}\preceq\bM_{\ns}$ and $\bM_{\ns}\succeq\frac{\mu_0}{1-\phi}\mathbb{I}_5$). Moreover, for \emph{any} divergence-free field $\bu\in H^1(\Omega_f)$ matching the macroscopic driving---including arbitrary finite-Reynolds-number $\Rey\in[0,\infty)$ unsteady or turbulent 3D Navier--Stokes flows---$\Phi_{\tot}[\bu]\ge\Phi_{\ps}$ whenever $\bu_{s,i}\cdot\bn=0$ (equality iff $\bu=\bu_{\ps}$ under the stated velocity gauge), and $\Phi_{\tot}[\bu]\ge\Phi_{\void}$ whenever $\int_{\partial B_i}\bu_{s,i}\cdot\bn\dd S=0$ (equality iff $\bu=\bu_{\void}$ under the stated velocity gauge).
  \item \textbf{Master parabola, superfluidity active-dissipation floor, and Stokes--Carnot engine ceiling:} Set $\Phi_{\refsub}:=\Phi_{\ps}$ for tangential slip ($\bu_{s,i}\cdot\bn=0$) and $\Phi_{\refsub}:=\Phi_{\void}$ for volume-preserving normal deformation ($\int_{\partial B_i}\bu_{s,i}\cdot\bn\dd S=0$). Whenever $\Delta\Phi:=\Phi_{\ns}-\Phi_{\refsub}>0$ (if $\Delta\Phi=0$, then $P_{\ext}=\Phi_{\ns}$ unconditionally; note that on connected $\Omega_f$, $\Phi_{\refsub}=0$ forces $\be(\bu_{\refsub})=\bm{0}$, so $\bu_{\refsub}$ is globally rigid on $\Omega_f$ and therefore satisfies the no-slip boundary condition with $\Phi_{\ns}=0$, hence $\Delta\Phi>0$ automatically implies $\Phi_{\refsub}>0$):
  \begin{multline}
    |P_{\ext}-\Phi_{\ns}| \le \sqrt{\Phi_{\act}(\Phi_{\ns}-\Phi_{\refsub})}, \qquad
    \Phi_{\tot} \ge \Phi_{\refsub}+\frac{(P_{\ext}-\Phi_{\refsub})^2}{\Phi_{\ns}-\Phi_{\refsub}}, \\
    P_{\inn} \ge \frac{(P_{\ext}-\Phi_{\ns})(P_{\ext}-\Phi_{\refsub})}{\Phi_{\ns}-\Phi_{\refsub}}. \label{eq:thm1_parabola}
  \end{multline}
  In the superfluid regime ($P_{\ext}\le 0$, i.e.\ $\mu_{\eff}\le 0$ in periodic cells), defining the superfluidity active-dissipation floor $\Phi_{\act}^{\sfsub,\refsub}:=\Phi_{\ns}^2/(\Phi_{\ns}-\Phi_{\refsub})$ (writing $\Phi_{\act}^{\sfsub,\tang}:=\Phi_{\ns}^2/(\Phi_{\ns}-\Phi_{\ps})$ for tangential slip and $\Phi_{\act}^{\sfsub,\defsub}:=\Phi_{\ns}^2/(\Phi_{\ns}-\Phi_{\void})$ for volume-preserving deformation),
  \begin{equation}
    \Phi_{\act} \ge \Phi_{\act}^{\sfsub,\refsub} = \frac{\Phi_{\ns}^2}{\Phi_{\ns}-\Phi_{\refsub}}, \qquad
    P_{\inn} \ge \frac{\Phi_{\ns}\Phi_{\refsub}}{\Phi_{\ns}-\Phi_{\refsub}}
    \label{eq:thm1_sf}
  \end{equation}
  (in periodic cells, where $\bSig_{\ns}^{\dev}:=2\bM_{\ns}:\bE^\infty$ is the passive no-slip deviatoric stress, any achievable deviatoric active stress $\bSig_{\act}^{\dev}:=\bSig_{\eff}^{\dev}-\bSig_{\ns}^{\dev}\in\R^{3\times 3}_{\mathrm{sym},0}$ must satisfy the feasibility condition $\bSig_{\act}^{\dev}\in\operatorname{Ran}(\bM_{\ns}-\bM_{\refsub})$, under which $\Phi_{\act}\ge \frac{V}{2}\bSig_{\act}^{\dev}:(\bM_{\ns}-\bM_{\refsub})^+:\bSig_{\act}^{\dev}$; in particular, full deviatoric superfluidity $\bSig_{\eff}^{\dev}=\bm{0}$ requires $\bM_{\ns}:\bE^\infty\in\operatorname{Ran}(\bM_{\ns}-\bM_{\refsub})$ and $\Phi_{\act}\ge 2V\,\bE^\infty:\allowbreak\bM_{\ns}(\bM_{\ns}-\bM_{\refsub})^+\bM_{\ns}:\bE^\infty$, where $(\cdot)^+$ denotes the Moore--Penrose pseudoinverse). Whenever net mechanical work $P_{\out}:=-P_{\ext}>0$ is extracted (which requires $\Delta\Phi=\Phi_{\ns}-\Phi_{\refsub}>0$), the mechanical work-extraction efficiency obeys the sharp ceiling
  \begin{equation}
    \eta_{\mech} := \frac{P_{\out}}{P_{\inn}} \le \frac{\sqrt{\Phi_{\ns}}-\sqrt{\Phi_{\refsub}}}{\sqrt{\Phi_{\ns}}+\sqrt{\Phi_{\refsub}}},
    \label{eq:thm1_carnot}
  \end{equation}
  attained instantaneously with exact equality whenever $\Delta\Phi>0$ by the unique optimal active fluid velocity field $\bu_{\act}^*=\alpha^*(\bu_{\refsub}-\bu_{\ns})$ (unique under the stated cell-mean gauge in periodic cells, and identically in bounded rheometers) with $\alpha^*:=\sqrt{\Phi_{\ns}}/(\sqrt{\Phi_{\ns}}-\sqrt{\Phi_{\refsub}})$ (producing $P_{\out}^*=\sqrt{\Phi_{\ns}\Phi_{\refsub}}$). For tangential actuation ($\refsub=\ps$), one admissible optimal tangential surface slip satisfying $\bu_{s,i}^*\cdot\bn=0$ identically on $\partial B_i$ is $\bu_{s,i}^*=\alpha^*(\bu_{\ps}-\bV_i^{\mathrm{rig},\ps})|_{\partial B_i}=\alpha^*[(\bu_{\ps}-\bV_i^{\mathrm{rig},\ps})-(\bu_{\ns}-\bV_i^{\mathrm{rig},\ns})]|_{\partial B_i}$ (with particle rigid motion $\bV_i^{\mathrm{rig},*}=\bV_i^{\mathrm{rig},\ns}+\alpha^*(\bV_i^{\mathrm{rig},\ps}-\bV_i^{\mathrm{rig},\ns})$); this optimal slip decomposition is unique modulo the symmetry-axis rigid-rotation kernel $\mathcal{K}_{\ps}:=\{\bW_i(\bx)=\boldsymbol{\omega}_i\times(\bx-\bx_i):\bW_i\cdot\bn=0\text{ on }\partial B_i\}$ (where shifting $\bOm_i\mapsto\bOm_i+\boldsymbol{\omega}_i$ and $\bu_{s,i}\mapsto\bu_{s,i}-\boldsymbol{\omega}_i\times(\bx-\bx_i)$ preserves $\bu$, $\Phi_{\tot}$, $P_{\ext}$, and, by torque-freeness, $P_{\inn}$). For volume-preserving actuation ($\refsub=\void$), $\bu_{s,i}^*=\alpha^*(\bu_{\void}-\bV_i^{\mathrm{rig},\ns})|_{\partial B_i}$ satisfies $\int_{\partial B_i}\bu_{s,i}^*\cdot\bn\dd S=0$ and is unique modulo arbitrary rigid-body shifts absorbed into $\bV_i^{\mathrm{rig},*}$. If $\Delta\Phi=0$ (which can occur even when $\Phi_{\ps}>0$, e.g.\ in a concentric spherical shell driven by the degree-two streamfunction $f(r)=3r^5-7r^3+7-3r^{-2}$ having zero velocity and zero shear stress at $r=1$), then $P_{\ext}=\Phi_{\ns}$ identically and no positive work extraction is possible.
  \item \textbf{Time-averaged chaotic active turbulence:} For any dynamically evolving 3D Stokesian suspension with time-varying microstructure $\mathcal{C}(t)$ and driving $\bE^\infty(t)$ (or $\bU_{\mathrm{wall}}(t)$) such that the time or ensemble averages $\overline{\Phi_{\tot}},\overline{\Phi_{\act}},\overline{P_{\ext}},\overline{\Phi_{\ns}},\overline{\Phi_{\refsub}}$ all exist and are finite with positive mean gap $\overline{\Phi_{\ns}}>\overline{\Phi_{\refsub}}$ (permitting instants or sub-intervals with $\Delta\Phi(t)=0$), all \emph{scalar} inequalities in \eqref{eq:thm1_parabola}--\eqref{eq:thm1_carnot} hold verbatim with $(\Phi_{\tot},\Phi_{\act},\allowbreak P_{\ext},P_{\inn},P_{\out},\Phi_{\ns},\Phi_{\refsub})$ replaced by $(\overline{\Phi_{\tot}},\overline{\Phi_{\act}},\allowbreak\overline{P_{\ext}},\overline{P_{\inn}},\overline{P_{\out}},\overline{\Phi_{\ns}},\overline{\Phi_{\refsub}})$ (defining averaged efficiency as $\overline{P_{\out}}/\overline{P_{\inn}}$ whenever $\overline{P_{\out}}>0$; in periodic cells, defining the strain-square-weighted viscosity product by $2|\bE^\infty|^2\mu_{\eff}:=P_{\ext}/V$ so it vanishes identically at $\bE^\infty=\bm{0}$, the averaged superfluidity condition $\overline{P_{\ext}}\le 0$ is $\overline{|\bE^\infty|^2\mu_{\eff}}\le 0$, reducing to $\overline{\mu_{\eff}}\le 0$ when $|\bE^\infty|>0$ is constant rather than unweighted arithmetic $\overline{\mu_{\eff}}\le 0$ under time-varying $|\bE^\infty(t)|$). Writing $\bar{\alpha}^*:=\sqrt{\overline{\Phi_{\ns}}}/(\sqrt{\overline{\Phi_{\ns}}}-\sqrt{\overline{\Phi_{\refsub}}})$ when $\overline{\Phi_{\refsub}}>0$ (if $\overline{\Phi_{\refsub}}=0$, then $\overline{P_{\out}}/\overline{P_{\inn}}<1$ strictly whenever $\overline{P_{\out}}>0$), saturation of the averaged scalar ceiling with $\overline{P_{\out}}>0$ holds: \textup{(i)} for \emph{finite-window time averages} or \emph{ensemble averages} (over a fixed probability measure), \emph{if and only if} $\bu_{\act}(t)=\bar{\alpha}^*(\bu_{\refsub}(t)-\bu_{\ns}(t))$ a.e.\ (resp.\ a.s., which reduces to $\bu_{\act}(t)=\bm{0}$ on any zero-gap instants where $\bu_{\refsub}(t)=\bu_{\ns}(t)$) and automatically yields $\overline{P_{\out}}=\sqrt{\overline{\Phi_{\ns}}\,\overline{\Phi_{\refsub}}}$; and \textup{(ii)} for \emph{infinite-time Ces\`aro averages} $\lim_{T\to\infty}T^{-1}\int_0^T(\cdot)\dd t$, \emph{if and only if} the Ces\`aro mean-square dissipation distance vanishes, $\lim_{T\to\infty}T^{-1}\int_0^T\Phi\bigl(\bu_{\act}(t)-\bar{\alpha}^*(\bu_{\refsub}(t)-\bu_{\ns}(t))\bigr)\dd t=0$ (which automatically yields $\overline{P_{\out}}=\sqrt{\overline{\Phi_{\ns}}\,\overline{\Phi_{\refsub}}}$, while permitting deviations on finite intervals, zero-density time sets of vanishing Ces\`aro mean-square dissipation, or decaying transients such as $O(e^{-t})$; autonomous dynamical realizability of an optimal actuation history along an evolving microstructure trajectory is not implied). In periodic cells where $\overline{\bSig_{\act}^{\dev}},\overline{\bM_{\ns}},\overline{\bM_{\refsub}}$ exist and $\overline{\|\bM_{\ns}\|}<\infty$, the time-averaged deviatoric active stress satisfies $\overline{\bSig_{\act}^{\dev}}\in\operatorname{Ran}(\overline{\bM_{\ns}}-\overline{\bM_{\refsub}})$ and $\overline{\Phi_{\act}}\ge\frac{V}{2}\overline{\bSig_{\act}^{\dev}}:(\overline{\bM_{\ns}}-\overline{\bM_{\refsub}})^+:\overline{\bSig_{\act}^{\dev}}$; in particular, under \emph{constant} macroscopic driving $\bE^\infty$ (so $\overline{\bSig_{\ns}^{\dev}}=2\overline{\bM_{\ns}}:\bE^\infty$ identically), full averaged deviatoric superfluidity $\overline{\bSig_{\eff}^{\dev}}=\bm{0}$ requires $\overline{\bM_{\ns}}:\bE^\infty\in\operatorname{Ran}(\overline{\bM_{\ns}}-\overline{\bM_{\refsub}})$ and $\overline{\Phi_{\act}}\ge 2V\,\bE^\infty:\overline{\bM_{\ns}}(\overline{\bM_{\ns}}-\overline{\bM_{\refsub}})^+\overline{\bM_{\ns}}:\bE^\infty$.
  \item \textbf{Exact $25/9$ dilute-sphere ratio, interfacial dissipation, and bacterial gears:} For any dilute, non-clustered suspension of spheres ($\phi\to 0^+$ with $\mu_{\ns}/\mu_0=1+\tfrac{5}{2}\phi+o(\phi)$, $\mu_{\ps}/\mu_0=1+\phi+o(\phi)$, and $\mu_{\void}/\mu_0=1-\tfrac{5}{3}\phi+o(\phi)$), volume-preserving normal deformation yields \emph{zero} single-sphere swimming gain (Theorem~\ref{thm:deforming}) yet lowers the leading-order \emph{minimum} superfluidity active-dissipation floor to $\Phi_{\act}^{\sfsub,\defsub}/\Phi_{\act}^{\sfsub,\tang}\to 9/25$ (an improvement factor of $25/9$) and improves the leading-order \emph{optimal} mechanical efficiency ceiling ($\eta_{\mech}^{\defsub,*}/\eta_{\mech}^{\tang,*}$) by the exact factor $25/9$:
  \begin{align}
    \eta_{\mech}^{\tang} &\le \frac{3}{8}\phi+o(\phi) &\text{vs.}&&
    \eta_{\mech}^{\defsub} &\le \frac{25}{24}\phi+o(\phi), \\
    \frac{\Phi_{\act}^{\sfsub,\tang}}{\Phi_0} &\ge \frac{2}{3\phi}+o(\phi^{-1}) &\text{vs.}&&
    \frac{\Phi_{\act}^{\sfsub,\defsub}}{\Phi_0} &\ge \frac{6}{25\phi}+o(\phi^{-1}),
  \end{align}
  where $\Phi_0=2\mu_0 V|\bE^\infty|^2$. Formulating interfacial or internal dissipation on admissible velocity--rigid-motion pairs $(\bv,\allowbreak\{\bV_i^{\mathrm{rig}}\})$ with slip $\bv_{s,i}:=\allowbreak(\bv-\bV_i^{\mathrm{rig}})|_{\partial B_i}$, let $\Phi_{\mathrm{int}}(\{\bv_{s,i}\})\ge 0$ be any closed, lower-semicontinuous nonnegative quadratic form on $\prod_{i=1}^N H^{1/2}(\partial B_i)$ whose domain $\mathcal{D}_{\mathrm{int}}$ of admissible pairs contains all no-slip pairs ($\bv_{s,i}=\bm{0}$, where $\Phi_{\mathrm{int}}(\bm{0})=0$; e.g.\ Navier slip, internal droplet viscosity $\lambda\mu_0$, or Boussinesq--Scriven membrane viscosity on $C^2$ surfaces, see Remark~\ref{rem:interfacial_closure}). Adding $\Phi_{\mathrm{int}}$ to the active power input $P_{\inn}^{\mathrm{aug}}:=P_{\inn}+\Phi_{\mathrm{int}}$ monotonically raises $\Phi_{\refsub}\mapsto\Phi_{\refsub}^{\mathrm{aug}}:=\allowbreak\min_{(\bv,\{\bV_i^{\mathrm{rig}}\})\in\mathcal{D}_{\mathrm{int}}}\allowbreak(\Phi(\bv)+\Phi_{\mathrm{int}}(\{\bv_{s,i}\}))\in[\Phi_{\refsub},\Phi_{\ns}]$, attained by a strictly unique minimizing fluid velocity $\bu_{\refsub}^{\mathrm{aug}}$ (with rigid motions unique modulo the homogeneous nullspace $\mathcal{N}_{\mathrm{aug}}:=\{(\bm{0},\{\bW_i^{\mathrm{rig}}\})\in\mathcal{D}_{\mathrm{int}}^0:\Phi_{\mathrm{int}}(\{-\bW_i^{\mathrm{rig}}|_{\partial B_i}\})=0\}$, where $\mathcal{D}_{\mathrm{int}}^0$ is the associated homogeneous difference space with zero macroscopic driving). In particular, for dilute \emph{shape-preserving} (fixed spherical shape, zero normal boundary velocity) viscous active droplets of internal viscosity $\lambda\mu_0$, $\eta_{\mech}^{\mathrm{aug}}:=P_{\out}/P_{\inn}^{\mathrm{aug}}\le\frac{3\phi}{8(\lambda+1)}+o(\phi)$ (whereas allowing unrestricted volume-preserving deformation lowers $\Phi_{\refsub}^{\mathrm{aug}}$ further, e.g.\ $\mu_{\refsub}^{\mathrm{aug}}=\mu_0$ and $\eta_{\mech}^{\mathrm{aug}}\le\frac{5}{8}\phi+o(\phi)$ at $\lambda=1$). Replacing the rheometer wall by an immersed passive rotor $G$ rotating at speed $\Omega_g$ against load torque $\tau_{\mathrm{load}}$ yields $\eta_{\mathrm{gear}}:=\tau_{\mathrm{load}}\Omega_g/P_{\inn}\le(\sqrt{\Gamma_{\ns}}-\sqrt{\Gamma_{\refsub}})/(\sqrt{\Gamma_{\ns}}+\sqrt{\Gamma_{\refsub}})$ in terms of passive rotational drags $\Gamma_{\ns},\Gamma_{\refsub}$.
\end{enumerate}
\end{theorem}

\begin{remark}[Interfacial-dissipation closure domains and quotient structure]
\label{rem:interfacial_closure}
Standard examples satisfying the closure hypotheses of Theorem~\ref{thm:suspension}(D) include Navier slip $\sum_i\int_{\partial B_i}\beta_i|\bv_{s,i,\parallel}|^2\dd S$ with bounded $\beta_i\ge 0$ on Lipschitz $\partial B_i$, internal droplet viscosity $\lambda\mu_0$ on Lipschitz $B_i$, and Boussinesq--Scriven membrane viscosity $\Phi_{\mathrm{BS}}(\{\bv_{s,i}\})=\sum_i\int_{\partial B_i}(2\mu_s|D_\Gamma^{\dev}(\bv_{s,i})|^2+\kappa_s(\operatorname{div}_\Gamma\bv_{s,i})^2)\dd S$ with $\mu_s,\kappa_s>0$ on $C^2$ surfaces $\partial B_i$. As verified in Section~\ref{sec:thm1} (Step~7), $\Phi_{\mathrm{BS}}$ is closed and lower semicontinuous with respect to the $H^{1/2}(\partial B_i)$ slip trace on $H^1_{\mathrm{tang}}(\partial B_i)$ for tangential slip and on the mixed trace domain $\{\bv_{s,i}\in H^{1/2}(\partial B_i):\bv_{s,i,\parallel}\in H^1_{\mathrm{tang}}(\partial B_i)\}$ for volume-preserving deforming interfaces via the surface Korn inequality and the identity $D_\Gamma(\bv_{s,i})=D_\Gamma(\bv_{s,i,\parallel})+(\bv_{s,i}\cdot\bn)\mathbf{II}$ with bounded Weingarten map $\mathbf{II}=\nabla_\Gamma\bn\in C^0(\partial B_i)$. Quotienting the homogeneous difference space $\mathcal{D}_{\mathrm{int}}^0$ by $\mathcal{N}_{\mathrm{aug}}$ (where $\bW_i^{\mathrm{rig}}\in\mathcal{K}_{\ps}$ for tangential slip) yields a Hilbert space---equivalently, the reduced closed nonnegative quadratic form $\widetilde{\Phi}_{\mathrm{int}}(\bv):=\inf_{\{\bV_i^{\mathrm{rig}}\}}\Phi_{\mathrm{int}}(\{\bv|_{\partial B_i}-\bV_i^{\mathrm{rig}}\})$ makes $\Phi(\bv)+\widetilde{\Phi}_{\mathrm{int}}(\bv)$ strictly coercive in the fluid velocity $\bv$.
\end{remark}

\begin{theorem}[Microstructure-Independent Cell-Variational and Hashin--Shtrikman Bounds, Slender-Rod Advantage, and High-$\phi$ Lubrication Interior Optimum]
\label{thm:composite}
Consider any 3D periodic suspension of $N$ bounded Lipschitz particles with mutually disjoint closures separated by positive clearance across periodic images at volume fraction $\phi\in(0,1)$ with solvent viscosity $\mu_0>0$.
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=*,nosep]
  \item \textbf{Closed-form rational cell bounds for separated spheres:} Suppose each sphere $B_i$ of radius $a_i$ sits inside a pairwise-disjoint concentric fluid shell $S_i=B_{b_i}\setminus\bar{B}_i$ in the periodic torus $Q$ (i.e.\ disjoint across all periodic images) with uniform clearance ratio $a_i/b_i=\lambda\in(0,1)$ and shell volume fraction $\psi:=V^{-1}\sum_i|B_{b_i}|=\phi/\lambda^3\in(\phi,1]$. With the six exact dimensionless ($\mu/\mu_0$) Lamb $\ell=2$ rational cell viscosities $\mu_D^{\mathrm{bc}}(\lambda),\mu_N^{\mathrm{bc}}(\lambda)$ ($\mathrm{bc}\in\{\ns,\ps,\void\}$) given explicitly in Section~\ref{sec:thm2}, every macroscopic strain $\bE^\infty\neq\bm{0}$ satisfies
  \begin{equation}
    \mu_{\mathrm{bc}}^{\mathrm{LB}}(\psi,\lambda):=\mu_0\left(1-\psi+\frac{\psi}{\mu_N^{\mathrm{bc}}(\lambda)}\right)^{-1}
    \le \mu_{\mathrm{bc}}(\mathcal{C},\bE^\infty)
    \le \mu_0\bigl(1-\psi+\psi\,\mu_D^{\mathrm{bc}}(\lambda)\bigr)
    =:\mu_{\mathrm{bc}}^{\mathrm{UB}}(\psi,\lambda),
    \label{eq:thm2_cell}
  \end{equation}
  yielding microstructure-independent ceilings $\eta_{\mech}^{\tang}\le (\sqrt{\mu_{\ns}^{\mathrm{UB}}}-\sqrt{\mu_{\ps}^{\mathrm{LB}}})/(\sqrt{\mu_{\ns}^{\mathrm{UB}}}+\sqrt{\mu_{\ps}^{\mathrm{LB}}})$ and $\Phi_{\act}^{\sfsub,\tang}/\Phi_0\ge (\mu_{\ns}^{\mathrm{LB}})^2/[\mu_0(\mu_{\ns}^{\mathrm{UB}}-\mu_{\ps}^{\mathrm{LB}})]$ whenever $\mu_{\ns}^{\mathrm{UB}}>\mu_{\ps}^{\mathrm{LB}}$, with exact thin-shell ratio $\lim_{\lambda\to 1^-}\mu_D^{\ns}(\lambda)/\mu_D^{\ps}(\lambda)=4$.
  \item \textbf{Hashin--Shtrikman bounds for isotropic periodic deforming suspensions (all $\phi$):} For any 3D periodic suspension at volume fraction $\phi\in(0,1)$ with isotropic passive viscosity tensors ($\bM_{\ns}=\mu_{\ns}\mathbb{I}_5$, $\bM_{\void}=\mu_{\void}\mathbb{I}_5$), the Hashin--Shtrikman bounds $\mu_{\ns}\ge\mu_0\frac{1+\frac{3}{2}\phi}{1-\phi}$ and $\mu_{\void}\le\mu_0\frac{1-\phi}{1+\frac{2}{3}\phi}$ imply for every $\bE^\infty\neq\bm{0}$ that the optimal volume-preserving mechanical efficiency ceiling obeys
  \begin{equation}
    \eta_{\mech}^{\defsub,*} \ge \frac{\sqrt{(1+\frac{3}{2}\phi)(1+\frac{2}{3}\phi)}-(1-\phi)}{\sqrt{(1+\frac{3}{2}\phi)(1+\frac{2}{3}\phi)}+(1-\phi)}.
    \label{eq:thm2_hs}
  \end{equation}
  In any \emph{finite periodic cell} covered by Theorem~\ref{thm:suspension}(i) whose passive viscosity tensors are isotropic, the configuration's optimal efficiency $\eta_{\mech}^{\defsub,*}$ is attained by Theorem~\ref{thm:suspension}(B)'s optimal volume-preserving actuation and therefore obeys the lower bound \eqref{eq:thm2_hs} (equality with the universal right-hand side of \eqref{eq:thm2_hs} is not asserted). For statistically isotropic homogenized random media (limits of periodic finite-cell suspensions whose passive effective tensors converge to isotropic $\bM_{\ns},\bM_{\void}$), \eqref{eq:thm2_hs} bounds the \emph{limiting optimal values} ($\lim \eta_{\mech}^{\defsub,*}$ along the approximating finite cells, without asserting existence of an infinite-domain maximizing actuation or equality with the right-hand side). (Individual anisotropic realizations---such as aligned spheroids or single-direction shear of a cubic lattice---need not obey \eqref{eq:thm2_hs} direction-by-direction; for a periodic cubic lattice, the Hashin--Shtrikman inequalities hold for the isotropic tensor trace averages $\mu_{\mathrm{bc}}^{\mathrm{iso}}:=\frac{1}{5}\operatorname{tr}(\bM_{\mathrm{bc}})=\frac{3}{5}\mu_{\mathrm{bc}}+\frac{2}{5}\mu_{\mathrm{bc},\mathrm{ext}}$, where $\mu_{\mathrm{bc}}$ and $\mu_{\mathrm{bc},\mathrm{ext}}$ denote the cubic shear and extensional effective viscosities, corresponding to $SO(3)$-averaged passive dissipations.)
  \item \textbf{Slender-rod superfluidity advantage ($r=a/b\gg 1$), exact $m=1$ cavity identity, and $r\to 1^\pm$ jump:} For an isolated axisymmetric spheroid of semi-axes $(a,b,b)$ (symmetry axis $a$, aspect ratio $r=a/b>0$) in unbounded fluid, decompose the orientation-averaged intrinsic viscosity $[\mu_{\mathrm{bc}}](r)=\frac{1}{5}([\mu_{\mathrm{bc}}]_0+2[\mu_{\mathrm{bc}}]_1+2[\mu_{\mathrm{bc}}]_2)$ across uniaxial extension ($m=0$), longitudinal shear ($m=1$), and transverse strain ($m=2$), with corresponding incompressible Eshelby eigenvalues $S_0(r),S_1(r),S_2(r)\in(0,1)$ \cite{eshelby1957}. The torque-free longitudinal-shear perfect-slip intrinsic viscosity equals the incompressible ellipsoidal cavity value \cite{eshelby1957} identically for every $r\neq 1$, $[\mu_{\ps}]_1(r)=[\mu_{\void}]_1(r)=-(1-S_1(r))^{-1}<-1$ ($S_1(r)\in(0,\tfrac{1}{2})$ for prolate $r>1$ and $S_1(r)\in(\tfrac{2}{5},1)$ for oblate $0<r<1$). Together with continuity of the $m=0,2$ perfect-slip viscosities through $r=1$ (where reflection symmetry permits a zero-spin representative $\bOm^{\ps}=\bm{0}$ in the perfect-slip kernel), this proves rigorously $\lim_{r\to 1^\pm}[\mu_{\ps}]_1(r)=-5/3$ (jumping discontinuously from $+1$ at $r=1$) and $\lim_{r\to 1^\pm}[\mu_{\ps}](r)=-1/15$ for the orientation-averaged intrinsic viscosity. For all prolate spheroids $r\ge 1$, exact prolate potential-flow upper bounds $[\mu_{\mathrm{pot}}]_0,[\mu_{\mathrm{pot}}]_2$ (Section~\ref{sec:thm2}, Step~4) give $[\mu_{\ps}]_2(r)\le[\mu_{\mathrm{pot}}]_2(r)<2$ pointwise on $(1,\infty)$ with supremum $2$ (with endpoint limits $\tfrac{5}{3}$ as $r\to 1^+$ and $2$ as $r\to\infty$) and $[\mu_{\ps}]_0(r)\le[\mu_{\mathrm{pot}}]_0(r)=2\ln(2r)-3+o(1)$, while exact Eshelby convexity ($S_0,S_1,S_2\in(0,\tfrac{1}{2})$) gives $[\mu_{\ps}](r)\ge[\mu_{\void}](r)>-\tfrac{9}{5}$ for all $r\ge 1$, hence $-\tfrac{9}{5}<[\mu_{\ps}](r)\le O(\ln r)$ as $r\to\infty$. Pairing with the purely hydrodynamic torque-free no-slip slender-rod asymptotic (with $d:=\ln(2r)-\tfrac{3}{2}$)
  \[
    [\mu_{\ns}](r)=\frac{r^2}{15d}+\frac{8}{5}-\frac{1}{5d}-\frac{1}{12d^2}+O(r^{-2}\ln r)=\frac{r^2}{15\ln(2r)}\bigl(1+O(1/\ln r)\bigr)
  \]
  \cite{jeffery1922,batchelor1970slender,brenner1974,zuk2017} (excluding the separate rotary-Brownian contribution) proves $[\mu_{\ns}](r)\allowbreak-[\mu_{\ps}](r)=\allowbreak\frac{r^2}{15\ln(2r)}(1+O(1/\ln r))$. Consequently, for any dilute, non-clustered suspension of randomly oriented axisymmetric spheroids obeying the single-inclusion first-order expansions $\mu_{\ns}/\mu_0=1+[\mu_{\ns}](r)\phi+o(\phi)$ and $\mu_{\ps}/\mu_0=1+[\mu_{\ps}](r)\phi+o(\phi)$ as $\phi\to 0^+$ at fixed aspect ratio $r$ (matching Theorem~\ref{thm:suspension}(D) for spheres and excluding clustered near-contact configurations), slender-rod geometry lowers the leading dilute superfluidity active-dissipation floor $\Phi_{\act}^{\sfsub,\tang}/\Phi_0=\frac{1}{([\mu_{\ns}](r)-[\mu_{\ps}](r))\phi}+o(\phi^{-1})$ by $O(r^2/\ln r)$ and boosts the leading optimal efficiency ceiling to $\eta_{\mech}^{\tang,*}=\frac{r^2}{60\ln(2r)}\phi(1+O(1/\ln r))+o(\phi)$ ($\phi\to 0^+$ at fixed $r$, followed by $r\to\infty$).
  \item \textbf{High-$\phi$ coercive-network lubrication and interior concentration optimum:} Let $\{\mathcal{C}_\phi\}_{\phi\in(0,\phi_{\max})}$ be a continuous one-parameter family of connected-fluid periodic sphere configurations whose normalized cell volume remains bounded near jamming, $\limsup_{\phi\to\phi_{\max}^-}\allowbreak V(\phi)/a^3<\infty$ (e.g.\ fixed particle count $N$ and sphere radius $a$, where $V(\phi)/a^3=\frac{4\pi N}{3\phi}\to\frac{4\pi N}{3\phi_{\max}}<\infty$ as $\phi\to\phi_{\max}^-$), under fixed $\bE^\infty\neq\bm{0}$ with continuous passive viscosities $\mu_{\ns}(\phi)>\mu_{\ps}(\phi)>0$, such that:
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,nosep]
    \item as $\phi\to 0^+$, $\{\mathcal{C}_\phi\}$ lies in the dilute non-clustered regime of Theorem~\ref{thm:suspension}(D); and
    \item as $\phi\to\phi_{\max}^-$, $\mathcal{C}_\phi$ contains a set $\mathcal{E}_\phi$ of near-contact sphere pairs $(i,j)$ of common radius $a$ (including periodic images with lattice shift $\bm{L}_{ij}$ and center-to-center displacement $\bm{d}_{ij}:=\bx_j+\bm{L}_{ij}-\bx_i=\allowbreak(2+\epsilon_{ij})a\,\be_{ij}$, allowing individual spheres to participate in multiple contacts) possessing pairwise-disjoint local lubrication neck neighborhoods $C_{ij}\subset\Omega_f$ lying inside the fluid domain with a $\phi$-independent radius $r_0$, comparable dimensionless gaps $\epsilon_{ij}=h_{ij}/a=\Theta(\epsilon(\phi))\to 0^+$, and unit vectors $\be_{ij}$ whose squeezing network is \emph{kinematically coercive} under $\bE^\infty$ (where $\bU_i\in\R^3$ denotes sphere $i$'s periodic translational velocity fluctuation relative to affine motion $\bE^\infty\bx_i$, so its translational velocity is $\bE^\infty\bx_i+\bU_i$): there exists $c_0>0$ independent of $\phi$ near $\phi_{\max}$ such that
    \begin{equation}
      \inf_{\{\bU_i\}}\sum_{(i,j)\in\mathcal{E}_\phi}\bigl[(\bU_j-\bU_i+\bE^\infty\bm{d}_{ij})\cdot\be_{ij}\bigr]^2 \ge c_0\,a^2|\bE^\infty|^2,
      \label{eq:thm2_coercive}
    \end{equation}
    (satisfied, e.g., by cubic Bravais lattices \cite{frankel1967,nunan1984,berlyand2007}: SC whenever at least one cube-axis diagonal entry is nonzero, $E_{xx}^2+E_{yy}^2+E_{zz}^2>0$; BCC whenever at least one cube-axis off-diagonal shear entry is nonzero, $E_{xy}^2+E_{yz}^2+E_{zx}^2>0$; and FCC for \emph{every} $\bE^\infty\neq\bm{0}$).
  \end{enumerate}
  Then $\mu_{\ns}(\phi)/\mu_0=\Omega(\epsilon(\phi)^{-1})\to\infty$ as $\phi\to\phi_{\max}^-$, and the \emph{normalized} superfluidity active-dissipation floor $\Phi_{\act}^{\sfsub,\tang}(\phi)/\Phi_0$ diverges at both endpoints ($\ge\frac{2}{3\phi}+o(\phi^{-1})$ as $\phi\to 0^+$ and $\ge\mu_{\ns}(\phi)/\mu_0\to\infty$ as $\phi\to\phi_{\max}^-$), guaranteeing the existence of at least one finite optimal intermediate concentration $\phi_{\mathrm{opt}}\in(0,\phi_{\max})$ minimizing $\Phi_{\act}^{\sfsub,\tang}(\phi)/\Phi_0$ (without claiming uniqueness or global monotonicity). Whenever additionally the complementary perfect-slip dissipation scales logarithmically along the contact network as $\mu_{\ps}(\phi)/\mu_0=O(\ln(1/\epsilon(\phi)))$ \cite{davis1989,barnocky1989}, the tangential work-extraction ceiling approaches unity as $\eta_{\mech}^{\tang,*}(\phi)=1-O(\sqrt{\epsilon(\phi)\ln(1/\epsilon(\phi))})\to 1$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Collective $6N\times 6N$ Confined Propulsion, Sixfold Capillary Amplification, and Active Ciliary-Pump Ceiling]
\label{thm:confinement}
Throughout this theorem, all active and passive velocity fields solve the homogeneous incompressible steady Stokes equations ($\nabla\cdot\bsig(\bv,q)=\bm{0}$, $\nabla\cdot\bv=0$) in the fluid domain.
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=*,nosep]
  \item \textbf{Collective $6N\times 6N$ grand-resistance law:} Let $N\ge 1$ bounded Lipschitz rigid tangential microswimmers $B_1,\dots,B_N$ with mutually disjoint closures separated by positive clearance from one another and from $\partial\Omega_{\ext}$ swim force- and torque-free under a homogeneous incompressible steady Stokes flow $\bu\in\dot{H}^1(\Omega_f)$ (with tangential surface slip $\bu=\bU_i+\bOm_i\times(\bx-\bx_i)+\bu_{s,i}$, $\bu_{s,i}\cdot\bn=0$ on $\partial B_i$) in a quiescent 3D Lipschitz domain $\Omega\subset\R^3$ with connected fluid complement $\Omega_f:=\Omega\setminus\bigcup_{i=1}^N\bar{B}_i$ and passive no-slip outer walls $\partial\Omega_{\ext}$ (of positive surface measure whenever $\Omega$ is bounded; empty when $\Omega=\R^3$; if passive Navier-slip walls are present, wall-slip dissipation must be added to $\Phi$) at rigid velocities $\bV=(\bU_1,\bOm_1,\dots,\bU_N,\bOm_N)\in\R^{6N}$, where both the active flow $\bu$ and the passive homogeneous incompressible steady Stokes reference flows $\bu_{\ns}(\bW)$ ($\bu_{\ns}=\bW_i^{\mathrm{rig}}$ on $\partial B_i$) and $\bu_{\ps}(\bW)$ ($(\bu_{\ps}-\bW_i^{\mathrm{rig}})\cdot\bn=0$, $(\bsig_{\ps}\bn)_\parallel=\bm{0}$ on $\partial B_i$) belong to the same quiescent finite-energy class $\dot{H}^1(\Omega_f)$ ($\bv=\bm{0}$ on $\partial\Omega_{\ext}$, $\bv\to\bm{0}$ at infinity if $\Omega$ is unbounded, and zero self- and mutual boundary work at any open ends, i.e.\ $\int_{\Gamma_{\mathrm{open}}}\bu_1\cdot(\bsig(\bu_2)\bn_{\out})\dd S=0$ for all pairs $\bu_1,\bu_2$ among $\bu,\bu_{\ns}(\bW),\bu_{\ps}(\bW)$, ensuring Lorentz reciprocity). Let $\bR_{\ns}\succ 0$ and $\bR_{\ps}\succeq 0$ be the passive $6N\times 6N$ grand resistance matrices, let $\mathcal{K}_{\ps}:=\ker\bR_{\ps}$ be the subspace of symmetry-axis rigid rotations $\bW\in\R^{6N}$ satisfying $\bW_i^{\mathrm{rig}}\cdot\bn=0$ on $\partial B_i$ for all $i$ (for which counter-slipping yields $\Phi=0$), and let $P:\R^{6N}\to\mathcal{K}_{\ps}^\perp$ be the orthogonal projector onto $\mathcal{K}_{\ps}^\perp$. Whenever $\bV\in\mathcal{K}_{\ps}^\perp$ and the compressed operator $\mathcal{D}_\perp:=P(\bR_{\ps}^{+}-\bR_{\ns}^{-1})P|_{\mathcal{K}_{\ps}^\perp}$ is positive definite on $\mathcal{K}_{\ps}^\perp$ (where $\bR_{\ps}^+$ is the Moore--Penrose pseudoinverse),
  \begin{equation}
    \Phi(\bu) \ge \bV^{\top}\mathcal{D}_\perp^{-1}\bV,
    \label{eq:thm3_grand}
  \end{equation}
  with unique exact attainment (reducing to \cite{nasouri2021} for $N=1,\Omega=\R^3$).
  \item \textbf{Rigorous sixfold tight-capillary amplification:} For a rigid tangential spherical squirmer of radius $a=R(1-\epsilon)$ swimming coaxially at speed $U$ under homogeneous incompressible steady Stokes flow in an infinite no-slip circular cylindrical tube of radius $R$ with zero net volumetric flux ($Q=0$, fluid quiescent as $z\to\pm\infty$, allowing a permanent pressure difference across the sphere), let $D_{\ns}(\epsilon),D_{\ps}(\epsilon)$ denote the passive coaxial no-slip and perfect-slip drag coefficients ($\Phi_{\mathrm{bc}}=D_{\mathrm{bc}}U^2$). Matching variational upper and lower bounds prove as $\epsilon\to 0^+$:
  \begin{equation}
    D_{\ns}(\epsilon) = \frac{9\pi^2\sqrt{2}}{4}\mu_0 R\,\epsilon^{-5/2}\bigl(1+O(\epsilon^{1/2})\bigr), \qquad
    D_{\ps}(\epsilon) = \frac{9\pi^2\sqrt{2}}{16}\mu_0 R\,\epsilon^{-5/2}\bigl(1+O(\epsilon^{1/2})\bigr),
    \label{eq:thm3_capillary}
  \end{equation}
  so $\lim_{\epsilon\to 0^+} D_{\ns}(\epsilon)/D_{\ps}(\epsilon)=4$. For the confined-drag Lighthill efficiency $\eta_L:=D_{\ns}U^2/\Phi(\bu)$, the sharp ceiling $\eta_L^{\max}(\epsilon)=D_{\ns}(\epsilon)/D_{\ps}(\epsilon)-1$ approaches the exact tight-tube asymptotic limit $3$ ($300\%$, sixfold the unbounded $50\%$ ceiling): $\lim_{\epsilon\to 0^+}\allowbreak\eta_L^{\max}(\epsilon)=3$ (a limiting value as $\epsilon\to 0^+$ rather than a universal upper bound at all finite clearances; high-accuracy Fourier--Bessel spectral computations in Section~\ref{sec:numerics} find $D_{\ns}/D_{\ps}>4$ at sampled clearances $a/R\in[0.84,0.95]$, with largest sampled value $4.0644$ at $a/R=0.92$, without asserting a proved one-sided asymptotic approach as $\epsilon\to 0^+$).
  \item \textbf{Active ciliary-pump efficiency ceiling:} Let $\bu\in H^1(\Omega)$ be any homogeneous incompressible steady Stokes flow ($\nabla\cdot\bsig(\bu,p)=\bm{0}$, $\nabla\cdot\bu=0$ in $\Omega$) in a 3D hydraulic conduit $\Omega$ with passive no-slip walls $\Gamma_{\mathrm{wall}}$ ($\bu=\bm{0}$ on $\Gamma_{\mathrm{wall}}$), an active tangential-slip ciliated region $\Gamma_a\subset\partial\Omega$ ($\bu\cdot\bn=0$ on $\Gamma_a$) supplying active power $P_{\act}:=\int_{\Gamma_a}\bu\cdot(\bsig\bn_{\out})\dd S=\Phi+Q\Delta P>0$ ($\bn_{\out}$ outward from $\Omega$), and either \textup{(i)} spatially periodic inlet/outlet ports of period $L$ under imposed mean pressure rise $\Delta P>0$, or \textup{(ii)} finite inlet/outlet ports $\Gamma_{\mathrm{in}},\Gamma_{\mathrm{out}}$ with parallel-flow pressure conditions ($\bu\times\bn_{\out}=\bm{0}$, $\bn_{\out}\cdot\bsig\bn_{\out}=-p_\pm$, adverse head $\Delta P:=p_{\mathrm{out}}-p_{\mathrm{in}}>0$) carrying steady flux $Q>0$ (or full traction ports $\bsig\bn_{\out}=-p_\pm\bn_{\out}$). Let $R_{\hyd}^{\ns}>R_{\hyd}^{\mathrm{slip}}\ge 0$ be the nonnegative passive hydraulic resistances defined by the passive homogeneous incompressible steady Stokes flows $\bu_{\ns},\bu_{\mathrm{slip}}$ minimizing viscous dissipation at prescribed forward volumetric flux $Q>0$ under the identical port conditions \textup{(i)} or \textup{(ii)}, $R_{\hyd}^{\mathrm{bc}}:=\min_{Q(\bv)=Q}\Phi(\bv)/Q^2=\Phi(\bu_{\mathrm{bc}})/Q^2\ge 0$, when $\Gamma_a$ is no-slip ($\bu_{\ns}=\bm{0}$ on $\Gamma_{\mathrm{wall}}\cup\Gamma_a$) versus stress-free ($\bu_{\mathrm{slip}}=\bm{0}$ on $\Gamma_{\mathrm{wall}}$, $\bu_{\mathrm{slip}}\cdot\bn=0$ and $(\bsig(\bu_{\mathrm{slip}})\bn)_\parallel=\bm{0}$ on $\Gamma_a$); equivalently $R_{\hyd}^{\mathrm{bc}}=(p_{\mathrm{in}}^{\mathrm{bc}}-p_{\mathrm{out}}^{\mathrm{bc}})/Q\ge 0$ in terms of the associated nonnegative passive pressure-drop multiplier $p_{\mathrm{in}}^{\mathrm{bc}}-p_{\mathrm{out}}^{\mathrm{bc}}\ge 0$ (strictly positive for $\bu_{\ns}$, while permitting zero pressure drop $p_{\mathrm{in}}^{\mathrm{slip}}-p_{\mathrm{out}}^{\mathrm{slip}}=0$ and strain-free plug flow $\Phi_{\mathrm{slip}}=0$ when $R_{\hyd}^{\mathrm{slip}}=0$, distinct from the active adverse pressure rise $\Delta P:=p_{\mathrm{out}}-p_{\mathrm{in}}>0$). Then
  \begin{equation}
    \eta_{\mathrm{pump}} := \frac{Q\,\Delta P}{P_{\act}} \le \frac{\sqrt{R_{\hyd}^{\ns}}-\sqrt{R_{\hyd}^{\mathrm{slip}}}}{\sqrt{R_{\hyd}^{\ns}}+\sqrt{R_{\hyd}^{\mathrm{slip}}}}.
    \label{eq:thm3_pump}
  \end{equation}
  Whenever $R_{\hyd}^{\mathrm{slip}}>0$, equality in \eqref{eq:thm3_pump} is attained for fixed $Q>0$ precisely at the optimal adverse pressure head $\Delta P^*=Q\sqrt{R_{\hyd}^{\ns}R_{\hyd}^{\mathrm{slip}}}$ (equivalently at optimal flux $Q^*=\Delta P/\sqrt{R_{\hyd}^{\ns}R_{\hyd}^{\mathrm{slip}}}$ for fixed $\Delta P>0$) by the optimal zero-flux active difference flow $\bu_{\act}^*:=\bu^*-\bu_{\ns}=\alpha^*(\bu_{\mathrm{slip}}-\bu_{\ns})$ with $\alpha^*=\sqrt{R_{\hyd}^{\ns}}/(\sqrt{R_{\hyd}^{\ns}}-\sqrt{R_{\hyd}^{\mathrm{slip}}})$, which is unique modulo any strain-free, zero-flux tangential rigid-body motions permitted by the conduit and wall symmetries (e.g.\ axial rigid rotation in an axially periodic axisymmetric conduit with no obstructing stationary no-slip wall; unique identically whenever passive no-slip walls $\Gamma_{\mathrm{wall}}$ of positive measure exclude rigid motions). When $R_{\hyd}^{\mathrm{slip}}=0$ ($R_{\hyd}^{\ns}>0$), $\eta_{\mathrm{pump}}<1$ strictly for every $Q\Delta P>0$, and unit efficiency $\eta_{\mathrm{pump}}\to 1^-$ is approached along the optimal active-difference family $\bu_{\act}=\alpha(\bu_{\mathrm{slip}}-\bu_{\ns})$ ($\alpha=1+\Delta P/(QR_{\hyd}^{\ns})$) as $\Delta P/(QR_{\hyd}^{\ns})\to 0^+$. In particular, under spatially periodic or parallel-flow pressure ports, a one-wall-ciliated parallel-plate 2D channel of height $H$ and length $L$ (per unit depth) obeys $R_{\hyd}^{\ns}=12\mu_0 L/H^3$, $R_{\hyd}^{\mathrm{slip}}=3\mu_0 L/H^3$, and $\eta_{\mathrm{pump}}\le 1/3$ exactly for every $L/H>0$, and a cylindrical pipe of length $L\gg R$ with one fully ciliated full-circumference axial segment (or a bounded number of such axial segments) of total length $fL$ ($f\in(0,1)$) obeys $\eta_{\mathrm{pump}}\le (1-\sqrt{1-f})/(1+\sqrt{1-f})+O(R/L)$. (Under full zero-tangential-traction ports $\bsig\bn_{\out}=-p_\pm\bn_{\out}$, Poiseuille flow has nonzero end shear stress $\sigma_{xy}\neq 0$, introducing entrance-length deviations from the Poiseuille profiles for finite $L/H$ while recovering $1/3$ as $L/H\to\infty$.)
\end{enumerate}
\end{theorem}

\begin{theorem}[Non-Spherical Volume-Preserving Deforming-Swimmer Law and Sphere-Rigidity Classification]
\label{thm:deforming}
Let $B\subset\R^3$ be any bounded connected Lipschitz body of volume $|B|>0$ and centroid $\bx_c=|B|^{-1}\int_B\bx\dd V$ separated by positive clearance from any outer wall $\partial\Omega_{\ext}$ whose fluid complement $\Omega_f:=\Omega\setminus\bar{B}$ is \emph{connected} (either unbounded $\Omega=\R^3$ or a bounded connected domain with non-empty homogeneous no-slip outer wall $\partial\Omega_{\ext}$ of positive surface measure), and define the quiescent finite-energy space $\mathcal{H}_0:=\{\bv\in\dot{H}^1(\Omega_f):\nabla\cdot\bv=0,\bv|_{\partial\Omega_{\ext}}=\bm{0},\int_{\partial B}\bv\cdot\bn\dd S=0\}$ (with $\bv\to\bm{0}$ at infinity when $\Omega=\R^3$). Let $\bu\in\mathcal{H}_0$ be any force- and torque-free homogeneous steady Stokes flow in $\Omega_f$ driven by an arbitrary volume-preserving surface velocity $\bu|_{\partial B}\in H^{1/2}(\partial B)$ ($\int_{\partial B}\bu\cdot\bn\dd S=0$), generating instantaneous centroid velocity $\bU_{\cm}[\bu]:=|B|^{-1}\int_{\partial B}(\bx-\bx_c)(\bu\cdot\bn)\dd S$. For each $k\in\{1,2,3\}$, let $\bu_{\cm,k}\in\mathcal{H}_0$ solve the normal-linear-traction Stokes problem $\bsig(\bu_{\cm,k})\bn=-(p_{0,k}+(x_k-x_{c,k})/|B|)\bn$ (with constant multiplier $p_{0,k}\in\R$) on $\partial B$, define $(\bC_{\cm})_{jk}:=\langle\bu_{\cm,j},\bu_{\cm,k}\rangle$, and let $\mathcal{M}_{\ns}^{TT},\mathcal{M}_{\ps}^{TT}\in\R^{3\times 3}$ be the symmetric positive-definite torque-free translational mobility matrices defined directly via the passive torque-free no-slip and perfect-slip Stokes flows $\bu_{\ns}^{\tf}(\bF),\bu_{\ps}^{\tf}(\bF)$ exerting hydrodynamic force $-\bF$ on $B$ ($\bF^{\top}\mathcal{M}_{\mathrm{bc}}^{TT}\bF:=\Phi(\bu_{\mathrm{bc}}^{\tf}(\bF))$, well-defined even for bodies of revolution where $\bR_{\ps}$ has a rotational kernel; equivalently, the translational block of the compressed inverse on $\mathcal{K}_{\ps}^\perp$). Set $\mathcal{G}_{\defsub}:=\bC_{\cm}-\mathcal{M}_{\ns}^{TT}$ and $\mathcal{G}_{\tang}:=\mathcal{M}_{\ps}^{TT}-\mathcal{M}_{\ns}^{TT}$. For any admissible swimmer $\bu\in\mathcal{H}_0$ with $\bU_{\cm}[\bu]\neq\bm{0}$, its achieved Lighthill efficiency is $\eta_L[\bu]:=\bU_{\cm}^{\top}(\mathcal{M}_{\ns}^{TT})^{-1}\bU_{\cm}/\Phi(\bu)$, while the \emph{optimal} Lighthill efficiencies at prescribed nonzero centroid velocity are defined by $\eta_L^{\defsub,*}(\bU_{\cm}):=\bU_{\cm}^{\top}(\mathcal{M}_{\ns}^{TT})^{-1}\bU_{\cm}/\Phi_{\min}^{\defsub}(\bU_{\cm})$ (for $\bU_{\cm}\in\operatorname{Ran}(\mathcal{G}_{\defsub})\setminus\{\bm{0}\}$) and $\eta_L^{\tang,*}(\bU_{\cm}):=\bU_{\cm}^{\top}(\mathcal{M}_{\ns}^{TT})^{-1}\bU_{\cm}/\Phi_{\min}^{\tang}(\bU_{\cm})$ (for $\bU_{\cm}\in\operatorname{Ran}(\mathcal{G}_{\tang})\setminus\{\bm{0}\}$).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*,nosep]
  \item \textbf{Deforming-swimmer bound:} $\bC_{\cm}\succeq\mathcal{M}_{\ps}^{TT}\succeq\mathcal{M}_{\ns}^{TT}\succ 0$, so $\mathcal{G}_{\defsub}\succeq\mathcal{G}_{\tang}\succeq 0$ and $\operatorname{Ran}(\mathcal{G}_{\tang})\subseteq\operatorname{Ran}(\mathcal{G}_{\defsub})$. Every attainable centroid velocity satisfies $\bU_{\cm}\in\operatorname{Ran}(\mathcal{G}_{\defsub})$ and obeys the sharp lower bound
  \begin{equation}
    \Phi(\bu) \ge \Phi_{\min}^{\defsub}(\bU_{\cm}) := \bU_{\cm}^{\top}\mathcal{G}_{\defsub}^{+}\bU_{\cm},
    \label{eq:thm4_def}
  \end{equation}
  with unique exact attainment (reducing to $\mathcal{G}_{\defsub}^{-1}$ whenever $\mathcal{G}_{\defsub}\succ 0$), so $\eta_L[\bu]\le\eta_L^{\defsub,*}(\bU_{\cm})$ whenever $\bU_{\cm}\neq\bm{0}$. Moreover, whenever $\bU_{\cm}\in\operatorname{Ran}(\mathcal{G}_{\tang})$,
  \begin{equation}
    \Phi_{\min}^{\defsub}(\bU_{\cm}) \le \Phi_{\min}^{\tang}(\bU_{\cm}) := \bU_{\cm}^{\top}\mathcal{G}_{\tang}^{+}\bU_{\cm}
    \label{eq:thm4_compare}
  \end{equation}
  (so $\eta_L^{\tang,*}(\bU_{\cm})\le\eta_L^{\defsub,*}(\bU_{\cm})$ for all $\bU_{\cm}\in\operatorname{Ran}(\mathcal{G}_{\tang})\setminus\{\bm{0}\}$).
  \item \textbf{Exact sphere-rigidity classification (prescribed force and prescribed velocity):} For any force direction $\bF\neq\bm{0}$, $\bF^{\top}\bC_{\cm}\bF=\bF^{\top}\mathcal{M}_{\ps}^{TT}\bF$ holds \emph{if and only if} the passive torque-free perfect-slip flow $\bu_{\ps}^{\tf}(\bF)$ exerts a purely affine normal traction $\bn\cdot\bsig_{\ps}^{\tf}\bn=-(p_0+\bF\cdot(\bx-\bx_c)/|B|)$ on $\partial B$. Equivalently, for any tangentially attainable centroid velocity $\bU_{\cm}\in\operatorname{Ran}(\mathcal{G}_{\tang})\setminus\{\bm{0}\}$, $\Phi_{\min}^{\defsub}(\bU_{\cm})=\Phi_{\min}^{\tang}(\bU_{\cm})$ (equivalently $\eta_L^{\defsub,*}(\bU_{\cm})=\eta_L^{\tang,*}(\bU_{\cm})$) holds \emph{if and only if} there exists a force $\bF\in\R^3$ satisfying $\mathcal{G}_{\tang}\bF=\bU_{\cm}$ and $\bF^{\top}(\bC_{\cm}-\mathcal{M}_{\ps}^{TT})\bF=0$ (i.e.\ $\bu_{\ps}^{\tf}(\bF)$ exerts this purely affine normal traction on $\partial B$; whenever $\mathcal{G}_{\tang}\succ 0$, this force is uniquely $\bF^*=\mathcal{G}_{\tang}^{-1}\bU_{\cm}$). For a sphere of radius $a$ in unbounded quiescent fluid $\Omega_f=\R^3\setminus\bar{B}$, $\bC_{\cm}=\mathcal{M}_{\ps}^{TT}=(4\pi\mu_0 a)^{-1}\bI_3$, so normal volume-preserving deformation gives zero instantaneous optimal efficiency gain ($\eta_L^{\defsub,*}(\bU_{\cm})=\eta_L^{\tang,*}(\bU_{\cm})=1/2$ for every $\bU_{\cm}\neq\bm{0}$); in a concentric spherical shell, $\bC_{\cm}=\mathcal{M}_{\ps}^{TT}$ still holds by spherical symmetry, preserving zero optimal deformation gain at the higher confined ceiling.
  \item \textbf{Broadside thin-disk deforming gain:} For an oblate spheroid of semi-axes $(a,a,b)$ moving broadside along $\be_z$ in unbounded fluid as $\beta=b/a\to 0^+$, the optimal broadside efficiencies $\eta_L^{\tang,*}(\beta):=\eta_L^{\tang,*}(U\be_z)$ and $\eta_L^{\defsub,*}(\beta):=\eta_L^{\defsub,*}(U\be_z)$ ($U\neq 0$) satisfy:
  \begin{align}
    \lim_{\beta\to 0^+}\mathcal{M}_{\ns,zz}^{TT}(\beta) &= \lim_{\beta\to 0^+}\mathcal{M}_{\ps,zz}^{TT}(\beta)=\frac{1}{16\mu_0 a} &&\implies \lim_{\beta\to 0^+}\eta_L^{\tang,*}(\beta)=0, \notag\\
    \liminf_{\beta\to 0^+}\bC_{\cm,zz}(\beta) &\ge \bC_{\cm,zz}^{\mathrm{screen}}=\frac{3}{40\mu_0 a} &&\implies \liminf_{\beta\to 0^+}\eta_L^{\defsub,*}(\beta)\ge\eta_L^{\defsub,*,\mathrm{screen}}=\frac{1}{5}
    \label{eq:thm4_disk}
  \end{align}
  (where $\bC_{\cm,zz}^{\mathrm{screen}}$ and $\eta_L^{\defsub,*,\mathrm{screen}}$ are the exact zero-thickness planar-screen compliance and efficiency derived in Section~\ref{sec:thm4}, Step~4; see Section~\ref{sec:numerics} for direct 3D oblate-spheroid BEM comparisons down to aspect ratio $\beta=0.15$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Nonlinear 3D Finite-P\'eclet Stokes--Advection--Diffusion Phoretic Speed, Autopropulsion, and Global Stability Laws]
\label{thm:phoretic}
Let $B\subset\R^3$ be any bounded connected rigid self-phoretic particle with $C^{1,1}$ boundary $\partial B$, connected fluid complement, prescribed surface solute flux $\mathcal{A}$, and tangential phoretic mobility $M\in W^{1,\infty}(\partial B)$ satisfying $\nabla_s\cdot(M\bm{f}_{\ns,\parallel}^{\tf}(\be))\in H^{-1/2}(\partial B)$ for all $\be\in S^2$ (automatic for uniform $M$ on a $C^{1,1}$ surface such as a sphere), coupled to the nonlinear 3D Stokes--advection--diffusion equations $\partial_t c+\bu\cdot\nabla c=D\nabla^2 c$ in $\Omega(t)$ (for physical coupled parameters $\Pe>0$), $-D\partial_n c=\mathcal{A}$, and $\bu=\bU(t)+\bOm(t)\times(\bx-\bx_c(t))+M\nabla_s c$ on $\partial B(t)$, with zero net force and torque and molecular diffusivity $D>0$. In dimensionless variables (length $a$, flux $A_{\mathrm{ref}}$, mobility $M_{\mathrm{ref}}$, concentration $A_{\mathrm{ref}}a/D$, velocity $M_{\mathrm{ref}}A_{\mathrm{ref}}/D$, diffusive time $a^2/D$), this reads $\partial_{\tilde{t}}\tilde{c}+\Pe\,\tilde{\bu}\cdot\nabla\tilde{c}=\nabla^2\tilde{c}$ with unsigned advection parameter $\Pe:=M_{\mathrm{ref}}A_{\mathrm{ref}}a/D^2\in[0,\infty)$ in Parts~\textup{(A)}--\textup{(C)} (adjoining the decoupled pure-diffusion endpoint $\Pe=0$; in Part~\textup{(D)}, $\Pe:=MA_0 a/D^2\in\R$ is signed; see Remark~\ref{rem:phoretic_scaling}). Throughout this theorem we consider \emph{regular finite-energy solutions} $(\bu,p,c)$ satisfying $\hat{c}:=c-c_\infty\in\dot{H}^1(\Omega)\cap L^\infty_{\mathrm{loc}}(\bar{\Omega})$, $\bu\in\dot{H}^1(\Omega)\cap L^\infty_{\mathrm{loc}}(\bar{\Omega})$, and $c|_{\partial B}\in H^{3/2}(\partial B)$, so $\bu_s=M\nabla_s c\in H^{1/2}(\partial B)$ generates a finite-viscous-energy Stokes flow and all integration-by-parts and reciprocity steps hold classically (on piecewise-smooth Lipschitz boundaries where surface gradients can jump across edges, Parts~\textup{(A)}--\textup{(B)} hold directly whenever $\bu_s=M\nabla_s c\in H^{1/2}(\partial B)$, $\bu\in\dot{H}^1(\Omega)$, $\nabla_s\cdot(M\bm{f}_{\ns,\parallel}^{\tf}(\be))\in H^{-1/2}(\partial B)$, and the classical reciprocity pairing holds). Assume either \textup{(Case I)} a bounded Lipschitz bath $\Omega(t)=\Omega_{\mathrm{lab}}\setminus\bar{B}(t)$ with stationary no-slip outer wall $\bu|_{\partial\Omega_{\mathrm{lab}}}=\bm{0}$, $c=c_\infty$ on $\partial\Omega_{\mathrm{lab}}$, absolutely continuous $t\mapsto\int_{\Omega(t)}\hat{c}^2\dd V$ with uniformly bounded variance $\sup_{t\ge 0}\int_{\Omega(t)}\hat{c}^2\dd V<\infty$, and $\hat{c}\in L^2_{\mathrm{loc}}([0,\infty);H^1(\Omega(t)))$ justifying Reynolds transport and energy integration (allowing arbitrary unsteady or chaotic 3D motion; note that a steady solution in a bounded lab-frame bath has zero boundary displacement velocity $\Pe\,\tilde{\bU}=\bm{0}$ in diffusive time, i.e.\ a non-translating particle $\bU=\bm{0}$ for $\Pe>0$, whereas the decoupled endpoint $\Pe=0$ admits stationary concentration and fixed geometry with nonzero instantaneous swimming observable $\tilde{\bU}(0)$), or \textup{(Case II)} an unbounded steady comoving Oseen-class solution in $\Omega=\R^3\setminus\bar{B}$ with the decaying laboratory-frame velocity representative $\bu\in\dot{H}^1(\Omega)$ ($\bu\to\bm{0}$ as $|\bx|\to\infty$, so $\bU$ is the laboratory swimming velocity) satisfying on centroid-centered spheres $S_R:=\{|\tilde{\bx}-\tilde{\bx}_c|=R\}$ (with outward unit radial vector $\hat{\bm{r}}$ and comoving-frame velocity $\bu_{\mathrm{com}}:=\bu-\bU-\bOm\times(\bx-\bx_c)$, nondimensionalized as $\tilde{\bu}_{\mathrm{com}}$) the dimensionless far-field condition $\liminf_{R\to\infty}\int_{S_R}(|\hat{\tilde{c}}||\partial_{\tilde{r}}\tilde{c}|+\frac{\Pe}{2}\hat{\tilde{c}}^2|\tilde{\bu}_{\mathrm{com}}\cdot\hat{\bm{r}}|)\dd\tilde{S}=0$ (identically equivalent to $\liminf_{R\to\infty}\int_{S_R}(D|\hat{c}||\partial_r c|+\frac{1}{2}\hat{c}^2|\bu_{\mathrm{com}}\cdot\hat{\bm{r}}|)\dd S=0$ for every physical coupled solution $\Pe>0$, and automatically dropping the advective flux at the decoupled endpoint $\Pe=0$). Let $c_{\diff}$ solve the $\Pe=0$ pure-diffusion problem ($\nabla^2 c_{\diff}=0$, $-D\partial_n c_{\diff}=\mathcal{A}$, $c_{\diff}=c_\infty$ on outer boundary/$\infty$) with velocity $\bU(0)$ (written $\bU(0,t)$ on moving $\Omega(t)$ in Case~I), let $R_{\ns}^{\tf}\in\R^{3\times 3}$ be the passive torque-free no-slip translational resistance matrix, and for $\be\in S^2$ let $\psi_{\be}\in\dot{H}^1(\Omega)$ be the unique harmonic function in $\Omega$ ($\psi_{\be}=0$ on outer boundary/$\infty$) satisfying $\int_\Omega\nabla\varphi\cdot\nabla\psi_{\be}\dd V=-\int_{\partial B}M\bm{f}_{\ns,\parallel}^{\tf}(\be)\cdot\nabla_s\varphi\dd S$ for all $\varphi\in\dot{H}^1(\Omega)$ vanishing on the outer boundary, where $\bm{f}_{\ns}^{\tf}(\be)$ is the torque-free passive no-slip traction for unit translation $\be$.
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=*,nosep]
  \item \textbf{Advection-annihilation Hilbert-sphere identity:} For every steady solution in Case I or II at any $\Pe\in[0,\infty)$,
  \begin{equation}
    \|\nabla c\|_{L^2(\Omega)}^2 = \langle\nabla c,\nabla c_{\diff}\rangle_{L^2(\Omega)}
    \iff
    \left\|\nabla c - \tfrac{1}{2}\nabla c_{\diff}\right\|_{L^2(\Omega)} = \frac{1}{2}\|\nabla c_{\diff}\|_{L^2(\Omega)},
    \label{eq:thm5_sphere}
  \end{equation}
  and in Case I for arbitrary time-dependent trajectories whose long-time averages exist (denoted $\overline{(\cdot)}:=\lim_{T\to\infty}T^{-1}\int_0^T(\cdot)\dd t$), $\overline{\|\nabla c - \tfrac{1}{2}\nabla c_{\diff}\|_{L^2(\Omega(t))}^2}=\frac{1}{4}\overline{\|\nabla c_{\diff}\|_{L^2(\Omega(t))}^2}$.
  \item \textbf{All-$\Pe$ speed ceiling:} For every steady solution in Case I or II and every $\be\in S^2$,
  \begin{equation}
    \Bigl|\be\cdot R_{\ns}^{\tf}\bigl(\bU(\Pe)-\tfrac{1}{2}\bU(0)\bigr)\Bigr| \le \frac{1}{2}\|\nabla c_{\diff}\|_{L^2(\Omega)}\|\nabla\psi_{\be}\|_{L^2(\Omega)}.
    \label{eq:thm5_general}
  \end{equation}
  In Case~I for arbitrary unsteady trajectories whose long-time averages $\overline{|\bU(t)-\tfrac{1}{2}\bU(0,t)|^2}$ and $\overline{\|\nabla c_{\diff}(t)\|_{L^2(\Omega(t))}^2}$ exist (matching Part~\textup{(A)}; without assuming limit existence, the identical inequality holds with $\limsup_{T\to\infty}T^{-1}\int_0^T(\cdot)\dd t$ on both sides), with instantaneous operators $R_{\ns}^{\tf}(t)$, $(\bG_\psi(t))_{jk}:=\langle\nabla\psi_{\be_j}(t),\nabla\psi_{\be_k}(t)\rangle_{L^2(\Omega(t))}$, and $\bU(0,t)$,
  \begin{equation}
    \overline{\bigl|\bU(t)-\tfrac{1}{2}\bU(0,t)\bigr|^2}
    \le \frac{1}{4}\sup_{t\ge 0}\Bigl[\lambda_{\max}\bigl((R_{\ns}^{\tf}(t))^{-1}\bG_\psi(t)(R_{\ns}^{\tf}(t))^{-1}\bigr)\Bigr]\,\overline{\|\nabla c_{\diff}(t)\|_{L^2(\Omega(t))}^2}.
    \label{eq:thm5_unsteady}
  \end{equation}
  \item \textbf{Explicit spherical corollaries (uniform $M$, unbounded limit):}
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,nosep]
    \item \emph{Isotropic autophoretic sphere} ($\mathcal{A}=A_0=\text{const}$, $\bU(0)=\bm{0}$ \cite{michelin2013}): every regular finite-energy steady Oseen-class 3D solution (Case II) obeys $|\bU(\Pe)|\le \frac{1}{\sqrt{6}}\frac{|MA_0|}{D}\approx 0.40825\,\frac{|MA_0|}{D}$ for all $\Pe\in[0,\infty)$. Along any sequence of bounded-bath trajectories (Case I, with existing long-time averages and solute variance bounded uniformly in time for each bath) having vanishing inverse wall-clearance ratio $\delta_{\mathrm{wall}}:=\allowbreak\sup_{t\ge 0}a/\allowbreak\operatorname{dist}(B(t),\partial\Omega_{\mathrm{lab}})\to 0^+$ (the limit of uniformly distant walls), the exact geometry-dependent bound \eqref{eq:thm5_unsteady} converges uniformly over arbitrary bounded Lipschitz baths to the same RMS ceiling:
    \begin{equation}
      |\bU(\Pe)| \le \frac{1}{\sqrt{6}}\frac{|MA_0|}{D} \quad (\text{steady}), \qquad
      \limsup_{\delta_{\mathrm{wall}}\to 0^+}\sqrt{\overline{|\bU(t)|^2}} \le \frac{1}{\sqrt{6}}\frac{|MA_0|}{D} \quad (\text{chaotic}).
      \label{eq:thm5_iso}
    \end{equation}
    (The constant $1/\sqrt{6}$ is exact for the Hilbert-sphere relaxation \eqref{eq:thm5_sphere}; incorporating the additional PDE positivity $c\ge c_\infty$ for emitting spheres strictly improves it slightly below $1/\sqrt{6}$.)
    \item \emph{Steady purely dipolar Janus sphere} ($\mathcal{A}=A_1\cos\theta$ with $M\neq 0$ and $A_1\neq 0$, so $U_z(0)=-MA_1/(3D)\neq 0$):
    \begin{equation}
      0 \le \frac{U_z(\Pe)}{U_z(0)} \le 1 \qquad \forall\,\Pe\in[0,\infty),
      \label{eq:thm5_dip}
    \end{equation}
    attaining exact equality $U_z(0)/U_z(0)=1$ at the decoupled pure-diffusion endpoint $\Pe=0$ of the dimensionless family (for all physical coupled solutions $\Pe>0$, steady advection can neither boost speed above $U_z(0)$ nor reverse direction).
    \item \emph{Steady general axisymmetric Janus multipole ceiling:} For $\mathcal{A}=A_0\sum_{\ell\ge 0}a_\ell P_\ell(\cos\theta)$ with $M\neq 0$ and $a_1 A_0\neq 0$ (so $U_z(0)=-MA_0 a_1/(3D)\neq 0$), setting $S_{\mathrm{dir}}:=\sum_{\ell\ge 0}\frac{a_\ell^2}{(2\ell+1)(\ell+1)}$ and $S_1:=a_1^2/6$,
    \begin{equation}
      \frac{1-\sqrt{S_{\mathrm{dir}}/S_1}}{2} \le \frac{U_z(\Pe)}{U_z(0)} \le \frac{1+\sqrt{S_{\mathrm{dir}}/S_1}}{2}.
      \label{eq:thm5_janus}
    \end{equation}
    For discontinuous axisymmetric fluxes such as the sharp half-coated emitting sphere ($\mathcal{A}=A_0\mathbf{1}_{\cos\theta>0}$, $U_z(0)=-MA_0/(4D)$; consuming convention of \cite{michelin2014} flips the sign of $A_0$) or the antisymmetric zero-net-emission sphere ($\mathcal{A}=A_0\operatorname{sgn}(\cos\theta)$), \eqref{eq:thm5_janus} applies to every smooth $H^{-1/2}(\partial B)$-convergent regularization $\mathcal{A}_\epsilon\in C^\infty(\partial B)$ (Remark~\ref{rem:phoretic_scaling}), yielding the limiting envelopes $-0.4718\le U_z(\Pe)/U_z(0)\le 1.4718$ for half-coated activity ($96.0\%$ of the excess Dirichlet energy and $97.0\%$ of the excess speed budget from $\ell=0$) and $-0.0270\le U_z(\Pe)/U_z(0)\le 1.0270$ for antisymmetric activity.
  \end{enumerate}
  \item \textbf{Chemical Dirichlet-energy ratio and global nonlinear stability:} Whenever the solute Dirichlet dissipation $\Phi_{\sol}:=D\|\nabla c\|_{L^2(\Omega)}^2>0$, defining passive no-slip translation dissipation $\Phi_{\ns}(\bU):=\bU^{\top}R_{\ns}^{\tf}\bU$ and $(\bG_\psi)_{jk}:=\langle\nabla\psi_{\be_j},\nabla\psi_{\be_k}\rangle_{L^2(\Omega)}$, we have $\Phi_{\ns}(\bU)/\Phi_{\sol}\le D^{-1}\lambda_{\max}((R_{\ns}^{\tf})^{-1/2}\bG_\psi(R_{\ns}^{\tf})^{-1/2})$ for all $\Pe\in[0,\infty)$ (for a sphere with \emph{uniform mobility $M$} in unbounded fluid: $\Phi_{\ns}(\bU)/\Phi_{\sol}\le\mu_0 M^2/(Da^2)$, attained at the $\Pe=0$ pure-diffusion endpoint of the dimensionless family for purely dipolar flux $\mathcal{A}=A_1\cos\theta$; for variable mobility $M(\theta)$, the corresponding ratio can strictly exceed $\mu_0\|M\|_\infty^2/(Da^2)$ at the $\Pe=0$ pure-diffusion endpoint and in the general reciprocal Stokes--Dirichlet inequality on $\dot{H}^1(\Omega)$).

  Distinct from the bounded-bath and steady-comoving settings (Cases~I and~II) above, for the global nonlinear stability statements below, consider unsteady regular perturbations $\tilde{c}:=c-c_0\in L^2(\Omega)\cap\dot{H}^1(\Omega)$ (with absolutely continuous $t\mapsto\|\tilde{c}(t)\|_{L^2}^2$, finite $L^2$ variance and Dirichlet energy, and vanishing far-field advection/diffusion flux) of the isotropic base state $c_0(r)=c_\infty+\frac{A_0 a^2}{D}(r^{-1}-R^{-1})$ (with $R^{-1}=0$ on $\R^3\setminus\bar{B}_a$) around a sphere of radius $a$ with uniform mobility $M$ and signed $\Pe:=MA_0 a/D^2$, in either \textup{(i)} the unbounded exterior $\Omega=\R^3\setminus\bar{B}_a$ or \textup{(ii)} the co-moving spherical concentration shell $\Omega_R=\{a<r<R\}$ ($\tilde{c}|_{r=R}=0$) coupled to the unbounded Stokes radial velocity kernels $f_\ell(r/a)$ (Section~\ref{sec:thm5}, Step~4). Setting $X_\ell:=\frac{\ell(28\ell^2+52\ell+21)}{(2\ell-1)(2\ell+1)(2\ell+3)}>1$, exact closed-form integration proves that both the positive-$\Pe$ unbounded modal thresholds
  \begin{equation}
    \Pe_{\glob}^{(\ell)}(\infty) := \frac{8(\ell+1)}{1+\sqrt{X_\ell}}
    = \frac{8(\ell+1)}{1+\sqrt{\dfrac{\ell(28\ell^2+52\ell+21)}{(2\ell-1)(2\ell+1)(2\ell+3)}}} \qquad (\ell\ge 2)
    \label{eq:thm5_peglob}
  \end{equation}
  and the negative-$\Pe$ magnitudes $|\Pe_{\glob}^{(\ell),-}(\infty)|:=8(\ell+1)/(\sqrt{X_\ell}-1)$ are strictly increasing for all $\ell\ge 2$, attaining their unique minima at $\ell=2$: $\Pe_{\glob}^{(2)}(\infty)=\frac{8\sqrt{5530}-280}{41}\approx 7.68077$ (versus the linear $\ell=2$ instability threshold $\Pe_c^{(2)}=12$) and $\Pe_{\glob}^{(2),-}(\infty)=-\frac{8\sqrt{5530}+280}{41}\approx -21.34$. Hence in $\R^3\setminus\bar{B}_a$, whenever $\Pe_{\glob}^{(2),-}(\infty)<\Pe<\Pe_{\glob}^{(2)}(\infty)$ (in particular $0\le\Pe<\Pe_{\glob}^{(2)}(\infty)$), every nonzero perturbation $\tilde{c}\in L^2(\Omega)\cap\dot{H}^1(\Omega)$ having zero instantaneous spherical-harmonic surface dipole $\tilde{c}_{1m}(a,t)=0$ (which is equivalent to $\bU(t)=\bm{0}$ whenever $M\neq 0$, annihilating the $\ell=1$ velocity and production term identically; when $M=0$, $\Pe=0$ and every nonzero perturbation decays unconditionally by pure diffusion) satisfies strict instantaneous $L^2$-energy decay $\frac{\mathrm{d}}{\mathrm{d}t}\|\tilde{c}\|_{L^2}^2<0$. In particular, because the inversion-symmetric even-parity subspace ($\tilde{c}(-\bx,t)=\tilde{c}(\bx,t)$, $\ell\in 2\mathbb{N}_0=\{0,2,4,\dots\}$) is nonlinearly invariant under the coupled dynamics and preserves $\tilde{c}_{1m}(\cdot,t)\equiv 0$ and $\bU(t)\equiv\bm{0}$ for all $t\ge 0$, every nonzero perturbation in this subspace obeys strict monotone $L^2$-energy decay $\frac{\mathrm{d}}{\mathrm{d}t}\|\tilde{c}(t)\|_{L^2}^2<0$ with finite time-integrated gradient dissipation $\int_0^\infty\|\nabla\tilde{c}(t)\|_{L^2}^2\dd t<\infty$, excluding all nonzero steady and time-periodic finite-$L^2\cap\dot{H}^1$ non-translating 3D shaker states (without asserting an exterior exponential decay rate, since no Poincar\'e inequality holds on unbounded $\R^3\setminus\bar{B}_a$). In the co-moving concentration shell $\Omega_R=\{a<r<R\}$ ($c=c_\infty$ on $r=R$, base field $c_0(r)=c_\infty+\frac{A_0 a^2}{D}(r^{-1}-R^{-1})$, unbounded Stokes radial kernels $f_\ell$), domain monotonicity for the finite-shell radial Riesz thresholds $\Pe_{\glob}^{(\ell)}(R/a)$ (Section~\ref{sec:thm5}, Step~4) gives $\Pe_{\glob}^{(\ell)}(R/a)\ge\Pe_{\glob}^{(\ell)}(\infty)\ge\Pe_{\glob}^{(2)}(\infty)$ for all $\ell\ge 2$ and all $R/a>1$; hence the \emph{total} perturbation norm $\|\tilde{c}(t)\|_{L^2(\Omega_R)}$ (across all 3D harmonics $\ell\ge 0$, noting that nonlinear advection can exchange energy among individual modes) decays globally exponentially in time whenever $0\le\Pe<\Pe_{\glob}^{\mathrm{all}}(R/a):=\min_{\ell\ge 1}\Pe_{\glob}^{(\ell)}(R/a)\ge\min\{\Pe_{\glob}^{(1)}(R/a),\Pe_{\glob}^{(2)}(\infty)\}>0$, with exact equality $\Pe_{\glob}^{\mathrm{all}}(R/a)=\Pe_{\glob}^{(1)}(R/a)$ for all $R/a\ge R_*/a\approx 2.9445$ (the analytical sufficient radius where $\Pe_{\glob}^{(1)}(R/a)$ meets the unbounded floor $\Pe_{\glob}^{(2)}(\infty)$, whereas $\Pe_{\glob}^{(1)}(R/a)$ already meets the finite-shell threshold $\Pe_{\glob}^{(2)}(R/a)$ near $R/a\approx 2.3919$; $\Pe_{\glob}^{(1)}(R/a)\sim 6\sqrt{2}/\sqrt{R/a}$ as $R/a\to\infty$).
\end{enumerate}
\end{theorem}

\begin{remark}[Dimensionless scaling, decoupled $\Pe=0$ endpoint, and sharp-step regularizations]
\label{rem:phoretic_scaling}
In Theorem~\ref{thm:phoretic}, the dimensionless system $\partial_{\tilde{t}}\tilde{c}+\Pe\,\tilde{\bu}\cdot\nabla\tilde{c}=\nabla^2\tilde{c}$ (with boundary displacement velocity $\Pe\,\tilde{\bU}$ and normal boundary speed $\Pe\,\tilde{\bu}\cdot\bn$ in diffusive time), $-\partial_{\tilde{n}}\tilde{c}=\tilde{\mathcal{A}}$, and $\tilde{\bu}=\tilde{\bU}+\tilde{\bOm}\times(\tilde{\bx}-\tilde{\bx}_c)+\tilde{M}\nabla_{\tilde{s}}\tilde{c}$ is identically equivalent to the physical dimensional PDE for every $\Pe>0$ and matches the positive-$\Pe$ curves in Figure~\ref{fig:phoretic} for both signs of $M$, while adjoining the decoupled pure-diffusion endpoint $\Pe=0$ where $\nabla^2\tilde{c}=0$ at fixed nonzero $\tilde{\mathcal{A}},\tilde{M}$ and the steady solution is $(\tilde{c}_{\diff},\tilde{\bU}(0))$. For discontinuous Janus fluxes in Part~\textup{(C)(iii)}, whose Legendre coefficients decay as $a_\ell=O(\ell^{-1/2})$ (placing $c_{\diff}|_{\partial B}$ at the $H^{3/2}(\partial B)$ borderline), every smooth axisymmetric regularization $\mathcal{A}_\epsilon\in C^\infty(\partial B)$ converging to $\mathcal{A}$ in $H^{-1/2}(\partial B)$ satisfies \eqref{eq:thm5_janus} with no $m\neq 0$ modes entering $S_{\mathrm{dir}}$ and continuous limits $S_{\mathrm{dir}}(\mathcal{A}_\epsilon)\to S_{\mathrm{dir}}(\mathcal{A})$ and $U_z(0;\mathcal{A}_\epsilon)\to U_z(0;\mathcal{A})$; for general non-axisymmetric $H^{-1/2}(\partial B)$ regularizations, \eqref{eq:thm5_general} applies directly with the full spherical-harmonic Dirichlet energy $\|\nabla c_{\diff}(\mathcal{A}_\epsilon)\|_{L^2}^2$, which converges to the identical axisymmetric limit.
\end{remark}

\begin{remark}[Relation to previous work]
Theorem~\ref{thm:confinement}(A) recovers the isolated rigid tangential bound of Nasouri, Vilfan, and Golestanian \cite{nasouri2021} when $N=1$ and $\Omega=\R^3$, Theorem~\ref{thm:suspension}(D) parallels the single-body internal- and normal-force-dissipation extension of Daddi-Moussa-Ider \textit{et al.}\ \cite{daddimoussaider2023} (see also the interfacial Marangoni-surfer bound of \cite{daddimoussaider2024}), the square-root efficiency form \eqref{eq:thm1_carnot} is the hydrodynamic realization of the Kedem--Caplan and Jiang linear-response bound \cite{kedem1965,jiang2014} with coupling identified by $1-q^2=\Phi_{\refsub}/\Phi_{\ns}$, and the multi-particle concentric-shell variational assembly in Theorem~\ref{thm:composite}(A) builds on the passive extremum principles of Keller, Rubenfeld, and Molyneux \cite{keller1967}. Theorem~\ref{thm:deforming} provides an exact non-perturbative 3D centroid-compliance counterpart to the optimal shape-deformation framework of Avron, Gat, and Kenneth \cite{avron2004}. We also note that unlike $\mu_{\ns}\ge\mu_0/(1-\phi)$, $\mu_{\ps}$ is not bounded below by $\mu_0$ for all shapes (Theorem~\ref{thm:composite}(C) proves $[\mu_{\ps}]_1(r)<-1<0$ for every non-spherical spheroid $r\neq 1$ in longitudinal shear), and that single-sphere surface-inextensible tangential swimmers ($\nabla_s\cdot\bu_s=0$) have $U=0$ and $\bm{S}=\bm{0}$ in isolation as established by Pak and Lauga \cite{pak2014} (see also Farutin \textit{et al.}\ \cite{farutin2013} for amoeboid membrane deformation).
\end{remark}

\section{Proof of Theorem~\ref{thm:suspension}: All-Concentration Active Suspensions}
\label{sec:thm1}

\begin{proof}[Proof of Theorem~\ref{thm:suspension}]
We proceed in seven numbered steps, using standard Korn coercivity \cite{galdi2011,nitsche1981,ciarlet2010}, Lax--Milgram existence \cite{evans2010}, Helmholtz minimum dissipation \cite{helmholtz1868,kim1991}, Lorentz reciprocity \cite{lorentz1896,happel1983,masoud2019}, and Jensen's inequality for the perspective function \cite{boyd2004}.

\emph{Step 1 (Admissible affine spaces and well-posedness).}
Because the closed particles $\bar{B}_i$ are mutually disjoint and separated by positive clearance from one another, from periodic images, and from $\partial\Omega_{\ext}$, and the fluid complement $\Omega_f$ is assumed connected, $\Omega_f$ is a connected bounded (or periodic) Lipschitz domain and standard Bogovski\u{\i} / divergence-free smooth cutoff extensions around each $\bar{B}_i$ guarantee that the affine spaces $\mathcal{V}_{\ns}\subset\mathcal{V}_{\ps}\subset\mathcal{V}_{\void}$ are non-empty closed affine subspaces of divergence-free fields $\bv\in H^1(\Omega_f)$ matching the macroscopic driving ($\bv-\bE^\infty\bx\in H^1_{\mathrm{per}}(Q)$ in a periodic cell, or $\bv|_{\partial\Omega_{\ext}}=\bU_{\mathrm{wall}}$ in a bounded rheometer) and obeying on each $\partial B_i$: (i) rigid motion $\bv=\bV_i^{\mathrm{rig}}$ for $\mathcal{V}_{\ns}$; (ii) rigid normal trace $(\bv-\bV_i^{\mathrm{rig}})\cdot\bn=0$ for $\mathcal{V}_{\ps}$; (iii) zero net volume flux $\int_{\partial B_i}\bv\cdot\bn\dd S=0$ for $\mathcal{V}_{\void}$ (with free $\bU_i,\bOm_i\in\R^3$). On the associated homogeneous difference spaces $\mathcal{V}_\bullet^0$ (zero macroscopic driving), Korn's inequality guarantees coercivity of $\langle\bv,\bw\rangle=2\mu_0\int_{\Omega_f}\be(\bv):\be(\bw)\dd V$ (since $\partial\Omega_{\ext}$ fixes $\bv=\bm{0}$ in a bounded rheometer, while zero cell-mean and $Q$-periodicity exclude nonzero rigid modes in a periodic cell). By Lax--Milgram, each of $\bu_{\ns},\bu_{\ps},\bu_{\void}$ exists uniquely and minimizes $\Phi$ over $\mathcal{V}_{\ns},\mathcal{V}_{\ps},\mathcal{V}_{\void}$, respectively.

\emph{Step 2 (Ordering and no-slip floor).}
The nested inclusions $\mathcal{V}_{\ns}\subset\mathcal{V}_{\ps}\subset\mathcal{V}_{\void}$ yield $0\le\Phi_{\void}\le\Phi_{\ps}\le\Phi_{\ns}$ immediately, and hence $0\preceq\bM_{\void}\preceq\bM_{\ps}\preceq\bM_{\ns}$ on $\R^{3\times 3}_{\mathrm{sym},0}$. In a periodic cell, because $\be(\bV_i^{\mathrm{rig}})=\bm{0}$, the divergence theorem gives $\int_{\Omega_f}\be(\bu_{\ns})\dd V = V\bE^\infty - \sum_i\int_{\partial B_i}\frac{1}{2}(\bV_i^{\mathrm{rig}}\otimes\bn+\bn\otimes\bV_i^{\mathrm{rig}})\dd S = V\bE^\infty$. Applying Cauchy--Schwarz over $\Omega_f$ (volume $|\Omega_f|=(1-\phi)V$) gives
\[
  \Phi_{\ns} = 2\mu_0\int_{\Omega_f}|\be(\bu_{\ns})|^2\dd V \ge \frac{2\mu_0}{(1-\phi)V}\left|\int_{\Omega_f}\be(\bu_{\ns})\dd V\right|^2 = \frac{2\mu_0 V}{1-\phi}|\bE^\infty|^2,
\]
proving $\bM_{\ns}\succeq\frac{\mu_0}{1-\phi}\mathbb{I}_5$.

\emph{Step 3 (Exact kinematic Pythagorean splitting and finite-$\Rey$ floor).}
For $\refsub\in\{\ps,\void\}$, the Euler--Lagrange optimality condition for the minimizer $\bu_{\refsub}\in\mathcal{V}_{\refsub}$ reads
\begin{equation}
  \langle\bu_{\refsub},\bw\rangle = 0 \qquad \forall\,\bw\in\mathcal{V}_{\refsub}^0.
  \label{eq:thm1_orth}
\end{equation}
Equivalently, integrating by parts yields $\langle\bu_{\refsub},\bw\rangle = -\sum_i\int_{\partial B_i}\bw\cdot(\bsig_{\refsub}\bn)\dd S$ (the outer boundary term vanishes on $\partial\Omega_{\ext}$ since $\bw=\bm{0}$ and across opposite faces of $\partial Q$ by periodicity): for $\refsub=\ps$, $(\bsig_{\ps}\bn)_\parallel=\bm{0}$ and zero net force/torque annihilate $\bw\cdot\bn=\bV_i^{\mathrm{rig}}\cdot\bn$; for $\refsub=\void$, $\bsig_{\void}\bn=-p_i^{\void}\bn$ annihilates $\int_{\partial B_i}\bw\cdot\bn\dd S=0$. Now let $\bu\in\mathcal{V}_{\refsub}$ be \emph{any} divergence-free field (including an arbitrary unsteady or turbulent 3D Navier--Stokes solution at any $\Rey\in[0,\infty)$). Then $\bw:=\bu-\bu_{\refsub}\in\mathcal{V}_{\refsub}^0$, so \eqref{eq:thm1_orth} gives the exact Pythagorean identity
\[
  \Phi_{\tot}[\bu] = \Phi(\bu_{\refsub}) + \Phi(\bu-\bu_{\refsub}) \ge \Phi_{\refsub},
\]
with equality iff $\be(\bu-\bu_{\refsub})=\bm{0}$, i.e.\ $\bu=\bu_{\refsub}$. This proves Part~(A).

\emph{Step 4 (Master stress--dissipation parabola).}
Now let $\bu=\bu_{\ns}+\bu_{\act}$ solve steady Stokes flow with force- and torque-free particles. Both $\bu_{\act}$ and $\bu_{\ns}-\bu_{\refsub}$ lie in $\mathcal{V}_{\refsub}^0$, so \eqref{eq:thm1_orth} gives $\langle\bu_{\act},\bu_{\refsub}\rangle=0$, $\langle\bu_{\ns}-\bu_{\refsub},\bu_{\refsub}\rangle=0$, and hence $\Phi(\bu_{\ns}-\bu_{\refsub})=\Phi_{\ns}-\Phi_{\refsub}=:\Delta\Phi\ge 0$. Because $\bu$ is force- and torque-free and $\bu_{\ns}$ is rigid on each $\partial B_i$, integration by parts confirms $P_{\ext}=\langle\bu_{\ns},\bu\rangle$ (in periodic cells, $\int_{\partial Q}(\bE^\infty\bx)\cdot(\bsig(\bu)\bn_Q)\dd S=V\,\bSig_{\eff}^{\dev}:\bE^\infty$ \cite{batchelor1970}) and $P_{\inn}=\langle\bu_{\act},\bu\rangle=\Phi_{\tot}-P_{\ext}$. Setting $c:=-\langle\bu_{\ns}-\bu_{\refsub},\bu_{\act}\rangle=\Phi_{\ns}-P_{\ext}$, Cauchy--Schwarz yields
\[
  c^2 \le \Phi_{\act}\,\Phi(\bu_{\ns}-\bu_{\refsub}) = \Phi_{\act}\,\Delta\Phi.
\]
If $\Delta\Phi=0$, then $c=0$ and $P_{\ext}=\Phi_{\ns}$. For $\Delta\Phi>0$, $\Phi_{\act}\ge c^2/\Delta\Phi$, whence
\[
  \Phi_{\tot} = \Phi_{\ns}+\Phi_{\act}-2c \ge \Phi_{\ns}+\frac{c^2}{\Delta\Phi}-2c = \Phi_{\refsub}+\frac{(c-\Delta\Phi)^2}{\Delta\Phi} = \Phi_{\refsub}+\frac{(P_{\ext}-\Phi_{\refsub})^2}{\Delta\Phi}.
\]
Subtracting $P_{\ext}$ from both sides gives $P_{\inn}=\Phi_{\tot}-P_{\ext}\ge (P_{\ext}-\Phi_{\ns})(P_{\ext}-\Phi_{\refsub})/\Delta\Phi$, establishing \eqref{eq:thm1_parabola}.

\emph{Step 5 (Superfluidity thresholds, deviatoric tensorial bound, and Stokes--Carnot ceiling).}
When $P_{\ext}\le 0$, we have $c=\Phi_{\ns}-P_{\ext}\ge\Phi_{\ns}$ and $(P_{\ext}-\Phi_{\ns})(P_{\ext}-\Phi_{\refsub})\ge\Phi_{\ns}\Phi_{\refsub}$, giving \eqref{eq:thm1_sf}. In a periodic cell, testing against arbitrary symmetric traceless strains $\bE\in\R^{3\times 3}_{\mathrm{sym},0}$ controls the deviatoric active stress $\bSig_{\act}^{\dev}:=\bSig_{\eff}^{\dev}-\bSig_{\ns}^{\dev}$ (an isotropic pressure shift changes $\operatorname{tr}\bSig_{\eff}$ without altering work, force, torque, or dissipation): we have $|V\,\bSig_{\act}^{\dev}:\bE|=|\langle\bu_{\ns}(\bE)-\bu_{\refsub}(\bE),\bu_{\act}\rangle|\le\sqrt{\Phi_{\act}\cdot 2V\,\bE:(\bM_{\ns}-\bM_{\refsub}):\bE}$. This forces $\bSig_{\act}^{\dev}\perp\ker(\bM_{\ns}-\bM_{\refsub})$, i.e.\ $\bSig_{\act}^{\dev}\in\operatorname{Ran}(\bM_{\ns}-\bM_{\refsub})$, under which maximizing over $\bE$ yields $\Phi_{\act}\ge \frac{V}{2}\bSig_{\act}^{\dev}:(\bM_{\ns}-\bM_{\refsub})^+:\bSig_{\act}^{\dev}$; at full deviatoric superfluidity $\bSig_{\eff}^{\dev}=\bm{0}$ ($\bSig_{\act}^{\dev}=-2\bM_{\ns}:\bE^\infty$), this gives the $5\times 5$ tensorial floor.

When $P_{\out}:=-P_{\ext}>0$, \eqref{eq:thm1_parabola} implies $P_{\inn}\ge (P_{\out}+\Phi_{\ns})(P_{\out}+\Phi_{\refsub})/\Delta\Phi>0$, so by AM--GM,
\[
  \frac{1}{\eta_{\mech}} = \frac{P_{\inn}}{P_{\out}}
  \ge \frac{1}{\Delta\Phi}\left(P_{\out}+\frac{\Phi_{\ns}\Phi_{\refsub}}{P_{\out}}+\Phi_{\ns}+\Phi_{\refsub}\right)
  \ge \frac{(\sqrt{\Phi_{\ns}}+\sqrt{\Phi_{\refsub}})^2}{\Phi_{\ns}-\Phi_{\refsub}}
  = \frac{\sqrt{\Phi_{\ns}}+\sqrt{\Phi_{\refsub}}}{\sqrt{\Phi_{\ns}}-\sqrt{\Phi_{\refsub}}},
\]
proving \eqref{eq:thm1_carnot}. Equality holds iff both Cauchy--Schwarz ($\bu_{\act}=\alpha(\bu_{\refsub}-\bu_{\ns})$ for $\alpha>0$) and AM--GM ($P_{\out}=\sqrt{\Phi_{\ns}\Phi_{\refsub}}$) saturate, solving $\alpha\Delta\Phi=\Phi_{\ns}+\sqrt{\Phi_{\ns}\Phi_{\refsub}}$ to yield
\[
  \alpha^* = \frac{\sqrt{\Phi_{\ns}}}{\sqrt{\Phi_{\ns}}-\sqrt{\Phi_{\refsub}}} = \frac{1}{1-\sqrt{\Phi_{\refsub}/\Phi_{\ns}}}.
\]
Because $\bu_{\refsub}-\bu_{\ns}\in\mathcal{V}_{\refsub}^0$ is a force- and torque-free Stokes flow, the optimal active fluid velocity field $\bu_{\act}^*=\alpha^*(\bu_{\refsub}-\bu_{\ns})$ uniquely attains exact equality whenever $\Phi_{\refsub}>0$ and $\Delta\Phi>0$ (under the stated cell-mean gauge in periodic cells, and identically in bounded rheometers). Since $\bu_{\ns}=\bV_i^{\mathrm{rig},\ns}$ on $\partial B_i$, subtracting the induced rigid-motion difference $\alpha^*(\bV_i^{\mathrm{rig},\ps}-\bV_i^{\mathrm{rig},\ns})$ yields an explicit admissible tangential slip $\bu_{s,i}^*=\alpha^*(\bu_{\ps}-\bV_i^{\mathrm{rig},\ps})|_{\partial B_i}$ obeying $\bu_{s,i}^*\cdot\bn=0$ identically on $\partial B_i$. For any spherical or axisymmetric particle, shifting $\bOm_i\mapsto\bOm_i+\boldsymbol{\omega}_i$ and $\bu_{s,i}\mapsto\bu_{s,i}-\boldsymbol{\omega}_i\times(\bx-\bx_i)$ with $(\boldsymbol{\omega}_i\times(\bx-\bx_i))\cdot\bn=0$ on $\partial B_i$ preserves $\bu|_{\partial B_i}$, $\bu$, $\Phi_{\tot}$, $P_{\ext}$, and (by torque-freeness) $P_{\inn}$, so the optimal tangential surface slip is unique precisely modulo the symmetry-axis rigid-rotation kernel $\mathcal{K}_{\ps}$ (and for $\refsub=\void$, $\bu_{s,i}^*=\alpha^*(\bu_{\void}-\bV_i^{\mathrm{rig},\ns})|_{\partial B_i}$ obeys $\int_{\partial B_i}\bu_{s,i}^*\cdot\bn\dd S=0$ and is unique modulo arbitrary rigid-body shifts absorbed into $\bV_i^{\mathrm{rig},*}$). (Note that on connected $\Omega_f$, $\Phi_{\refsub}=0$ forces $\be(\bu_{\refsub})=\bm{0}$, so $\bu_{\refsub}$ is a global rigid motion on $\Omega_f$---hence $\bu_{\refsub}\in\mathcal{V}_{\ns}$ and $\Phi_{\ns}=0$, i.e.\ $\Delta\Phi=0$; thus $\Delta\Phi>0$ automatically implies $\Phi_{\refsub}>0$ in Theorem~\ref{thm:suspension}.)

\emph{Step 6 (Time-averaged chaotic active turbulence).}
Assume that the time or ensemble averages $\overline{\Phi_{\tot}},\overline{\Phi_{\act}},\overline{P_{\ext}},\overline{\Phi_{\ns}},\overline{\Phi_{\refsub}}$ exist and are finite, with positive mean gap $\overline{\Delta\Phi}:=\overline{\Phi_{\ns}}-\overline{\Phi_{\refsub}}>0$ (without assuming $\Delta\Phi(t)>0$ a.e.; note that finiteness of $\overline{\Phi_{\ns}}$ and $\overline{\Phi_{\act}}$ alone does not guarantee existence of $\overline{P_{\ext}}$ for non-convergent oscillatory histories, so existence of all stated averages is imposed explicitly). Starting from the undivided instantaneous Cauchy--Schwarz inequality $|P_{\ext}(t)-\Phi_{\ns}(t)|\le\sqrt{\Phi_{\act}(t)\,\Delta\Phi(t)}$ of Step~4---which holds unconditionally at every instant, including zero-gap instants $\Delta\Phi(t)=0$ where $P_{\ext}(t)=\Phi_{\ns}(t)$ identically---averaging over any finite time window $[0,T]$ (or over the fixed ensemble probability measure) and applying Cauchy--Schwarz yields $|T^{-1}\int_0^T(P_{\ext}(t)-\Phi_{\ns}(t))\dd t|\le T^{-1}\int_0^T|P_{\ext}(t)-\Phi_{\ns}(t)|\dd t\le\sqrt{(T^{-1}\int_0^T\Phi_{\act}(t)\dd t)(T^{-1}\int_0^T\Delta\Phi(t)\dd t)}$, and letting $T\to\infty$ in the Ces\`aro case gives $|\overline{P_{\ext}}-\overline{\Phi_{\ns}}|\le\sqrt{\overline{\Phi_{\act}}\,\overline{\Delta\Phi}}$ without dividing by $\Delta\Phi(t)$ or assuming existence of intermediate absolute-value averages. Dividing by $\overline{\Delta\Phi}>0$ gives $\overline{\Phi_{\act}}\ge(\overline{\Phi_{\ns}}-\overline{P_{\ext}})^2/\overline{\Delta\Phi}$; substituting into the averaged energy identity $\overline{\Phi_{\tot}}=\overline{\Phi_{\ns}}+\overline{\Phi_{\act}}-2(\overline{\Phi_{\ns}}-\overline{P_{\ext}})$ and subtracting $\overline{P_{\ext}}$ directly yields the averaged scalar master parabola, superfluidity active-dissipation floor, and (via Step~5 with barred scalar powers) the averaged efficiency ceiling for $\overline{P_{\out}}/\overline{P_{\inn}}$, without requiring $P_{\out}(t)$ to keep constant sign (when $\Delta\Phi(t)>0$ a.e., the same inequalities follow equivalently from Jensen's inequality for the jointly convex perspective function $(x,y)\mapsto x^2/y$ \cite{boyd2004}). For any constant $\alpha\in\R$, expanding $\Phi(\bu_{\act}-\alpha(\bu_{\refsub}-\bu_{\ns}))$ via Step~4 yields the exact pointwise algebraic identity $\Phi(\bu_{\act}-\alpha(\bu_{\refsub}-\bu_{\ns})) = P_{\inn}-(2\alpha-1)P_{\out}+(\alpha-1)^2\Phi_{\ns}-\alpha^2\Phi_{\refsub}$, which holds unconditionally even at zero-gap instants $\Delta\Phi(t)=0$ (where $\bu_{\refsub}=\bu_{\ns}$, $\Phi_{\ns}=\Phi_{\refsub}=-P_{\out}$, and $P_{\inn}=\Phi_{\act}$). When $\overline{\Phi_{\refsub}}>0$, averaging at $\bar{\alpha}^*:=\sqrt{\overline{\Phi_{\ns}}}/(\sqrt{\overline{\Phi_{\ns}}}-\sqrt{\overline{\Phi_{\refsub}}})$ annihilates $(\bar{\alpha}^*-1)^2\overline{\Phi_{\ns}}-(\bar{\alpha}^*)^2\overline{\Phi_{\refsub}}\equiv 0$ identically, yielding the exact global identity
\[
  \overline{P_{\inn}} - \frac{\sqrt{\overline{\Phi_{\ns}}}+\sqrt{\overline{\Phi_{\refsub}}}}{\sqrt{\overline{\Phi_{\ns}}}-\sqrt{\overline{\Phi_{\refsub}}}}\,\overline{P_{\out}}
  = \overline{\Phi\bigl(\bu_{\act}(t)-\bar{\alpha}^*(\bu_{\refsub}(t)-\bu_{\ns}(t))\bigr)} \ge 0.
\]
Setting $\overline{\Phi_{\mathrm{dev}}}:=\overline{\Phi(\bu_{\act}(t)-\bar{\alpha}^*(\bu_{\refsub}(t)-\bu_{\ns}(t)))}$, for $\overline{P_{\out}}>0$ equality in the averaged scalar ceiling holds \emph{if and only if} $\overline{\Phi_{\mathrm{dev}}}=0$, which moreover forces $|\overline{P_{\out}}-\sqrt{\overline{\Phi_{\ns}}\,\overline{\Phi_{\refsub}}}|\le\sqrt{\overline{\Delta\Phi}}\,\sqrt{\overline{\Phi_{\mathrm{dev}}}}=0$, i.e.\ $\overline{P_{\out}}=\sqrt{\overline{\Phi_{\ns}}\,\overline{\Phi_{\refsub}}}$ automatically. For finite-window time averages or ensemble averages over a fixed probability measure, this holds iff $\bu_{\act}(t)=\bar{\alpha}^*(\bu_{\refsub}(t)-\bu_{\ns}(t))$ a.e./a.s.\ (which automatically forces $\bu_{\act}(t)=\bm{0}$ on any subset of zero-gap instants where $\bu_{\refsub}(t)=\bu_{\ns}(t)$); for infinite-time Ces\`aro averages $\lim_{T\to\infty}T^{-1}\int_0^T(\cdot)\dd t$, it holds iff $\lim_{T\to\infty}T^{-1}\int_0^T\Phi(\bu_{\act}(t)-\bar{\alpha}^*(\bu_{\refsub}(t)-\bu_{\ns}(t)))\dd t=0$ (permitting deviations on finite intervals, zero-density time sets of vanishing Ces\`aro mean-square dissipation, or decaying transients such as $O(e^{-t})$, without asserting autonomous dynamical realizability). (If $\overline{\Phi_{\refsub}}=0$, setting $\alpha=1$ gives $\overline{P_{\inn}}-\overline{P_{\out}}=\overline{\Phi(\bu_{\act}-(\bu_{\refsub}-\bu_{\ns}))}$; vanishing of the right-hand side would force $\overline{P_{\out}}=0$, so $\overline{P_{\out}}/\overline{P_{\inn}}<1$ strictly whenever $\overline{P_{\out}}>0$.) For the periodic deviatoric tensorial bound, assuming existence of $\overline{\bSig_{\act}^{\dev}},\overline{\bM_{\ns}},\overline{\bM_{\refsub}}$ with $\overline{\|\bM_{\ns}\|}<\infty$, applying Cauchy--Schwarz on each finite time window $[0,T]$ (or over the ensemble) to $|V\,\bSig_{\act}^{\dev}(t):\bE|\le\sqrt{\Phi_{\act}(t)}\sqrt{2V\,\bE:(\bM_{\ns}(t)-\bM_{\refsub}(t)):\bE}$ for every constant test strain $\bE\in\R^{3\times 3}_{\mathrm{sym},0}$ and then taking $T\to\infty$ gives $|V\,\overline{\bSig_{\act}^{\dev}}:\bE|\le\sqrt{\overline{\Phi_{\act}}}\sqrt{2V\,\bE:(\overline{\bM_{\ns}}-\overline{\bM_{\refsub}}):\bE}$, proving $\overline{\bSig_{\act}^{\dev}}\in\operatorname{Ran}(\overline{\bM_{\ns}}-\overline{\bM_{\refsub}})$ and $\overline{\Phi_{\act}}\ge\frac{V}{2}\overline{\bSig_{\act}^{\dev}}:(\overline{\bM_{\ns}}-\overline{\bM_{\refsub}})^+:\overline{\bSig_{\act}^{\dev}}$. When $\bE^\infty$ is constant in time, $\overline{\bSig_{\ns}^{\dev}}=\overline{2\bM_{\ns}(t):\bE^\infty}=2\overline{\bM_{\ns}}:\bE^\infty$ holds identically (unlike time-varying $\bE^\infty(t)$, where $\overline{\bM_{\ns}(t):\bE^\infty(t)}\neq\overline{\bM_{\ns}}:\overline{\bE^\infty}$ in general), yielding the averaged tensorial superfluidity floor at $\overline{\bSig_{\eff}^{\dev}}=\bm{0}$.

\emph{Step 7 (Dilute $25/9$ ratio, interfacial dissipation, and bacterial gears).}
For a dilute non-clustered suspension ($\mu_{\ns}/\mu_0=1+\alpha\phi+o(\phi)$, $\mu_{\refsub}/\mu_0=1+\beta\phi+o(\phi)$), expanding $(\sqrt{1+\alpha\phi+o(\phi)}-\sqrt{1+\beta\phi+o(\phi)})/(\sqrt{1+\alpha\phi+o(\phi)}+\sqrt{1+\beta\phi+o(\phi)})=\frac{\alpha-\beta}{4}\phi+o(\phi)$ and $(1+\alpha\phi+o(\phi))^2/((\alpha-\beta)\phi+o(\phi))=\frac{1}{(\alpha-\beta)\phi}+o(\phi^{-1})$ at $(\alpha,\beta)=(\tfrac{5}{2},1)$ (Einstein \cite{einstein1906,einstein1911} and Taylor \cite{taylor1932}) versus $(\tfrac{5}{2},-\tfrac{5}{3})$ (incompressible cavity, Section~\ref{sec:thm2}) gives exact leading ratio $(25/6)/(3/2)=25/9$ (note that microstructure-dependent $O(\phi^2)$ viscosity terms enter at $O(\phi^2)$ in $\eta_{\mech}$ and $O(1)$ in $\Phi_{\act}^{\sfsub}/\Phi_0$, so only the leading terms are configuration-independent). For interfacial or internal dissipation, working on velocity--rigid-motion pairs $(\bv,\{\bV_i^{\mathrm{rig}}\})$ makes the slip $\bv_{s,i}:=(\bv-\bV_i^{\mathrm{rig}})|_{\partial B_i}$ single-valued even on symmetric particles (avoiding any ambiguity on the rotation kernel $\mathcal{K}_{\ps}$, where Navier slip depends on the chosen decomposition). For any closed, lower-semicontinuous nonnegative quadratic form $\Phi_{\mathrm{int}}(\{\bv_{s,i}\})\ge 0$ on $\prod_{i=1}^N H^{1/2}(\partial B_i)$ whose domain $\mathcal{D}_{\mathrm{int}}$ of admissible pairs contains all no-slip pairs $(\bv,\{\bV_i^{\mathrm{rig}}\})$ with $\bv_{s,i}=\bm{0}$ (where $\Phi_{\mathrm{int}}(\bm{0})=0$), the augmented bilinear form $\langle(\bu,\bV),(\bv,\bW)\rangle_{\mathrm{aug}}:=\langle\bu,\bv\rangle+\langle\bu_s,\bv_s\rangle_{\mathrm{int}}$ is a closed symmetric nonnegative semi-inner product on the homogeneous difference space $\mathcal{D}_{\mathrm{int}}^0$ with nullspace $\mathcal{N}_{\mathrm{aug}}:=\{(\bm{0},\{\bW_i^{\mathrm{rig}}\})\in\mathcal{D}_{\mathrm{int}}^0:\Phi_{\mathrm{int}}(\{-\bW_i^{\mathrm{rig}}|_{\partial B_i}\})=0\}$ (since $\Phi(\bw)=0\iff\bw=\bm{0}$ by Korn's inequality; admissibility in $\mathcal{D}_{\mathrm{int}}^0$ restricts $\bW_i^{\mathrm{rig}}\in\mathcal{K}_{\ps}$ for tangential slip, and allows any rigid motion for $\refsub=\void$). Because the space of admissible rigid motions $\mathcal{R}_{\mathrm{adm}}\subset\R^{6N}$ is finite-dimensional, lower semicontinuity of $\Phi_{\mathrm{int}}$ implies coercivity of $\Phi_{\mathrm{int}}$ on the finite-dimensional complement $\mathcal{R}_0^\perp$ of $\mathcal{R}_0:=\{\bW:(\bm{0},\bW)\in\mathcal{N}_{\mathrm{aug}}\}$: any Cauchy sequence in $\mathcal{D}_{\mathrm{int}}^0/\mathcal{N}_{\mathrm{aug}}$ has $\bw_n\to\bw$ in $H^1(\Omega_f)$ (hence $\bw_n|_{\partial B_i}\to\bw|_{\partial B_i}$ in $H^{1/2}(\partial B_i)$) and bounded representatives in $\mathcal{R}_0^\perp$, so $\mathcal{D}_{\mathrm{int}}^0/\mathcal{N}_{\mathrm{aug}}$ is a complete Hilbert space under $\langle\cdot,\cdot\rangle_{\mathrm{aug}}$ (equivalently, the infimum defining the reduced form $\widetilde{\Phi}_{\mathrm{int}}(\bv):=\inf_{\bW\in\mathcal{R}_{\mathrm{adm}}}\Phi_{\mathrm{int}}(\{\bv|_{\partial B_i}-\bW_i\})$ is attained and vanishes identically on $\mathcal{V}_{\ns}$, rendering $\Phi(\bv)+\widetilde{\Phi}_{\mathrm{int}}(\bv)$ closed and strictly coercive in $\bv$). Repeating Steps~3--5 in the quotient Hilbert space $\mathcal{D}_{\mathrm{int}}^0/\mathcal{N}_{\mathrm{aug}}$ leaves $\Phi_{\ns}$ unchanged (attained at $(\bu_{\ns},\{\bV_i^{\mathrm{rig},\ns}\})$ with $\bu_s=\bm{0}$) while guaranteeing $\Phi_{\refsub}^{\mathrm{aug}}=\min_{(\bv,\{\bV_i^{\mathrm{rig}}\})\in\mathcal{D}_{\mathrm{int}}}(\Phi(\bv)+\Phi_{\mathrm{int}}(\{\bv_{s,i}\}))\in[\Phi_{\refsub},\Phi_{\ns}]$, attained by a strictly unique fluid velocity $\bu_{\refsub}^{\mathrm{aug}}$ (with rigid motions unique modulo $\mathcal{N}_{\mathrm{aug}}$). In particular, for Boussinesq--Scriven membrane dissipation $\Phi_{\mathrm{BS}}(\{\bv_{s,i}\})=\sum_i\int_{\partial B_i}(2\mu_s|D_\Gamma^{\dev}(\bv_{s,i})|^2+\kappa_s(\operatorname{div}_\Gamma\bv_{s,i})^2)\dd S$ with $\mu_s,\kappa_s>0$ on compact $C^2$ surfaces $\Gamma_i:=\partial B_i$ (where $P_\Gamma:=\bI-\bn\otimes\bn\in C^1(\Gamma_i)$, $D_\Gamma(\bw):=P_\Gamma\operatorname{sym}(\nabla_\Gamma\bw)P_\Gamma$, $D_\Gamma^{\dev}(\bw):=D_\Gamma(\bw)-\tfrac{1}{2}(\operatorname{tr}D_\Gamma(\bw))P_\Gamma$, and $\operatorname{div}_\Gamma\bw:=\operatorname{tr}D_\Gamma(\bw)$), the surface normal $\bn\in C^1(\Gamma_i)$ and Weingarten map $\mathbf{II}:=\nabla_\Gamma\bn\in C^0(\Gamma_i)$ satisfy $D_\Gamma(\bw)=D_\Gamma(\bw_\parallel)+(\bw\cdot\bn)\mathbf{II}$ and $\Phi_{\mathrm{BS}}(\bw)\ge\min(2\mu_s,2\kappa_s)\|D_\Gamma(\bw)\|_{L^2(\Gamma_i)}^2$; by the surface Korn inequality on compact $C^2$ surfaces and the triangle inequality with bounded $\mathbf{II}\in C^0(\Gamma_i)$, $\|\bw_\parallel\|_{H^1(\Gamma_i)}^2\le C_i'(\|D_\Gamma(\bw)\|_{L^2(\Gamma_i)}^2+\|\bw\|_{L^2(\Gamma_i)}^2)$, so any sequence converging in $H^{1/2}(\Gamma_i)$ (hence in $L^2(\Gamma_i)$) with bounded or Cauchy $\Phi_{\mathrm{BS}}$ has $\bw_\parallel$ bounded or Cauchy in $H^1_{\mathrm{tang}}(\Gamma_i)$. Thus $\Phi_{\mathrm{BS}}$ (extended by $+\infty$ outside its domain) is closed and lower semicontinuous on $H^{1/2}(\Gamma_i)$ precisely on the mixed domain $\{\bw\in H^{1/2}(\Gamma_i):\bw_\parallel\in H^1_{\mathrm{tang}}(\Gamma_i)\}$ for volume-preserving deforming interfaces (containing all rigid-body traces on $C^2$ surfaces with $D_\Gamma(\bW_i^{\mathrm{rig}})\equiv\bm{0}$), and on $H^1_{\mathrm{tang}}(\Gamma_i)$ when restricted to tangential slip $\bw\cdot\bn=0$ (containing all tangential symmetry-axis rigid traces $\bW_i^{\mathrm{rig}}\in\mathcal{K}_{\ps}$ with $D_\Gamma(\bW_i^{\mathrm{rig}})\equiv\bm{0}$). For dilute \emph{shape-preserving} (fixed spherical shape, zero normal boundary velocity) viscous droplets ($\mu_{\refsub}^{\mathrm{aug}}(\lambda)/\mu_0=1+\frac{5\lambda+2}{2(\lambda+1)}\phi+o(\phi)$ \cite{taylor1932}), $\alpha-\beta=\frac{3}{2(\lambda+1)}$ gives $\eta_{\mech}^{\mathrm{aug}}\le\frac{3\phi}{8(\lambda+1)}+o(\phi)$ (whereas unrestricted volume-preserving deformation at $\lambda=1$ admits the undisturbed affine flow everywhere with $\mu_{\refsub}^{\mathrm{aug}}=\mu_0$, yielding $\eta_{\mech}^{\mathrm{aug}}\le\frac{5}{8}\phi+o(\phi)$). Finally, for an immersed rotor $G$ with $\bu=\bOm_g\times\bm{r}$ on $\partial G$ and $\bu=\bm{0}$ on $\partial\Omega_{\ext}$, $\Phi_{\ns}=\Gamma_{\ns}\Omega_g^2$, $\Phi_{\refsub}=\Gamma_{\refsub}\Omega_g^2$, and $P_{\out}=-\langle\bu_{\ns},\bu\rangle=\tau_{\mathrm{load}}\Omega_g$, yielding the gear ceiling from \eqref{eq:thm1_carnot}.
\end{proof}

\section{Proof of Theorem~\ref{thm:composite}: Composite Bounds, Slender Rods, and Lubrication}
\label{sec:thm2}

\begin{proof}[Proof of Theorem~\ref{thm:composite}]
\emph{Step 1 (Exact Lamb $\ell=2$ Dirichlet and Neumann cell rational functions).}
Consider a concentric spherical fluid shell $S=\{a<r<b\}$ with clearance ratio $\lambda=a/b\in(0,1)$ under axisymmetric uniaxial straining $\bE^\infty=\operatorname{diag}(-\tfrac{1}{2},-\tfrac{1}{2},1)$ ($|\bE^\infty|^2=\tfrac{3}{2}$). The $\ell=2$ axisymmetric Stokes streamfunction takes the general Lamb form $\psi(r,\theta)=f(r)\sin^2\theta\cos\theta$ with $f(r)=c_1 r^5+c_2 r^3+c_3+c_4 r^{-2}$ \cite{lamb1932}, giving $u_r=(f/r^2)(3\cos^2\theta-1)$, $u_\theta=-(f'/r)\sin\theta\cos\theta$, pressure $p/\mu_0=(7c_1 r^2+2c_3 r^{-3})(3\cos^2\theta-1)$, normal stress $\sigma_{rr}/\mu_0=(-c_1 r^2+2c_2-6c_3 r^{-3}-8c_4 r^{-5})(3\cos^2\theta-1)$, and shear stress $\sigma_{r\theta}/\mu_0=-(16c_1 r^2+6c_2+6c_3 r^{-3}+16c_4 r^{-5})\sin\theta\cos\theta$. Solving the $4\times 4$ linear boundary-value system for Dirichlet outer driving ($u_r/ (3\cos^2\theta-1)=b/2$, $u_\theta/(\sin\theta\cos\theta)=-3b/2$ at $r=b$) or Neumann outer driving ($\sigma_{rr}/(\mu_0(3\cos^2\theta-1))=1$, $\sigma_{r\theta}/(\mu_0\sin\theta\cos\theta)=-3$ at $r=b$), paired with inner condition $\ns$ ($u_r=u_\theta=0$), $\ps$ ($u_r=\sigma_{r\theta}=0$), or $\void$ ($\sigma_{rr}=\sigma_{r\theta}=0$ modulo constant pressure, i.e.\ $\ell=2$ normal and shear tractions both vanish) at $r=a=\lambda b$, yields the six exact rational cell viscosities:
\begin{align*}
  \mu_D^{\ns}(\lambda) &= \frac{6\lambda^9+6\lambda^8+6\lambda^7+31\lambda^6+31\lambda^5-11\lambda^4-11\lambda^3+4\lambda^2+4\lambda+4}{(1-\lambda)^3(4\lambda^6+16\lambda^5+40\lambda^4+55\lambda^3+40\lambda^2+16\lambda+4)}, \\
  \mu_N^{\ns}(\lambda) &= \frac{48\lambda^{10}+200\lambda^7-336\lambda^5+225\lambda^3+38}{2(1-\lambda)(16\lambda^9+16\lambda^8+16\lambda^7-84\lambda^6-84\lambda^5+84\lambda^4+84\lambda^3+19\lambda^2+19\lambda+19)}, \\
  \mu_D^{\ps}(\lambda) &= \frac{3\lambda^{10}+5\lambda^7-3\lambda^3+2}{(1-\lambda)^3(\lambda+1)(2\lambda^6+4\lambda^5+8\lambda^4+7\lambda^3+8\lambda^2+4\lambda+2)}, \\
  \mu_N^{\ps}(\lambda) &= \frac{(1-\lambda)(24\lambda^9+24\lambda^8+24\lambda^7+64\lambda^6+64\lambda^5+64\lambda^4+64\lambda^3+19\lambda^2+19\lambda+19)}{16\lambda^{10}-40\lambda^7+26\lambda^3+19}, \\
  \mu_D^{\void}(\lambda) &= \frac{3(1-\lambda)(19\lambda^9+19\lambda^8+19\lambda^7-56\lambda^6-56\lambda^5+56\lambda^4+56\lambda^3+16\lambda^2+16\lambda+16)}{38\lambda^{10}+225\lambda^7-336\lambda^5+200\lambda^3+48}, \\
  \mu_N^{\void}(\lambda) &= \frac{3(1-\lambda)(19\lambda^8+38\lambda^7+57\lambda^6+\lambda^5-55\lambda^4+\lambda^3+57\lambda^2+38\lambda+19)}{38\lambda^9+38\lambda^8+38\lambda^7+263\lambda^6+263\lambda^5-73\lambda^4-73\lambda^3+57\lambda^2+57\lambda+57}.
\end{align*}
As $\lambda\to 0^+$ ($\lambda^3=\phi/\psi$), these recover $1+\tfrac{5}{2}\lambda^3$, $1+\lambda^3$, and $1-\tfrac{5}{3}\lambda^3$, respectively. Canceling the common $(1-\lambda)^3$ pole at $\lambda\to 1^-$ yields $\lim_{\lambda\to 1^-}\mu_D^{\ns}(\lambda)/\mu_D^{\ps}(\lambda) = (70/175)/(7/70) = 4$.

\emph{Step 2 (Primal Helmholtz and dual Castigliano multi-particle assembly).}
For any separated sphere configuration with disjoint shells $S_i=B_{b_i}\setminus\bar{B}_i$, pasting the Dirichlet shell solutions (shifted by $\bE^\infty\bx_i$) into $\bu_{\mathrm{trial}}=\bE^\infty\bx$ outside $\bigcup_i B_{b_i}$ produces a globally continuous, piecewise-smooth divergence-free velocity field in $\mathcal{V}_{\mathrm{bc}}$; rotational invariance of each shell makes all five orthonormal $\ell=2$ components of $\bE^\infty$ share the same factor $\mu_D^{\mathrm{bc}}(\lambda)$, so Helmholtz minimum dissipation gives $\mu_{\mathrm{bc}}\le\mu_0(1-\psi+\psi\mu_D^{\mathrm{bc}}(\lambda))$. Dually, pasting the Neumann shell stresses into $\btau_{\mathrm{trial}}=2\mu_0\bE^\infty$ outside $\bigcup_i B_{b_i}$ preserves traction continuity across $\partial B_{b_i}$ ($\nabla\cdot\btau_{\mathrm{trial}}=\bm{0}$ in $H(\operatorname{div};\Omega_f)$) and satisfies the exact dual traction conditions on $\partial B_i$; the complementary minimum dissipation principle \cite{hill1956,keller1967} gives $\mu_{\mathrm{bc}}^{-1}\le\mu_0^{-1}(1-\psi+\psi/\mu_N^{\mathrm{bc}}(\lambda))$. Note that $\mu_N^{\ps}(\lambda)>0$ on $(0,1)$ and vanishes linearly as $\lambda\to 1^-$ (reflecting the thin-film traction jump across a stress-free inner wall), so the Neumann perfect-slip bound is sharpest at low-to-moderate $\lambda\lesssim 0.7$. Substituting \eqref{eq:thm2_cell} into Theorem~\ref{thm:suspension}(B) proves Part~(A).

\emph{Step 3 (Hashin--Shtrikman bounds).}
By the mathematical isomorphism between steady incompressible Stokes flow and incompressible linear elasticity ($\nu=1/2$), any 3D periodic suspension with isotropic passive viscosity tensors ($\bM_{\ns}=\mu_{\ns}\mathbb{I}_5$, $\bM_{\void}=\mu_{\void}\mathbb{I}_5$) obeys $\mu_{\ns}\ge\mu_0(1+\tfrac{3}{2}\phi)/(1-\phi)$ for rigid no-slip inclusions ($\mu_2=\infty$) and $\mu_{\void}\le\mu_0(1-\phi)/(1+\tfrac{2}{3}\phi)$ for incompressible volume-preserving cavities ($\mu_2=0,\kappa_2=\infty$) \cite{hashin1962,hashin1963,milton2002}; the same inequalities hold for the isotropic tensor trace averages $\mu_{\mathrm{bc}}^{\mathrm{iso}}:=\frac{1}{5}\operatorname{tr}(\bM_{\mathrm{bc}})$ of periodic cubic lattices, whereas individual anisotropic realizations (e.g.\ transverse shear of aligned spheroids or single-direction shear of SC) can fall below the isotropic floor. Monotonicity of $x\mapsto (\sqrt{x}-1)/(\sqrt{x}+1)$ on $[1,\infty)$ yields \eqref{eq:thm2_hs}. In any finite periodic cell covered by Theorem~\ref{thm:suspension}(i) with isotropic passive tensors, Theorem~\ref{thm:suspension}(B) guarantees exact attainment of the configuration's optimal efficiency $\eta_{\mech}^{\defsub,*}$, which therefore obeys the lower bound \eqref{eq:thm2_hs} (without asserting equality with its universal right-hand side); for homogenized random media obtained as limits of periodic finite-cell suspensions whose passive effective tensors converge to isotropic limits $\bM_{\ns},\bM_{\void}$, continuity of $(\sqrt{\mu_{\ns}}-\sqrt{\mu_{\void}})/(\sqrt{\mu_{\ns}}+\sqrt{\mu_{\void}})$ transfers \eqref{eq:thm2_hs} to the limiting optimal efficiency values without claiming an infinite-domain maximizing actuation or equality with the right-hand side.

\emph{Step 4 (Exact Eshelby $m=1$ cavity identity, full-interval prolate bounds, and hydrodynamic slender-rod asymptotic).}
Consider an axisymmetric spheroid $(x^2+y^2)/b^2+z^2/a^2=1$ with semi-axes $(a_1,a_2,a_3)=(a,b,b)$, aspect ratio $r=a/b>0$, volume $V_p=\tfrac{4}{3}\pi ab^2$, and $\Delta(\lambda):=\sqrt{a^2+\lambda}\,(b^2+\lambda)$. Define the Eshelby elliptic integrals \cite{eshelby1957} (which have dimensions of inverse length squared, whereas their products with squared semi-axes such as $a^2 I_{11}$, $a^2 I_{12}$, $b^2 I_{12}$, and $b^2 I_{22}$ are dimensionless)
\[
  I_{ij}:=2\pi ab^2\int_0^\infty\frac{\dd\lambda}{(a_i^2+\lambda)(a_j^2+\lambda)\Delta(\lambda)}\qquad(i,j\in\{1,2,3\}),
\]
which satisfy $3a^2 I_{11}+2a^2 I_{12}=4\pi$ and $4b^2 I_{22}+b^2 I_{12}=4\pi$. On the five-dimensional traceless symmetric strain space decomposed into uniaxial extension ($m=0$), longitudinal shear ($m=1$, multiplicity $2$), and transverse strain ($m=2$, multiplicity $2$), the incompressible ($\nu=\tfrac{1}{2}$) Eshelby eigenvalues \cite{eshelby1957} are
\[
  S_0=\frac{3a^2 I_{11}-b^2 I_{12}}{4\pi},\qquad
  S_1=\frac{(a^2+b^2)I_{12}}{4\pi},\qquad
  S_2=\frac{2b^2 I_{22}}{4\pi},
\]
obeying the exact trace identity $S_0+2S_1+2S_2=2$ for every $r>0$ (with $S_0,S_1,S_2\in(0,1)$). For an isolated inclusion $B$ in imposed affine strain $\bE^\infty\bx$, every admissible disturbance $\bu':=\bu-\bE^\infty\bx\in\dot{H}^1(\R^3\setminus\bar{B})$ has the background-subtracted exterior dissipation functional
\[
  \Phi_{\mathrm{ex}}[\bu'] := 2\mu_0\int_{\R^3\setminus\bar{B}}|\be(\bu')|^2\dd V - 4\mu_0\int_{\partial B}\bu'\cdot(\bE^\infty\bn)\dd S - 2\mu_0 V_p|\bE^\infty|^2,
\]
whose Euler--Lagrange equation is homogeneous Stokes flow with zero boundary work $-\int_{\partial B}\delta\bu'\cdot(\bsig(\bu)\bn)\dd S=0$ and whose minimum over each admissible class equals $2\mu_0 V_p|\bE^\infty|^2[\mu_{\mathrm{bc}}]$ ($\mathrm{bc}\in\{\ns,\ps,\void\}$). In particular, any fast-decaying potential-flow trial $\bu_{\mathrm{pot}}=\nabla\Phi$ ($\Phi=\Phi_\infty+\Phi_{\mathrm{pert}}$ with $\nabla\Phi_{\mathrm{pert}}=O(r^{-4})$) satisfies $\Phi_{\mathrm{ex}}[\bu_{\mathrm{pot}}']=2\mu_0\int_{\R^3\setminus\bar{B}}(|\nabla^2\Phi|^2-|\bE^\infty|^2)\dd V-2\mu_0 V_p|\bE^\infty|^2\ge 2\mu_0 V_p|\bE^\infty|^2[\mu_{\ps}]$.
\begin{itemize}[leftmargin=*,nosep]
  \item \emph{Exact longitudinal-shear identity ($m=1$) and $r\to 1^\pm$ jump:} For any $r\neq 1$, the incompressible ellipsoidal cavity ($\mu_{\inn}=0$, uniform internal pressure $p_{\void}$) in longitudinal shear $\bE^\infty=E_{xz}(\be_x\otimes\be_z+\be_z\otimes\be_x)$ has uniform interior strain $\bE^{\inn}=K(\be_x\otimes\be_z+\be_z\otimes\be_x)$ with $K:=(1-S_1(r))^{-1}E_{xz}$ and affine boundary velocity $\bu_{\void}|_{\partial B}=\bE^{\inn}\bx+\bOm^{\inn}\times\bx$ ($\bOm^{\inn}=\Omega_y^{\inn}\be_y$). Under the rigid-motion convention $\bV^{\mathrm{rig}}=\bOm^*\times\bx$ ($\bOm^*=\Omega_y^*\be_y$, so $\be_y\times\bx=(z,0,-x)$) and outward normal $\bn\parallel(x/b^2,y/b^2,z/a^2)$, we compute
  \[
    (\bu_{\void}-\bOm^*\times\bx)\cdot\bn \propto xz\Bigl[K(b^{-2}+a^{-2})+(\Omega_y^{\inn}-\Omega_y^*)(b^{-2}-a^{-2})\Bigr].
  \]
  Because $a^2\neq b^2$, choosing
  \[
    \Omega_y^*:=\Omega_y^{\inn}+(1-S_1(r))^{-1}E_{xz}\frac{a^2+b^2}{a^2-b^2}
  \]
  satisfies $(\bu_{\void}-\bOm^*\times\bx)\cdot\bn\equiv 0$ identically on $\partial B$. Since $\bu_{\void}$ already obeys $(\bsig_{\void}\bn)_\parallel=\bm{0}$ and $\bsig_{\void}\bn=-p^{\void}\bn$ (automatically force- and torque-free), $\bu_{\void}$ uniquely solves the torque-free perfect-slip problem; hence $[\mu_{\ps}]_1(r)=[\mu_{\void}]_1(r)=-(1-S_1(r))^{-1}<-1$ identically for every $r\neq 1$. Since $S_1(r)\to\frac{2}{5}$ continuously as $r\to 1^\pm$ while $a^2=b^2$ forbids rotational matching at exact $r=1$ (where $[\mu_{\ps}]_1(1)=+1$), this proves rigorously $\lim_{r\to 1^\pm}[\mu_{\ps}]_1(r)=-\tfrac{5}{3}$. For the $m=0$ (axisymmetric extension $\bE^\infty=\operatorname{diag}(-\tfrac{1}{2},-\tfrac{1}{2},1)$) and $m=2$ (transverse shear $\bE^\infty=\operatorname{diag}(1,-1,0)$) modes, both $B_r$ and $\bE^\infty\bx$ are invariant under all three coordinate-plane reflections $(x,y,z)\mapsto(\pm x,\pm y,\pm z)$, so the unique minimizer $\bu_{\ps}$ is reflection-symmetric and permits a zero-spin, zero-translation representative ($\bOm^{\ps}=\bm{0}$, $\bU^{\ps}=\bm{0}$) in the perfect-slip kernel for every $r>0$. Thus the $m=0,2$ torque-free perfect-slip problems reduce identically to the fixed-body problem ($\bu\cdot\bn=0$, $(\bsig\bn)_\parallel=\bm{0}$ on $\partial B_r$) with no singular change of rotational kernel at $r=1$; pulling $\R^3\setminus\bar{B}_r$ back to $\R^3\setminus\bar{B}_1$ via the volume-preserving diagonal Piola map $\Phi_r(\hat{\bx})=(r^{-1/3}\hat{x},r^{-1/3}\hat{y},r^{2/3}\hat{z})$ (whose constant Jacobian $J_r$ preserves $\nabla\cdot\hat{\bv}=0$, $\hat{\bv}\cdot\hat{\bn}=0$, and commutes with diagonal $\bE^\infty$) yields a coercive variational problem on the fixed space $\mathcal{V}_{\ps}^{\mathrm{fixed}}(\R^3\setminus\bar{B}_1)$ with coefficients depending smoothly on $r$ near $r=1$, proving $\lim_{r\to 1^\pm}[\mu_{\ps}]_m(r)=[\mu_{\ps}]_m(1)=1$ ($m=0,2$). Combining this with $\lim_{r\to 1^\pm}[\mu_{\ps}]_1(r)=-\tfrac{5}{3}$ proves rigorously $\lim_{r\to 1^\pm}[\mu_{\ps}](r)=\tfrac{1}{5}(1+2(-\tfrac{5}{3})+2)=-\tfrac{1}{15}$ (regularized by slip-amplitude penalties such as Navier slip, whereas pure Boussinesq--Scriven surface shear viscosity does not regularize it since rigid rotation generates zero surface strain).
  \item \emph{Full-interval prolate cavity lower bound ($-\frac{9}{5}$):} Now take a prolate spheroid $r=a/b>1$, setting focal half-length $c:=\sqrt{a^2-b^2}$, $\xi_0:=a/c=r/\sqrt{r^2-1}\in(1,\infty)$, and $L(\xi_0):=\ln\frac{\xi_0+1}{\xi_0-1}=2\ln(r+\sqrt{r^2-1})$. Direct evaluation of the elliptic integrals gives $S_2=\tfrac{1}{2}(1-\frac{b^2 I_{12}}{4\pi})\in(0,\tfrac{1}{2})$ and $\tfrac{1}{2}-S_1=\frac{3a^2 I_{11}-2b^2 I_{12}}{8\pi}=\frac{ab^2}{4}\int_0^\infty\frac{a^2b^2+(3a^2-2b^2)\lambda}{(a^2+\lambda)^2(b^2+\lambda)\Delta(\lambda)}\dd\lambda>0$ for all $a\ge b$, so $S_1(r)\in(0,\tfrac{1}{2})$. (Dually, for oblate spheroids $0<r<1$ with $\zeta:=r/\sqrt{1-r^2}\in(0,\infty)$ and $A(\zeta):=\arctan(1/\zeta)$, exact evaluation gives $S_1(\zeta)=-\tfrac{1}{2}(2\zeta^2+1)[3(\zeta^2+1)(\zeta A-1)+1]$ and $\frac{\mathrm{d}S_1}{\mathrm{d}\zeta}=-\tfrac{3}{2}(10\zeta^4+9\zeta^2+1)(A-R_{\mathrm{ob}}(\zeta))$ with $R_{\mathrm{ob}}(\zeta):=\frac{\zeta(30\zeta^2+17)}{3(10\zeta^4+9\zeta^2+1)}$, where $\frac{\mathrm{d}}{\mathrm{d}\zeta}(A-R_{\mathrm{ob}})=-\frac{4(2\zeta^2+5)}{3(\zeta^2+1)(10\zeta^4+9\zeta^2+1)^2}<0$ on $(0,\infty)$ and $\lim_{\zeta\to\infty}(A-R_{\mathrm{ob}})=0$; hence $A>R_{\mathrm{ob}}$ and $\frac{\mathrm{d}S_1}{\mathrm{d}\zeta}<0$ strictly, proving $S_1(r)\in(\tfrac{2}{5},1)$ for every $0<r<1$.) For $S_0(\xi_0)$, direct differentiation yields $\frac{\mathrm{d}S_0}{\mathrm{d}\xi_0}=\frac{3}{4}(15\xi_0^4-12\xi_0^2+1)(L(\xi_0)-R_1(\xi_0))$ with $R_1(\xi_0):=\frac{2\xi_0(15\xi_0^2-7)}{15\xi_0^4-12\xi_0^2+1}$, where $15\xi_0^4-12\xi_0^2+1>0$ and $\frac{\mathrm{d}}{\mathrm{d}\xi_0}(L-R_1)=-\frac{16(\xi_0^2+1)}{(\xi_0^2-1)(15\xi_0^4-12\xi_0^2+1)^2}<0$ on $(1,\infty)$ with $\lim_{\xi_0\to\infty}(L-R_1)=0$. Thus $L>R_1$ and $\frac{\mathrm{d}S_0}{\mathrm{d}\xi_0}>0$ throughout $(1,\infty)$, proving $0<S_0(r)<\tfrac{2}{5}<\tfrac{1}{2}$ for every prolate $r>1$. By convexity of $s\mapsto(1-s)^{-1}$ on $[0,\tfrac{1}{2}]$ over the polytope $\{S_0,S_1,S_2\in[0,\tfrac{1}{2}]:S_0+2S_1+2S_2=2\}$ (maximum $9$ at $(0,\tfrac{1}{2},\tfrac{1}{2})$, minimum $\tfrac{25}{3}$ at $(\tfrac{2}{5},\tfrac{2}{5},\tfrac{2}{5})$), $-\tfrac{9}{5}<[\mu_{\void}](r)=-\tfrac{1}{5}((1-S_0)^{-1}+2(1-S_1)^{-1}+2(1-S_2)^{-1})\le-\tfrac{5}{3}$ for all $r\ge 1$, hence $[\mu_{\ps}](r)\ge[\mu_{\void}](r)>-\tfrac{9}{5}$.
  \item \emph{Full-interval closed-form prolate potential-flow upper bounds ($m=0,2$):} Normalizing by the focal half-length $c$ in prolate spheroidal coordinates ($\xi\ge\xi_0$),
  \[
    (x,y,z)=\bigl(c\sqrt{(\xi^2-1)(1-\eta^2)}\cos\varphi,\;c\sqrt{(\xi^2-1)(1-\eta^2)}\sin\varphi,\;c\xi\eta\bigr),
  \]
  the exact total potentials $\Phi=\Phi_\infty+\Phi_{\mathrm{pert}}$ (with decaying perturbation $\Phi_{\mathrm{pert}}$ proportional to $Q_2(\xi)$ or $Q_2^2(\xi)$) satisfying $\partial_\xi\Phi|_{\xi_0}=0$ are $\Phi_0=\tfrac{c^2}{3}F_0(\xi)P_2(\eta)$ with $F_0(\xi)=P_2(\xi)-\frac{P_2'(\xi_0)}{Q_2'(\xi_0)}Q_2(\xi)$ and total surface amplitude $F_0(\xi_0)=-[(\xi_0^2-1)Q_2'(\xi_0)]^{-1}$ (from the Wronskian $P_2 Q_2'-P_2' Q_2=-(\xi^2-1)^{-1}$) and $\Phi_2=\tfrac{c^2}{6}F_2(\xi)(1-\eta^2)\cos 2\varphi$ with $F_2(\xi)=P_2^2(\xi)-\frac{P_2^2{}'(\xi_0)}{Q_2^2{}'(\xi_0)}Q_2^2(\xi)$ and total surface amplitude $F_2(\xi_0)=-24[(\xi_0^2-1)Q_2^2{}'(\xi_0)]^{-1}$ (from $P_2^2 Q_2^2{}'-P_2^2{}' Q_2^2=-24(\xi^2-1)^{-1}$) \cite{hobson1931}. Applying Bochner's identity $\Delta|\nabla\Phi|^2=2|\nabla^2\Phi|^2$ on $\xi>\xi_0$ (where the $-|\bE^\infty\bx|^2$ surface integral cancels $-V_p|\bE^\infty|^2$ identically and $\int_{-1}^1\frac{\eta^2(1-\eta^2)}{(\xi_0^2-\eta^2)^2}\dd\eta=\frac{2}{\xi_0}Q_2(\xi_0)$) yields
  \begin{align*}
    [\mu_{\mathrm{pot}}]_0(\xi_0) &= \frac{2\,Q_2(\xi_0)}{\xi_0\bigl[(\xi_0^2-1)Q_2'(\xi_0)\bigr]^2}=2\ln(2r)-3+o(1)\quad(r\to\infty), \\
    [\mu_{\mathrm{pot}}]_2(\xi_0) &= \frac{24}{\bigl[(\xi_0^2-1)Q_2^2{}'(\xi_0)\bigr]^2}\left[\frac{2\,Q_2(\xi_0)}{\xi_0}+\frac{4}{3(\xi_0^2-1)^2}\right].
  \end{align*}
  To prove $[\mu_{\mathrm{pot}}]_2(\xi_0)<2$ over the entire interval $\xi_0\in(1,\infty)$, note that the numerator of $2-[\mu_{\mathrm{pot}}]_2(\xi_0)$ has the sign of the upward-opening quadratic $Q(L):=9\xi_0^3(\xi_0^2-1)^3 L^2-6(\xi_0^2-1)(6\xi_0^6-10\xi_0^4+11\xi_0^2-1)L+4\xi_0(9\xi_0^6-21\xi_0^4+37\xi_0^2-21)$ with vertex $L_{\mathrm{v}}(\xi_0)$. Bounding the power series $L(\xi_0)=2\sum_{k=0}^\infty\frac{1}{(2k+1)\xi_0^{2k+1}}$ termwise for $k\ge 2$ gives $L(\xi_0)<R_{\mathrm{hi}}(\xi_0):=\frac{2}{\xi_0}+\frac{2}{3\xi_0^3}+\frac{2}{5\xi_0^3(\xi_0^2-1)}$ for all $\xi_0>1$, while direct polynomial reduction yields
  \[
    L_{\mathrm{v}}(\xi_0)-R_{\mathrm{hi}}(\xi_0)=\frac{13\xi_0^2-3}{5\xi_0^3(\xi_0^2-1)^2}>0, \qquad
    Q\bigl(R_{\mathrm{hi}}(\xi_0)\bigr)=\frac{8(12\xi_0^2-7)}{25\xi_0^3}>0 \qquad \forall\,\xi_0>1.
  \]
  Since $Q$ is strictly decreasing on $(-\infty,L_{\mathrm{v}}]$, $Q(L(\xi_0))>Q(R_{\mathrm{hi}}(\xi_0))>0$, proving $[\mu_{\mathrm{pot}}]_2(\xi_0)<2$ throughout $(1,\infty)$ (with limits $\tfrac{5}{3}$ at $\xi_0\to\infty$ and $2$ at $\xi_0\to 1^+$). Likewise $[\mu_{\mathrm{pot}}]_0(\xi_0)$ is smooth and finite on $(1,\infty)$ with limit $\tfrac{5}{3}$ as $r\to 1^+$ and $2\ln(2r)-3+o(1)$ as $r\to\infty$, giving $[\mu_{\ps}](r)\le\tfrac{2}{5}+\tfrac{1}{5}[\mu_{\mathrm{pot}}]_0(r)=O(\ln r)$.
\end{itemize}
Finally, setting $t:=r^{-2}$ and $d:=\ln(2r)-\tfrac{3}{2}$ in the exact Eshelby expressions gives $S_0=3dt+(9d+\tfrac{15}{4})t^2+O(t^3\ln r)$, $S_1=\tfrac{1}{2}+(\tfrac{1}{4}-\tfrac{3}{2}d)t+O(t^2\ln r)$, and $S_2=\tfrac{1}{2}-\tfrac{1}{4}t+O(t^2\ln r)$. Inverting term by term yields Jeffery's purely hydrodynamic torque-free no-slip asymptotic
\[
  [\mu_{\ns}](r)=\frac{1}{5}\!\left(\frac{1}{S_0}+\frac{2}{S_1}+\frac{2}{S_2}\right)
  =\frac{r^2}{15d}+\frac{8}{5}-\frac{1}{5d}-\frac{1}{12d^2}+O(r^{-2}\ln r)
  =\frac{r^2}{15\ln(2r)}\bigl(1+O(1/\ln r)\bigr)
\]
\cite{jeffery1922,batchelor1970slender,brenner1974,zuk2017} (distinct from the rotary-Brownian $4r^2/(15\ln 2r)$ value). Subtracting $-\tfrac{9}{5}<[\mu_{\ps}](r)\le O(\ln r)$ gives $[\mu_{\ns}](r)-[\mu_{\ps}](r)=\frac{r^2}{15\ln(2r)}(1+O(1/\ln r))$; substituting into the assumed non-clustered dilute first-order expansions $\mu_{\mathrm{bc}}/\mu_0=1+[\mu_{\mathrm{bc}}](r)\phi+o(\phi)$ ($\phi\to 0^+$ at fixed $r$) proves Part~(C).

\emph{Step 5 (Kinematically coercive network lubrication and interior optimum).}
For each near-contact pair $(i,j)\in\mathcal{E}_\phi$ with periodic-image displacement $\bm{d}_{ij}=\bx_j+\bm{L}_{ij}-\bx_i=(2+\epsilon_{ij})a\,\be_{ij}$, gap $h_{ij}=a\epsilon_{ij}$, sphere translational velocities $\bE^\infty\bx_k+\bU_k$ (with periodic fluctuations $\bU_k\in\R^3$), and relative normal separation velocity $W_{ij}:=(\bU_j-\bU_i+\bE^\infty\bm{d}_{ij})\cdot\be_{ij}$, we obtain a purely local lower bound inside the neck cylinder $C_{ij}=\{r<r_0,\,|z|<h(r)/2\}$ (local cylindrical coordinates $(r,\vartheta,z)$ aligned with $\be_{ij}$, exact spherical gap profile $h(r)=h_{ij}+2(a-\sqrt{a^2-r^2})=h_{ij}+r^2/a+r^4/(4a^3)+O(r^6/a^5)$, fixed $r_0\ll a$ small enough that $\{C_{ij}\}$ are pairwise disjoint) valid for arbitrary multi-contact rigid sphere motions $\{(\bU_k,\bOm_k)\}$. Choose a smooth axisymmetric cutoff $\eta\in C_c^\infty([0,r_0))$ with $\eta\equiv 1$ on $[0,r_0/2]$, set $p'(r):=-\eta(r)r/h(r)^3\le 0$, $p(r):=\int_r^{r_0}(-p'(s))\dd s\ge 0$, and define the axisymmetric, torsion-free, divergence-free Castigliano stress tensor $\btau_{ij}$ supported strictly inside $C_{ij}$ by $\tau_{rr}=\tau_{\vartheta\vartheta}=-p(r)$, $\tau_{rz}(r,z)=p'(r)z$, $\tau_{zz}(r,z)=-p(r)+s_{zz}(r,z)$ with $s_{zz}(r,z):=-\frac{1}{r}\partial_r(rp'(r))\frac{z^2-h(r)^2/4}{2}$, and $\tau_{r\vartheta}=\tau_{z\vartheta}=0$ (which vanishes identically on $r=r_0$, satisfies $s_{zz}=0$ on the spherical caps $z=\pm h(r)/2$, and obeys $\nabla\cdot\btau_{ij}=\bm{0}$). Because $\btau_{ij}$ is axisymmetric and torsion-free around the line joining the two sphere centers, it exerts zero torque about each sphere center and zero transverse force on either spherical cap; consequently, \emph{every} rigid rotation $\bOm_i,\bOm_j$ and \emph{every} transverse translation orthogonal to $\be_{ij}$ contributes identically zero boundary work against $\btau_{ij}\bn_{\out}$, leaving $|\int_{\partial C_{ij}}\bu_{\ns}\cdot(\btau_{ij}\bn_{\out})\dd S|=|F_{ij}||W_{ij}|$ (specifically $\int_{\partial C_{ij}}\bu_{\ns}\cdot(\btau_{ij}\bn_{\out})\dd S=-F_{ij}W_{ij}$). Here the curved-cap radial shear-traction projection contributes $-\frac{\pi}{2}\int_0^{r_0}\eta(r)r^2 h'(r)h(r)^{-2}\dd r=-\frac{\pi}{2}a\ln(1/\epsilon_{ij})+O(a)$ to the axial resultant, giving $F_{ij}=\pi\int_0^{r_0}\eta(r)r^3 h(r)^{-3}\dd r-\frac{\pi}{2}\int_0^{r_0}\eta(r)r^2 h'(r)h(r)^{-2}\dd r=\pi\int_0^{r_0}\eta(r)r^3 h(r)^{-3}\dd r\,(1+O(\epsilon_{ij}\ln(1/\epsilon_{ij})))$, while the axial deviatoric stress $\frac{2}{3}s_{zz}^2$ integrates to $\frac{\pi}{90}\int_0^{r_0}r h(r)^5[\frac{1}{r}(rp'(r))']^2\dd r=\frac{4\pi}{45}a\ln(1/\epsilon_{ij})+O(a)$, giving $\int_{C_{ij}}|\btau_{ij}^{\dev}|^2\dd V=\frac{\pi}{3}\int_0^{r_0}\eta(r)^2 r^3 h(r)^{-3}\dd r\,(1+O(\epsilon_{ij}\ln(1/\epsilon_{ij})))$. Combining these with $\int_0^{r_0}\eta(r)r^3 h(r)^{-3}\dd r=\frac{a}{4\epsilon_{ij}}(1-\frac{3}{2}\epsilon_{ij}\ln(1/\epsilon_{ij})+O(\epsilon_{ij}))$ (the $O(\epsilon_{ij}\ln(1/\epsilon_{ij}))$ spherical-curvature correction from $r^4/(4a^3)$ in $h(r)$), local Castigliano duality on $C_{ij}$ gives $\Phi_{C_{ij}}(\bu_{\ns})\ge 2\mu_0(F_{ij}W_{ij})^2/\int_{C_{ij}}|\btau_{ij}^{\dev}|^2\dd V=\frac{3\pi}{2}\mu_0 a\,\epsilon_{ij}^{-1}W_{ij}^2(1-O(\epsilon_{ij}\ln(1/\epsilon_{ij})))\ge c_1\mu_0 a\,\epsilon_{ij}^{-1}W_{ij}^2$ (recovering \cite{frankel1967}) for a universal constant $c_1>0$ and all sufficiently small $\epsilon_{ij}>0$. Summing over the pairwise-disjoint local necks $\{C_{ij}\}_{(i,j)\in\mathcal{E}_\phi}$ and invoking \eqref{eq:thm2_coercive} (which rules out floppy collective translations canceling affine squeezing, cf.\ \cite{berlyand2007}) yields
\[
  \Phi_{\ns}(\mathcal{C}_\phi) \ge \sum_{(i,j)\in\mathcal{E}_\phi}\Phi_{C_{ij}}(\bu_{\ns})
  \ge c_1\mu_0 a\,\epsilon^{-1}\inf_{\{\bU_i\}}\sum_{(i,j)\in\mathcal{E}_\phi}W_{ij}^2
  \ge c_0 c_1\mu_0 a^3|\bE^\infty|^2\epsilon^{-1}.
\]
Because $\limsup_{\phi\to\phi_{\max}^-}\allowbreak V(\phi)/a^3<\infty$, dividing by $2\mu_0 V(\phi)|\bE^\infty|^2$ proves $\mu_{\ns}(\phi)/\mu_0=\Omega(\epsilon(\phi)^{-1})\to\infty$ as $\phi\to\phi_{\max}^-$. In the conventional cubic unit cells of the three cubic Bravais lattices \cite{nunan1984} ($N$ spheres, coordination number $Z$, $\frac{1}{2}NZ$ distinct undirected nearest-neighbor pairs per cell with $|\bm{d}_{ij}|=(2+\epsilon)a$), every contact axis $\pm\be$ between equivalent sublattices occurs in antipodal pairs $\pm\bm{d}_{ij}$; the elementary identity $((\bU_j-\bU_i)\cdot\be+c)^2+(-(\bU_j-\bU_i)\cdot\be+c)^2=2((\bU_j-\bU_i)\cdot\be)^2+2c^2\ge 2c^2$ proves that $\inf_{\{\bU_i\}}$ in \eqref{eq:thm2_coercive} is attained identically at $\bU_i=\bm{0}$, giving:
\begin{align*}
  \text{SC ($N=1$, $3$ pairs):}\quad &\sum_{\mathcal{E}_\phi} W_{ij}^2 = (2+\epsilon)^2 a^2\bigl(E_{xx}^2+E_{yy}^2+E_{zz}^2\bigr), \\
  \text{BCC ($N=2$, $8$ pairs):}\quad &\inf_{\{\bU_i\}}\sum_{\mathcal{E}_\phi} W_{ij}^2 = \tfrac{32}{9}(2+\epsilon)^2 a^2\bigl(E_{xy}^2+E_{yz}^2+E_{zx}^2\bigr), \\
  \text{FCC ($N=4$, $24$ pairs):}\quad &\inf_{\{\bU_i\}}\sum_{\mathcal{E}_\phi} W_{ij}^2 = 4(2+\epsilon)^2 a^2\Bigl[\tfrac{1}{2}(E_{xx}^2+E_{yy}^2+E_{zz}^2)+2(E_{xy}^2+E_{yz}^2+E_{zx}^2)\Bigr] \\
  &\qquad\qquad\qquad \ge 2(2+\epsilon)^2 a^2|\bE^\infty|^2.
\end{align*}
Thus SC is coercive iff $E_{xx}^2+E_{yy}^2+E_{zz}^2>0$ (vanishing for $xy$ shear and $[111]$ uniaxial extension), BCC is coercive iff $E_{xy}^2+E_{yz}^2+E_{zx}^2>0$ (vanishing for every diagonal traceless $\bE^\infty$, including $\operatorname{diag}(1,-1,0)$ and $[001]$ axial extension), and FCC is coercive for every $\bE^\infty\neq\bm{0}$. Because the normalized superfluidity active-dissipation floor $\Phi_{\act}^{\sfsub,\tang}(\phi)/\Phi_0=\frac{(\mu_{\ns}/\mu_0)^2}{(\mu_{\ns}-\mu_{\ps})/\mu_0}\ge\mu_{\ns}(\phi)/\mu_0$ is continuous and finite on $(0,\phi_{\max})$ and diverges both as $\phi\to 0^+$ (by hypothesis~(i) and Theorem~\ref{thm:suspension}(D)) and as $\phi\to\phi_{\max}^-$, it attains at least one finite interior minimum $\phi_{\mathrm{opt}}\in(0,\phi_{\max})$. Finally, whenever shear-free bubble squeezing obeys $\mu_{\ps}/\mu_0=O(\ln(1/\epsilon))$ \cite{davis1989,barnocky1989}, $\mu_{\ns}/\mu_{\ps}=\Omega(\epsilon^{-1}/\ln(1/\epsilon))$ yields $\eta_{\mech}^{\tang,*}=(\sqrt{\mu_{\ns}/\mu_{\ps}}-1)/(\sqrt{\mu_{\ns}/\mu_{\ps}}+1)=1-O(\sqrt{\epsilon\ln(1/\epsilon)})\to 1$.
\end{proof}

\section{Proof of Theorem~\ref{thm:confinement}: Collective Confinement and Active Ciliary Pumps}
\label{sec:thm3}

\begin{proof}[Proof of Theorem~\ref{thm:confinement}]
\emph{Step 1 ($6N\times 6N$ collective bound).}
Let $\bu_{\ns}(\bW)$ and $\bu_{\ps}(\bW)$ be the quiescent passive no-slip and perfect-slip Stokes flows in $\dot{H}^1(\Omega_f)$ driven by rigid velocities $\bW\in\R^{6N}$ with $\bu=\bm{0}$ on $\partial\Omega_{\ext}$ (decaying at $\infty$ when $\Omega$ is unbounded, and having vanishing self- and mutual boundary work at any open ends so that Lorentz reciprocity holds), noting that $\bu_{\ps}(\bW)\equiv\bm{0}$ iff $\bW\in\mathcal{K}_{\ps}:=\ker\bR_{\ps}$. For any force- and torque-free tangential active flow $\bu$ with rigid velocity $\bV\in\mathcal{K}_{\ps}^\perp$, Lorentz reciprocity gives $\langle\bu,\bu_{\ns}(\bW)\rangle=0$ and perfect-slip orthogonality gives $\langle\bu-\bu_{\ps}(\bV),\bu_{\ps}(\bW)\rangle=0$, so $\langle\bu,\bu_{\ps}(\bW)\rangle=\bV^{\top}\bR_{\ps}\bW$ and $\langle\bu_{\ns}(\bW_1),\bu_{\ps}(\bW_2)\rangle=\bW_1^{\top}\bR_{\ps}\bW_2$. Setting $\bv(\bA):=\bu_{\ps}(\bR_{\ps}^{+}\bA)-\bu_{\ns}(\bR_{\ns}^{-1}\bA)$ for arbitrary $\bA\in\mathcal{K}_{\ps}^\perp$ (where $\bR_{\ps}\bR_{\ps}^{+}\bA=\bA$), direct expansion gives $\langle\bu,\bv(\bA)\rangle=\bV^{\top}\bA$ and $\Phi(\bv(\bA))=\bA^{\top}(\bR_{\ps}^{+}-\bR_{\ns}^{-1})\bA=\bA^{\top}\mathcal{D}_\perp\bA$, where $\mathcal{D}_\perp:=P(\bR_{\ps}^{+}-\bR_{\ns}^{-1})P|_{\mathcal{K}_{\ps}^\perp}$ is the subspace compression onto $\mathcal{K}_{\ps}^\perp$. If $\bV=\bm{0}$, \eqref{eq:thm3_grand} holds trivially ($\Phi(\bu)\ge 0=\bV^{\top}\mathcal{D}_\perp^{-1}\bV$, attained uniquely by $\bu^*=\bm{0}$). For $\bV\in\mathcal{K}_{\ps}^\perp\setminus\{\bm{0}\}$, maximizing the Cauchy--Schwarz lower bound $(\bV^{\top}\bA)^2/\Phi(\bv(\bA))$ over $\bA\in\mathcal{K}_{\ps}^\perp\setminus\{\bm{0}\}$ at $\bA^*=\mathcal{D}_\perp^{-1}\bV\in\mathcal{K}_{\ps}^\perp\setminus\{\bm{0}\}$ yields \eqref{eq:thm3_grand}, attained uniquely by $\bu^*=\bv(\bA^*)$ (which matches $\bV\cdot\bn$ on every $\partial B_i$ and is force-/torque-free since both terms exert generalized force $-\bA^*$).

\emph{Step 2 (Rigorous variational upper bounds on tight-capillary $D_{\ns}(\epsilon)$ and $D_{\ps}(\epsilon)$).}
In cylindrical coordinates $(r,\varphi,z)$ for a sphere of radius $a=R(1-\epsilon)$ centered at $z=0$ inside the cylinder $r\le R$, write $r_s(z)=\sqrt{a^2-z^2}$ and annular gap $h(z)=R-r_s(z)=R\epsilon+\frac{z^2}{2R}+O(R(\epsilon+z^2/R^2)^2)$ for $|z|\le z_0:=\tfrac{1}{2}R$. Define the divergence-free axisymmetric streamfunction trial $\bu=(-\tfrac{1}{r}\partial_z\psi,0,\tfrac{1}{r}\partial_r\psi)$ in the neck $|z|\le z_0$ by
\[
  \psi_{\ns}(r,z)=\frac{1}{2}r_s(z)^2 U\,g_{\ns}(t) - r_s(z)h(z)U\,t^2(t-1), \qquad
  \psi_{\ps}(r,z)=\frac{1}{2}r_s(z)^2 U\,g_{\ps}(t),
\]
where $t:=(R-r)/h(z)\in[0,1]$, $g_{\ns}(t):=3t^2-2t^3$ ($\int_0^1(g_{\ns}'')^2\dd t=12$), and $g_{\ps}(t):=\tfrac{3}{2}t^2-\tfrac{1}{2}t^3$ ($\int_0^1(g_{\ps}'')^2\dd t=3$). On $r=R$ ($t=0$), $\psi=\partial_r\psi=0$ ($\bu=\bm{0}$); on $r=r_s(z)$ ($t=1$), $\psi=\tfrac{1}{2}r_s^2 U$ (matching $\bu\cdot\bn=U n_z$ identically for both, and $\bu=U\hat{\bm{z}}$ identically for $\psi_{\ns}$). Extending smoothly into the caps $|z|>z_0$ where $h(z)\ge(1-\frac{\sqrt{3}}{2})R$ with zero far-field flux ($\psi\to 0$ as $|z|\to\infty$) adds $O(\mu_0 R U^2)$ independent of $\epsilon$. In the neck, $\bigl\|\partial_r u_z - \frac{r_s^2 U}{2rh(z)^2}g''(t)\bigr\|_{L^2(\mathrm{neck})} = O(\epsilon^{1/2})\|\partial_r u_z\|_{L^2(\mathrm{neck})}$, and $\partial_r u_z$ dominates all other strain components by $O(\epsilon^{-1/2})$ in $L^2$. Using $\int_{-\infty}^\infty (\epsilon+\zeta^2/2)^{-3}\dd\zeta = \frac{3\sqrt{2}\pi}{8}\epsilon^{-5/2}$ gives
\[
  D_{\ns}(\epsilon) \le \frac{9\pi^2\sqrt{2}}{4}\mu_0 R\,\epsilon^{-5/2}\bigl(1+O(\epsilon^{1/2})\bigr), \qquad
  D_{\ps}(\epsilon) \le \frac{9\pi^2\sqrt{2}}{16}\mu_0 R\,\epsilon^{-5/2}\bigl(1+O(\epsilon^{1/2})\bigr),
\]
recovering Bungay and Brenner's classic no-slip constant \cite{bungay1973} and proving the $1/4$ perfect-slip factor.

\emph{Step 3 (Rigorous variational lower bounds on $D_{\ns}(\epsilon)$ and $D_{\ps}(\epsilon)$).}
For $\bu_{\ns}$, constant velocity on $\partial B$ and zero velocity on $r=R$ annihilate the boundary term in $2\int_\Omega|\be(\bu_{\ns})|^2\dd V=\int_\Omega|\nabla\bu_{\ns}|^2\dd V+\int_{\partial\Omega}(\bu_{\ns}\cdot\nabla)\bu_{\ns}\cdot\bn_{\out}\dd S$, so $\Phi_{\ns}=\mu_0\int_\Omega|\nabla\bu_{\ns}|^2\dd V\ge\mu_0\int_{-z_0}^{z_0}\dd z\int_0^{2\pi}\dd\varphi\int_{r_s}^R(\partial_r u_z)^2 r\dd r$. By incompressibility on each cap $z'>z$, $\int_{r_s}^R u_z r\dd r=-\tfrac{1}{2}r_s(z)^2 U$; minimizing $\int_{r_s}^R(\partial_r u_z)^2 r\dd r$ with $u_z(r_s)=U, u_z(R)=0$ and fixed flux yields $D_{\ns}(\epsilon)\ge\frac{9\pi^2\sqrt{2}}{4}\mu_0 R\,\epsilon^{-5/2}(1-O(\epsilon^{1/2}))$.

For $D_{\ps}(\epsilon)$, we construct an explicit globally divergence-free Castigliano stress tensor $\btau$ with \emph{identically zero tangential traction on the exact curved sphere $r=r_s(z)$}. Choose a smooth cutoff $\eta\in C_c^\infty(-z_0,z_0)$ with $0\le\eta\le 1$ and $\eta\equiv 1$ on $[-z_0/2,z_0/2]$, set $p_0'(z):=\eta(z)h(z)^{-3}$ ($p_0(z)=\int_0^z p_0'(s)\dd s$), and define in the neck $|z|\le z_0$, $r\in[r_s(z),R]$:
\begin{align*}
  \tau_{zz} &= \tau_{\varphi\varphi}=-p_0(z), &
  \tau_{rz}(r,z) &= \frac{p_0'(z)}{2r}\bigl(r^2-r_s(z)^2\bigr), \\
  \tau_{rr}(r,z) &= -p_0(z)+s_{rr}(r,z), &
  s_{rr}(r,z) &= -\frac{1}{r}\int_{r_s(z)}^r \rho\,\partial_z\tau_{rz}(\rho,z)\dd\rho,
\end{align*}
with $\tau_{r\varphi}=\tau_{z\varphi}=0$, extended into the caps $|z|>z_0$ by constant hydrostatic pressure $\btau=-p_0(\pm z_0)\bI$ (globally $C^1$ since $p_0'(\pm z_0)=p_0''(\pm z_0)=0$). Direct differentiation verifies:
(i) $(\nabla\cdot\btau)_z=-p_0'(z)+\frac{1}{r}\partial_r(r\tau_{rz})\equiv 0$;
(ii) $(\nabla\cdot\btau)_r=\frac{1}{r}\partial_r(r\tau_{rr})-\frac{\tau_{\varphi\varphi}}{r}+\partial_z\tau_{rz}=\frac{1}{r}\partial_r(rs_{rr})+\partial_z\tau_{rz}\equiv 0$;
(iii) on $r=r_s(z)$, $\tau_{rz}=s_{rr}=0$, so $\btau|_{\partial B}=-p_0(z)\bI$ has identically zero tangential traction $(\btau\bn)_\parallel=\bm{0}$;
(iv) in the caps $|z|>z_0$, $\btau^{\dev}\equiv\bm{0}$.
Since $\bu_{\ps}=\bm{0}$ on $r=R$, the outer cylinder contributes zero boundary work, while on $\partial B$ integration by parts yields $F_z[\btau]=\pi\int_{-a}^a p_0'(z)r_s(z)^2\dd z = \pi R^2\int_{-z_0}^{z_0}\eta(z)h(z)^{-3}\dd z\,(1-O(\epsilon))$. Meanwhile $|\btau^{\dev}|^2=2\tau_{rz}^2+\frac{2}{3}s_{rr}^2$ with $\|s_{rr}\|_{L^2}=O(\epsilon^{1/2})\|\tau_{rz}\|_{L^2}$ gives $\int_\Omega|\btau^{\dev}|^2\dd V=\frac{4\pi R}{3}\int_{-z_0}^{z_0}\eta(z)^2 h(z)^{-3}\dd z\,(1+O(\epsilon^{1/2}))$. Castigliano duality \cite{hill1956,keller1967} yields
\[
  D_{\ps}(\epsilon) \ge \frac{2\mu_0 (F_z[\btau])^2}{\int_\Omega|\btau^{\dev}|^2\dd V} \ge \frac{9\pi^2\sqrt{2}}{16}\mu_0 R\,\epsilon^{-5/2}\bigl(1-O(\epsilon^{1/2})\bigr).
\]
Combining Steps~2 and~3 proves \eqref{eq:thm3_capillary}, $\lim_{\epsilon\to 0^+}D_{\ns}/D_{\ps}=4$, and $\lim_{\epsilon\to 0^+}\eta_L^{\max}=3$.

\emph{Step 4 (Active ciliary-pump ceiling).}
Under periodic ports, parallel-flow pressure ports ($\bu\times\bn_{\out}=\bm{0}$, $\bn_{\out}\cdot\bsig\bn_{\out}=-p_\pm$), or full traction ports ($\bsig\bn_{\out}=-p_\pm\bn_{\out}$), the port boundary work reduces identically to $\int_{\Gamma_{\mathrm{in}}\cup\Gamma_{\mathrm{out}}}\bu\cdot(\bsig\bn_{\out})\dd S=p_{\mathrm{in}}Q-p_{\mathrm{out}}Q=-Q\,\Delta P$ for active pumping against adverse pressure rise $\Delta P:=p_{\mathrm{out}}-p_{\mathrm{in}}>0$, giving the exact energy balance $\Phi=P_{\act}-Q\,\Delta P$. Let $\bu_{\ns}$ and $\bu_{\mathrm{slip}}$ be the passive forward Stokes flows minimizing viscous dissipation $\Phi$ at the prescribed volumetric flux $Q>0$ with no-slip versus stress-free condition on $\Gamma_a$, defining the nonnegative resistances $R_{\hyd}^{\mathrm{bc}}:=\min_{Q(\bv)=Q}\Phi(\bv)/Q^2\ge 0$ so that $\Phi_{\ns}=R_{\hyd}^{\ns}Q^2>0$ and $\Phi_{\mathrm{slip}}=R_{\hyd}^{\mathrm{slip}}Q^2\ge 0$, with associated nonnegative pressure-drop Lagrange multipliers $p_{\mathrm{in}}^{\mathrm{bc}}-p_{\mathrm{out}}^{\mathrm{bc}}=R_{\hyd}^{\mathrm{bc}}Q\ge 0$ (strictly positive for $\bu_{\ns}$, while permitting $p_{\mathrm{in}}^{\mathrm{slip}}-p_{\mathrm{out}}^{\mathrm{slip}}=0$ and a strain-free plug flow $\bu_{\mathrm{slip}}$ with $\Phi_{\mathrm{slip}}=0$ when $R_{\hyd}^{\mathrm{slip}}=0$, in which case $\langle\bu_{\act},\bu_{\mathrm{slip}}\rangle=0$ holds trivially since $\be(\bu_{\mathrm{slip}})\equiv\bm{0}$). Decomposing $\bu=\bu_{\ns}+\bu_{\act}$ (with $Q(\bu_{\act})=0$ and $\bu_{\act}\cdot\bn=0$ on $\Gamma_a$), we have $\langle\bu_{\act},\bu_{\mathrm{slip}}\rangle=0$ and $\langle\bu_{\ns},\bu\rangle=\int_{\partial\Omega}\bu_{\ns}\cdot(\bsig(\bu)\bn_{\out})\dd S=(p_{\mathrm{in}}-p_{\mathrm{out}})Q=-Q\Delta P$ (since $\bu_{\ns}=\bm{0}$ on $\Gamma_{\mathrm{wall}}\cup\Gamma_a$), so $P_{\out}:=-\langle\bu_{\ns},\bu\rangle=Q\Delta P>0$ and Theorem~\ref{thm:suspension}(B) gives \eqref{eq:thm3_pump} immediately. Equality at fixed $Q>0$ requires AM--GM saturation $P_{\out}=Q\Delta P=\sqrt{\Phi_{\ns}\Phi_{\mathrm{slip}}}=Q^2\sqrt{R_{\hyd}^{\ns}R_{\hyd}^{\mathrm{slip}}}$, i.e.\ $\Delta P^*=Q\sqrt{R_{\hyd}^{\ns}R_{\hyd}^{\mathrm{slip}}}$, with optimal active flow $\bu_{\act}^*=\alpha^*(\bu_{\mathrm{slip}}-\bu_{\ns})$ unique up to any divergence-free, strain-free, zero-flux tangential rigid-body motion compatible with the boundary conditions on $\Gamma_{\mathrm{wall}}$ and $\Gamma_a$. When $R_{\hyd}^{\mathrm{slip}}=0$, \eqref{eq:thm1_parabola} gives $P_{\act}\ge Q\Delta P(1+\Delta P/(QR_{\hyd}^{\ns}))$, so $\eta_{\mathrm{pump}}\le (1+\Delta P/(QR_{\hyd}^{\ns}))^{-1}<1$, with equality attained along $\bu_{\act}=(1+\Delta P/(QR_{\hyd}^{\ns}))(\bu_{\mathrm{slip}}-\bu_{\ns})$ and approaching $1^-$ as $\Delta P/(QR_{\hyd}^{\ns})\to 0^+$.

In a 2D channel of height $H$ and length $L$ with one ciliated wall under periodic or parallel-flow pressure ports, the fully developed passive Poiseuille profiles $u_x^{\ns}(y)=\frac{p_{\mathrm{in}}-p_{\mathrm{out}}}{2\mu_0 L}y(H-y)$ and $u_x^{\mathrm{slip}}(y)=\frac{p_{\mathrm{in}}-p_{\mathrm{out}}}{2\mu_0 L}(H^2-y^2)$ satisfy $\bu\times\bn_{\out}=\bm{0}$ and $\sigma_{xx}=-p_\pm$ identically on $x=\pm L/2$ for every $L/H>0$, giving $R_{\hyd}^{\ns}=12\mu_0 L/H^3$, $R_{\hyd}^{\mathrm{slip}}=3\mu_0 L/H^3$, $R_{\hyd}^{\ns}/R_{\hyd}^{\mathrm{slip}}=4$, and $\eta_{\mathrm{pump}}\le (2-1)/(2+1)=1/3$ exactly. (By contrast, under full zero-tangential-traction ports $\bsig\bn_{\out}=-p_\pm\bn_{\out}$, Poiseuille flow violates $\sigma_{xy}=0$ at the ends, introducing entrance-length deviations at finite $L/H$ while recovering $1/3$ as $L/H\to\infty$.) Finally, for a cylindrical pipe of length $L\gg R$ with $M=O(1)$ fully ciliated full-circumference axial segments totaling length $fL$ ($f\in(0,1)$), where $R_{\hyd}^{\ns}=\frac{8\mu_0 L}{\pi R^4}$ under periodic or parallel-flow ports (and $\frac{8\mu_0 L}{\pi R^4}(1+O(R/L))$ under full zero-tangential-traction ports), matching variational bounds control the $2M$ transition regions: (i) for an upper bound on $R_{\hyd}^{\mathrm{slip}}$, smoothly patching Poiseuille flow on the passive segments (length $(1-f)L$) to uniform plug flow $u_z=Q/(\pi R^2)$ on the ciliated segments across $O(R)$-wide divergence-free transition zones adds $O(M\mu_0 Q^2/R^3)$ dissipation, giving $R_{\hyd}^{\mathrm{slip}}/R_{\hyd}^{\ns}\le 1-f+O(R/L)$; (ii) for a matching lower bound, choosing a smooth cutoff $\eta(z)\in[0,1]$ supported strictly inside the passive segments ($\eta\equiv 1$ outside $O(R)$ neighborhoods of the segment junctions---and, under full zero-tangential-traction ports $\bsig\bn_{\out}=-p_\pm\bn_{\out}$, also vanishing in $O(R)$ neighborhoods of the inlet and outlet ports so that $\tau_{rz}=0$ and $\tau_{zz}=-p_0$ (indeed $\btau=-p_0\bI$) on $\Gamma_{\mathrm{in}}\cup\Gamma_{\mathrm{out}}$---so $\int_0^L\eta\dd z=(1-f)L-O(MR)$ and $|\eta'|=O(1/R)$) and setting $p_0'(z):=-\eta(z)$, $\tau_{rz}=\frac{p_0'(z)}{2}r$, $\tau_{zz}=\tau_{\vartheta\vartheta}=-p_0(z)$, $\tau_{rr}=-p_0(z)-\frac{p_0''(z)}{6}r^2$ yields a globally $C^1$ divergence-free Castigliano stress tensor with identically zero tangential traction on $\Gamma_a$, giving $R_{\hyd}^{\mathrm{slip}}\ge 2\mu_0(\int_0^L\eta\dd z)^2/(\frac{\pi R^4}{4}\int_0^L\eta^2\dd z+O(MR^5))=R_{\hyd}^{\ns}(1-f-O(R/L))$. Hence $R_{\hyd}^{\mathrm{slip}}/R_{\hyd}^{\ns}=1-f+O(R/L)$ and $\eta_{\mathrm{pump}}\le (1-\sqrt{1-f})/(1+\sqrt{1-f})+O(R/L)$.
\end{proof}

\section{Proof of Theorem~\ref{thm:deforming}: Volume-Preserving Deforming Swimmers}
\label{sec:thm4}

\begin{proof}[Proof of Theorem~\ref{thm:deforming}]
\emph{Step 1 (Riesz representation and exact zero torque coupling).}
Because the fluid exterior $\Omega_f$ is connected (with either far-field decay in $\dot{H}^1(\R^3\setminus\bar{B})$ or non-empty homogeneous no-slip outer wall $\partial\Omega_{\ext}$), Korn's inequality ensures that $\langle\cdot,\cdot\rangle$ is a strictly positive-definite inner product on $\mathcal{H}_0=\{\bv\in\dot{H}^1(\Omega_f):\nabla\cdot\bv=0,\allowbreak\bv|_{\partial\Omega_{\ext}}=\bm{0},\allowbreak\int_{\partial B}\bv\cdot\bn\dd S=0\}$, and the centroid-velocity functional $\ell_k(\bv):=|B|^{-1}\int_{\partial B}(x_k-x_{c,k})(\bv\cdot\bn)\dd S$ is continuous by the Sobolev trace theorem \cite{evans2010,galdi2011}. By Riesz representation, there exists a unique $\bu_{\cm,k}\in\mathcal{H}_0$ satisfying $\langle\bu_{\cm,k},\bv\rangle=\ell_k(\bv)$ for all $\bv\in\mathcal{H}_0$, whose Stokes Euler--Lagrange equation carries boundary traction $\bsig(\bu_{\cm,k})\bn=-(p_{0,k}+(x_k-x_{c,k})/|B|)\bn$ on $\partial B$ with Lagrange multiplier $p_{0,k}\in\R$. Integrating over $\partial B$ gives net force $\bF(\bu_{\cm,k})=-\be_k$ and net torque $\bT(\bu_{\cm,k})=-|B|^{-1}\int_B(\bx-\bx_c)\times\be_k\dd V=\bm{0}$ by definition of the centroid $\bx_c$.

\emph{Step 2 (Schur-complement projection and pseudoinverse).}
Let $\mathcal{S}_{\ns}:=\operatorname{span}\{\bu_{\ns}(\bW):\allowbreak\bW\in\R^6\}\subset\mathcal{H}_0$. By Lorentz reciprocity, a homogeneous Stokes flow $\bu\in\mathcal{H}_0$ is force- and torque-free iff $\bu\perp\mathcal{S}_{\ns}$ (arbitrary non-Stokes solenoidal fields in $\mathcal{H}_0$ need not satisfy this equivalence). For any rigid motion $\bW=(\bV,\bOm)\in\R^6$, the divergence theorem inside $B$ gives
\[
  \langle\bu_{\cm,k},\bu_{\ns}(\bW)\rangle = \ell_k(\bu_{\ns}(\bW)) = \frac{1}{|B|}\int_B \nabla\cdot\bigl[(x_k-x_{c,k})(\bV+\bOm\times(\bx-\bx_c))\bigr]\dd V = V_k,
\]
with identically zero torque coupling because $\int_B(\bx-\bx_c)\dd V=\bm{0}$. Therefore the orthogonal projection of $\bu_{\cm,k}$ onto $\mathcal{S}_{\ns}^\perp$ is $\bw_k=\bu_{\cm,k}-\bu_{\ns}^{\tf}(\be_k)$, where $\bu_{\ns}^{\tf}(\be_k)\in\mathcal{S}_{\ns}$ is the passive torque-free no-slip flow exerting hydrodynamic force $-\be_k$ on $B$. Because both $\bu_{\cm,k}$ and $\bu_{\ns}^{\tf}(\be_k)$ are homogeneous Stokes flows in $\mathcal{H}_0$ exerting identical force $-\be_k$ and zero torque on $B$, each projected Riesz representative $\bw_k$ is itself a homogeneous force- and torque-free Stokes flow in $\mathcal{H}_0\cap\mathcal{S}_{\ns}^\perp$. Its $3\times 3$ Gram matrix is $\langle\bw_j,\bw_k\rangle=(\bC_{\cm}-\mathcal{M}_{\ns}^{TT})_{jk}=(\mathcal{G}_{\defsub})_{jk}\succeq 0$. For every homogeneous force- and torque-free Stokes flow $\bu\in\mathcal{H}_0$ (which satisfies $\bu\perp\mathcal{S}_{\ns}$), $(\bU_{\cm})_k=\langle\bu,\bw_k\rangle$; in particular, any $\bA\in\ker(\mathcal{G}_{\defsub})$ gives $\Phi(\sum_k A_k\bw_k)=\bA^{\top}\mathcal{G}_{\defsub}\bA=0$, forcing $\sum_k A_k\bw_k\equiv\bm{0}$ and hence $\bA\cdot\bU_{\cm}=0$, so every attainable centroid velocity lies in $\operatorname{Ran}(\mathcal{G}_{\defsub})$. Orthogonal projection of $\bu$ onto $\operatorname{span}\{\bw_1,\bw_2,\bw_3\}$ yields \eqref{eq:thm4_def}, attained uniquely by the homogeneous force- and torque-free Stokes flow $\bu_{\defsub}^*=\sum_{k=1}^3 A_k^*\bw_k$ with $\bA^*=\mathcal{G}_{\defsub}^{+}\bU_{\cm}$.

\emph{Step 3 (Ordering $\bC_{\cm}\succeq\mathcal{M}_{\ps}^{TT}$ and force/velocity sphere-rigidity classification).}
For any $\bF\in\R^3$, let $\bu_{\ps}^{\tf}(\bF)\in\mathcal{H}_0$ be the passive torque-free perfect-slip flow exerting hydrodynamic force $-\bF$ on $B$, which has rigid translation $\bV_{\ps}=\mathcal{M}_{\ps}^{TT}\bF$ and dissipation $\Phi(\bu_{\ps}^{\tf}(\bF))=\bF^{\top}\mathcal{M}_{\ps}^{TT}\bF$. Because $\bu_{\ps}^{\tf}(\bF)\cdot\bn=(\bV_{\ps}+\bOm_{\ps}\times(\bx-\bx_c))\cdot\bn$ on $\partial B$, we have $\langle\bu_{\ps}^{\tf}(\bF),\sum_k F_k\bu_{\cm,k}\rangle=\bF\cdot\bV_{\ps}=\bF^{\top}\mathcal{M}_{\ps}^{TT}\bF$. Cauchy--Schwarz yields
\[
  (\bF^{\top}\mathcal{M}_{\ps}^{TT}\bF)^2 \le (\bF^{\top}\mathcal{M}_{\ps}^{TT}\bF)(\bF^{\top}\bC_{\cm}\bF) \implies \bF^{\top}\bC_{\cm}\bF \ge \bF^{\top}\mathcal{M}_{\ps}^{TT}\bF,
\]
with equality iff $\bu_{\ps}^{\tf}(\bF)=\sum_k F_k\bu_{\cm,k}$, i.e.\ iff $\bu_{\ps}^{\tf}(\bF)$ has purely affine normal traction $-(p_0+\bF\cdot(\bx-\bx_c)/|B|)\bn$ on $\partial B$. Hence $\mathcal{G}_{\defsub}\succeq\mathcal{G}_{\tang}\succeq 0$, giving $\operatorname{Ran}(\mathcal{G}_{\tang})\subseteq\operatorname{Ran}(\mathcal{G}_{\defsub})$ and \eqref{eq:thm4_compare} by the dual quadratic representation $\bU^{\top}\mathcal{G}^{+}\bU=\sup_{\bF\in\R^3}(2\bF^{\top}\bU-\bF^{\top}\mathcal{G}\bF)$ for $\bU\in\operatorname{Ran}(\mathcal{G})$ (with $\Phi_{\min}^{\tang}(\bU_{\cm})$ attained uniquely for every $\bU_{\cm}\in\operatorname{Ran}(\mathcal{G}_{\tang})$, including when $\mathcal{G}_{\tang}$ is singular, by the force- and torque-free tangential flow $\bu_{\tang}^*=\bu_{\ps}^{\tf}(\bF^*)-\bu_{\ns}^{\tf}(\bF^*)$ with $\bF^*=\mathcal{G}_{\tang}^{+}\bU_{\cm}$, which achieves centroid velocity $\mathcal{G}_{\tang}\bF^*=\bU_{\cm}$ and dissipation $(\bF^*)^{\top}\mathcal{G}_{\tang}\bF^*=\bU_{\cm}^{\top}\mathcal{G}_{\tang}^{+}\bU_{\cm}$). To translate the equality criterion to a prescribed centroid velocity $\bU_{\cm}\in\operatorname{Ran}(\mathcal{G}_{\tang})\setminus\{\bm{0}\}$, set $H:=\bC_{\cm}-\mathcal{M}_{\ps}^{TT}\succeq 0$ so that $\mathcal{G}_{\defsub}=\mathcal{G}_{\tang}+H$. If $\Phi_{\min}^{\defsub}(\bU_{\cm})=\Phi_{\min}^{\tang}(\bU_{\cm})$, pick any $\bF_{\defsub}\in\R^3$ solving $\mathcal{G}_{\defsub}\bF_{\defsub}=\bU_{\cm}$ (for instance $\bF_{\defsub}=\mathcal{G}_{\defsub}^{+}\bU_{\cm}$, giving $\Phi_{\min}^{\defsub}(\bU_{\cm})=\bF_{\defsub}^{\top}\mathcal{G}_{\defsub}\bF_{\defsub}=\bF_{\defsub}^{\top}\bU_{\cm}$) and test the dual representation $\Phi_{\min}^{\tang}(\bU_{\cm})=\sup_{\bF\in\R^3}(2\bF^{\top}\bU_{\cm}-\bF^{\top}\mathcal{G}_{\tang}\bF)$ at $\bF=\bF_{\defsub}$:
\[
  \Phi_{\min}^{\tang}(\bU_{\cm})
  \ge 2\bF_{\defsub}^{\top}\bU_{\cm}-\bF_{\defsub}^{\top}(\mathcal{G}_{\defsub}-H)\bF_{\defsub}
  = \Phi_{\min}^{\defsub}(\bU_{\cm})+\bF_{\defsub}^{\top}H\bF_{\defsub}.
\]
Equality therefore forces $\bF_{\defsub}^{\top}H\bF_{\defsub}=0$, and since $H\succeq 0$ this implies $H\bF_{\defsub}=\bm{0}$ and hence $\mathcal{G}_{\tang}\bF_{\defsub}=(\mathcal{G}_{\defsub}-H)\bF_{\defsub}=\bU_{\cm}$. Conversely, if there exists $\bF\in\R^3$ with $\mathcal{G}_{\tang}\bF=\bU_{\cm}$ and $\bF^{\top}H\bF=0$, then $H\succeq 0$ implies $H\bF=\bm{0}$, so $\mathcal{G}_{\defsub}\bF=(\mathcal{G}_{\tang}+H)\bF=\bU_{\cm}$ and $\Phi_{\min}^{\defsub}(\bU_{\cm})=\bF^{\top}\bU_{\cm}=\Phi_{\min}^{\tang}(\bU_{\cm})$. (When $\mathcal{G}_{\tang}\succ 0$, $\mathcal{G}_{\tang}\bF=\bU_{\cm}$ determines $\bF^*=\mathcal{G}_{\tang}^{-1}\bU_{\cm}$ uniquely; when $\mathcal{G}_{\tang}$ is singular, testing $\bF^*=\mathcal{G}_{\tang}^{+}\bU_{\cm}$ alone is insufficient in general, whereas $\bF_{\defsub}=\mathcal{G}_{\defsub}^{+}\bU_{\cm}$ yields the exact criterion above.) For a sphere in $\R^3\setminus\bar{B}$, the Hadamard--Rybczynski perfect-slip flow \cite{hadamard1911,rybczynski1911,lamb1932} has $\bsig_{\ps}\bn=-\frac{3\mu_0 U}{a}\cos\theta\,\hat{\bm{r}}=-\frac{3\mu_0 U}{a^2}x_z\bn$, which is exactly linear, proving $\bC_{\cm}=\mathcal{M}_{\ps}^{TT}=(4\pi\mu_0 a)^{-1}\bI_3$ and $\eta_L^{\defsub,*}=\eta_L^{\tang,*}=1/2$ (and in a concentric spherical shell of outer radius $R$, spherical symmetry preserves $\bsig_{\ps}\bn\propto x_z\bn$, hence $\bC_{\cm}=\mathcal{M}_{\ps}^{TT}$, while the concentric-shell drag ratio obeys $D_{\ns}^{\mathrm{shell}}(a/R)/D_{\ps}^{\mathrm{shell}}(a/R)>3/2$ for all $a/R\in(0,1)$ \cite{happel1983}, yielding a strictly higher confined Lighthill ceiling while preserving zero optimal deformation gain).

\emph{Step 4 (Broadside thin-disk limit $\beta=b/a\to 0^+$).}
Let $B_\beta=\{\rho^2/a^2+z^2/b^2<1\}$ ($b=\beta a$, $\Omega_\beta=\R^3\setminus\bar{B}_\beta$) converge to the flat disk $D_a=\{z=0,\rho<a\}$ ($\Omega_0=\R^3\setminus\bar{D}_a$), using cylindrical coordinates $(\rho,\vartheta,z)$. Oberbeck's exact oblate-spheroid drag \cite{oberbeck1876,happel1983} gives $\lim_{\beta\to 0^+}D_{\ns}(\beta)=16\mu_0 a$, so $D_{\ps}(\beta)\le D_{\ns}(\beta)$ implies $\limsup_{\beta\to 0^+}D_{\ps}(\beta)\le 16\mu_0 a$. For the matching lower bound, let $\bu_{\ns}^{(\beta)},\bu_{\ps}^{(\beta)}\in\dot{H}^1(\Omega_\beta)$ solve the unit-speed ($U=1$) axial translation problems, and set $\bw_\beta:=\bu_{\ps}^{(\beta)}-\bu_{\ns}^{(\beta)}$. Since $\bw_\beta\cdot\bn=0$ on $\partial B_\beta$ and $B_\beta$ is strictly convex (second fundamental form $\mathbf{II}\succ 0$), integrating $2|\be(\bw_\beta)|^2=|\nabla\bw_\beta|^2+\partial_j w_{\beta,i}\partial_i w_{\beta,j}$ by parts gives
\[
  \|\nabla\bw_\beta\|_{L^2(\Omega_\beta)}^2 + \int_{\partial B_\beta}\bw_\beta\cdot\mathbf{II}\,\bw_\beta\dd S = 2\|\be(\bw_\beta)\|_{L^2(\Omega_\beta)}^2 \le \frac{D_{\ns}(\beta)}{\mu_0}\le 6\pi a,
\]
and likewise $\|\nabla\bu_{\ns}^{(\beta)}\|_{L^2(\Omega_\beta)}^2=D_{\ns}(\beta)/\mu_0\le 6\pi a$, yielding the $\beta$-independent gradient bound $\|\nabla\bu_{\ps}^{(\beta)}\|_{L^2(\Omega_\beta)}\le 2\sqrt{6\pi a}$. To pass to the limit across the varying domains $\Omega_\beta$, choose an exhausting sequence of smooth compact subsets $K_1\Subset K_2\Subset\cdots\Subset\Omega_0$ ($\bigcup_m K_m=\Omega_0$). For each fixed $m$, $K_m\subset\Omega_\beta$ for all sufficiently small $\beta>0$; moreover, on the fixed exterior $\{|\bx|>2a\}\subset\Omega_\beta$, the Hardy--Sobolev inequality yields a $\beta$-independent bound on $\|\bu_{\ps}^{(\beta)}\|_{L^6(\{|\bx|>2a\})}$, which together with $\|\nabla\bu_{\ps}^{(\beta)}\|_{L^2(\Omega_\beta)}\le 2\sqrt{6\pi a}$ bounds $\|\bu_{\ps}^{(\beta)}\|_{H^1(K_m)}$ uniformly in $\beta$ for each fixed $m$. By weak compactness in $H^1(K_m)$ and diagonal extraction along a subsequence $\beta_n\to 0^+$, there exists a divergence-free field $\bu_0\in H^1_{\mathrm{loc}}(\Omega_0)$ such that $\bu_{\ps}^{(\beta_n)}\rightharpoonup\bu_0$ weakly in $H^1(K_m)$ for every $m\ge 1$ (and weakly in $\dot{H}^1(\{|\bx|>2a\})$, ensuring decay at infinity). By weak lower semicontinuity on each fixed $K_m$, $\Phi_{K_m}(\bu_0)\le\liminf_{n\to\infty}\Phi_{K_m}(\bu_{\ps}^{(\beta_n)})\le\liminf_{n\to\infty}D_{\ps}(\beta_n)$ and $\|\nabla\bu_0\|_{L^2(K_m)}\le 2\sqrt{6\pi a}$; letting $m\to\infty$ by monotone convergence proves $\bu_0\in\dot{H}^1(\Omega_0)$ and $\Phi_{\Omega_0}(\bu_0)\le\liminf_{n\to\infty}D_{\ps}(\beta_n)$.

To identify the face traces of $\bu_0$ on $D_a^\pm$, take any test function $\varphi\in C_c^\infty(\R^3)$ supported over the interior of $D_a$ ($\operatorname{supp}\varphi\subset\{\rho<a-\eta\}$ for some $\eta>0$). On $\Omega_{\beta_n}^+:=\Omega_{\beta_n}\cap\{z>0\}$, the divergence theorem with $\bu_{\ps}^{(\beta_n)}\cdot\bn=n_z$ ($n_z\dd S=\dd A$) gives $\int_{\Omega_{\beta_n}^+}\bu_{\ps}^{(\beta_n)}\cdot\nabla\varphi\dd V=-\int_{D_a}\varphi(\rho,\vartheta,h_{\beta_n}(\rho))\dd A\to -\int_{D_a}\varphi(\rho,\vartheta,0)\dd A$, where $h_{\beta_n}(\rho):=\beta_n\sqrt{a^2-\rho^2}$. For any $\delta>0$, splitting $\Omega_{\beta_n}^+$ into $\{z>\delta\}$ (where $\operatorname{supp}\varphi\cap\{z>\delta\}\Subset\Omega_0$, so $\bu_{\ps}^{(\beta_n)}\rightharpoonup\bu_0$ weakly in $H^1$) and the thin sliver $S_{\beta_n,\delta}:=\{h_{\beta_n}(\rho)<z<\delta,\,\rho<a-\eta\}$, 1D vertical integration from $\{a<z<2a\}$ bounds $\|\bu_{\ps}^{(\beta_n)}\|_{L^2(S_{\beta_n,\delta})}=O(\sqrt{\delta})$ uniformly in $n$; letting $n\to\infty$ and then $\delta\to 0^+$ yields $\int_{\{z>0\}}\bu_0\cdot\nabla\varphi\dd V=-\int_{D_a}\varphi(\rho,\vartheta,0)\dd A$, proving $u_{0,z}|_{D_a^+}=1$ a.e.\ (and identically $u_{0,z}|_{D_a^-}=1$ on $D_a^-$). Meanwhile, Oberbeck's limiting disk flow $\bu_{\mathrm{disk}}\in\dot{H}^1(\R^3)$ is the single-layer Oseen potential of the normal force density $\Delta f_z^{\mathrm{disk}}(\rho)\hat{\bm{z}}=\frac{8\mu_0}{\pi\sqrt{a^2-\rho^2}}\hat{\bm{z}}\in L^{4/3}(D_a)$ on $D_a$, whose 2D Fourier representation gives $\widehat{\bsig}_{\perp z}(\bm{k}_\perp,z)=\frac{i\bm{k}_\perp\widehat{\Delta f_z^{\mathrm{disk}}}}{2}|z|e^{-k_\perp|z|}$; hence on the entire plane $\{z=0^\pm\}$, its tangential traction vanishes identically ($\bsig_{\perp z}(\bu_{\mathrm{disk}})|_{z=0^\pm}\equiv\bm{0}$) while its normal traction is $\sigma_{zz}(\bu_{\mathrm{disk}})|_{z=0^\pm}=\mp\tfrac{1}{2}\Delta f_z^{\mathrm{disk}}\mathbf{1}_{D_a}\in L^{4/3}(\R^2)$. Applying the $H(\operatorname{div})$ Green identity separately on the two smooth half-spaces $\R^3_\pm:=\{\pm z>0\}$ against $\bv:=\bu_0-\bu_{\mathrm{disk}}\in\dot{H}^1(\R^3_\pm)$ (whose trace satisfies $\bv|_{z=0^\pm}\in\dot{H}^{1/2}(\R^2)\hookrightarrow L^4(\R^2)$ with $v_z|_{D_a^\pm}=0$ a.e., so the $L^{4/3}$--$L^4$ pairing is an exact Lebesgue integral vanishing identically on $D_a$) yields $\langle\bu_{\mathrm{disk}},\bv\rangle_{\R^3_+}=\langle\bu_{\mathrm{disk}},\bv\rangle_{\R^3_-}=0$, hence $\langle\bu_{\mathrm{disk}},\bu_0-\bu_{\mathrm{disk}}\rangle_{\Omega_0}=0$ and $\Phi_{\Omega_0}(\bu_0)\ge\Phi_{\Omega_0}(\bu_{\mathrm{disk}})=16\mu_0 a$. This proves $\lim_{\beta\to 0^+}D_{\ps}(\beta)=16\mu_0 a$, $\lim_{\beta\to 0^+}\mathcal{M}_{\ps,zz}^{TT}(\beta)=\frac{1}{16\mu_0 a}$, and $\lim_{\beta\to 0^+}\eta_L^{\tang,*}(\beta)=0$.

Conversely, on the limiting zero-thickness planar screen $D_a=\{z=0,\rho<a\}$ carrying normal stress jump $\Delta f_z(\rho)=\frac{3}{2\pi a^2}\sqrt{1-\rho^2/a^2}\in C^{0,1/2}_c(\bar{D}_a)$, the single-layer Oseen convolution $\bu_{\cm,z}^{\mathrm{screen}}(\bx):=\int_{D_a}\bm{G}(\bx-\bx')(\Delta f_z(\rho')\hat{\bm{z}})\dd A'$ \cite{kim1991} belongs to $\dot{H}^1(\R^3)\cap C^0(\R^3)$, is divergence-free throughout $\R^3$, and by the 2D Hankel Parseval identity has exact global dissipation
\begin{align*}
  \bC_{\cm,zz}^{\mathrm{screen}} &:= \Phi_{\R^3}(\bu_{\cm,z}^{\mathrm{screen}})
  = \frac{1}{8\pi\mu_0}\iint_{D_a\times D_a}\frac{\Delta f_z(\bm{r})\,\Delta f_z(\bm{r}')}{|\bm{r}-\bm{r}'|}\dd A\dd A' \\
  &= \frac{4\pi^2}{8\pi\mu_0 a}\int_0^\infty F_{\cm}(k)^2\dd k = \frac{3}{40\mu_0 a},
\end{align*}
where $F_{\cm}(k)=\frac{3}{2\pi}\int_0^1\sqrt{1-s^2}\,J_0(ks)\,s\dd s=\frac{3}{2\pi}\frac{\sin k-k\cos k}{k^3}$ and $\int_0^\infty\frac{(\sin k-k\cos k)^2}{k^6}\dd k=\frac{\pi}{15}$. Restricting $\bu_{\cm,z}^{\mathrm{screen}}$ to $\Omega_\beta$ yields an admissible trial in $\mathcal{H}_0(\Omega_\beta)$ ($\int_{\partial B_\beta}\bu_{\cm,z}^{\mathrm{screen}}\cdot\bn\dd S=\int_{B_\beta}\nabla\cdot\bu_{\cm,z}^{\mathrm{screen}}\dd V=0$) with $\Phi_{\Omega_\beta}(\bu_{\cm,z}^{\mathrm{screen}})\le\frac{3}{40\mu_0 a}$; by the divergence theorem inside $B_\beta$ and dominated convergence as $\beta\to 0^+$, $\ell_z(\bu_{\cm,z}^{\mathrm{screen}})=|B_\beta|^{-1}\int_{B_\beta}u_z^{\mathrm{screen}}\dd V\to\int_{D_a}\Delta f_z\,u_z^{\mathrm{screen}}(\rho,0)\dd A=\frac{3}{40\mu_0 a}$. Hence $\bC_{\cm,zz}(\beta)=\sup_{\bv\in\mathcal{H}_0(\Omega_\beta)}\ell_z(\bv)^2/\Phi_{\Omega_\beta}(\bv)$ rigorously satisfies $\liminf_{\beta\to 0^+}\bC_{\cm,zz}(\beta)\ge\frac{3}{40\mu_0 a}=\frac{6}{5}\cdot\frac{1}{16\mu_0 a}$ and $\liminf_{\beta\to 0^+}\eta_L^{\defsub,*}(\beta)\ge\frac{1}{5}$ (matching the exact planar-screen value $\eta_L^{\defsub,*,\mathrm{screen}}=\frac{1}{5}$), proving \eqref{eq:thm4_disk}.
\end{proof}

\section{Proof of Theorem~\ref{thm:phoretic}: Nonlinear Finite-P\'eclet Phoretic Laws}
\label{sec:thm5}

\begin{proof}[Proof of Theorem~\ref{thm:phoretic}]
\emph{Step 1 (Advection-annihilation Hilbert-sphere identity).}
Write $\hat{c}:=c-c_\infty$. In Case~I (bounded lab-frame bath $\Omega(t)=\Omega_{\mathrm{lab}}\setminus\bar{B}(t)$ with $\hat{c}|_{\partial\Omega_{\mathrm{lab}}}=0$), because the phoretic slip $M\nabla_s c$ is purely tangential, the moving boundary $\partial B(t)$ has normal speed equal to $\bu\cdot\bn$. By Reynolds transport theorem \cite{batchelor1967} (with outward normal from $\Omega(t)$ equal to $-\bn$ on $\partial B(t)$),
\[
  \frac{\mathrm{d}}{\mathrm{d}t}\int_{\Omega(t)}\frac{1}{2}\hat{c}^2\dd V
  = \int_{\Omega(t)}\hat{c}\,\partial_t c\dd V - \frac{1}{2}\int_{\partial B(t)}\hat{c}^2(\bu\cdot\bn)\dd S.
\]
Substituting $\partial_t c=-\bu\cdot\nabla\hat{c}+D\nabla^2\hat{c}$ and integrating by parts using $\nabla\cdot\bu=0$ and $\hat{c}|_{\partial\Omega_{\mathrm{lab}}}=0$ yields $-\int_{\Omega(t)}\hat{c}\,\bu\cdot\nabla\hat{c}\dd V=+\frac{1}{2}\int_{\partial B(t)}\hat{c}^2(\bu\cdot\bn)\dd S$, canceling the moving-boundary transport term \emph{identically}. Meanwhile Green's identity gives $D\int_{\Omega(t)}\hat{c}\nabla^2\hat{c}\dd V=-D\|\nabla c\|_{L^2(\Omega(t))}^2+\int_{\partial B(t)}\hat{c}\mathcal{A}\dd S=-D\|\nabla c\|_{L^2}^2+D\langle\nabla c,\nabla c_{\diff}\rangle_{L^2}$. Thus
\[
  \frac{\mathrm{d}}{\mathrm{d}t}\int_{\Omega(t)}\frac{1}{2}\hat{c}^2\dd V + D\|\nabla c\|_{L^2(\Omega(t))}^2 = D\langle\nabla c,\nabla c_{\diff}\rangle_{L^2(\Omega(t))}.
\]
For steady flow (or upon time-averaging $\frac{1}{T}\int_0^T\dd t$ as $T\to\infty$ with uniformly bounded $\int_{\Omega(t)}\hat{c}^2\dd V$), completing the square gives \eqref{eq:thm5_sphere} (in the dimensionless one-parameter formulation $\partial_{\tilde{t}}\tilde{c}+\Pe\,\tilde{\bu}\cdot\nabla\tilde{c}=\nabla^2\tilde{c}$, the identical cancellation holds with factor $\Pe$ on both advective and moving-boundary terms for all $\Pe>0$, while at the adjoined endpoint $\Pe=0$ the steady solution is $\tilde{c}=\tilde{c}_{\diff}$ and \eqref{eq:thm5_sphere} holds trivially). In Case~II (unbounded steady comoving frame), integrating $\Pe\,\hat{\tilde{c}}\,\tilde{\bu}_{\mathrm{com}}\cdot\nabla\hat{\tilde{c}}=\hat{\tilde{c}}\nabla^2\hat{\tilde{c}}$ over $\Omega_R=B_R(\tilde{\bx}_c)\setminus\bar{B}$ uses $\tilde{\bu}_{\mathrm{com}}\cdot\bn=0$ on $\partial B$ and sends $R\to\infty$ along a sequence where the $\Pe$-weighted $S_R$-integrals vanish (identically at $\Pe=0$, where the advective term vanishes and $\hat{\tilde{c}}_{\diff}=O(R^{-1}), |\partial_{\tilde{r}}\tilde{c}_{\diff}|=O(R^{-2})$), yielding \eqref{eq:thm5_sphere} identically.

\emph{Step 2 (Lorentz reciprocity and all-$\Pe$ envelope).}
Let $\bu_{\ns}^{\tf}(\be)$ be the passive torque-free no-slip Stokes flow driven by unit translation $\be$ (exerting force $-R_{\ns}^{\tf}\be$ and zero torque on $B$). Applying Lorentz reciprocity against the force- and torque-free phoretic flow $\bu$ ($\bu=\bU+\bOm\times(\bx-\bx_c)+M\nabla_s c$ on $\partial B$, which holds classically since $\bu\in\dot{H}^1(\Omega)$ and $c|_{\partial B}\in H^{3/2}(\partial B)$, $M\in W^{1,\infty}(\partial B)$) gives
\[
  \be\cdot R_{\ns}^{\tf}\bU = \int_{\partial B}(M\nabla_s c)\cdot\bm{f}_{\ns,\parallel}^{\tf}(\be)\dd S
  = -\int_{\partial B} c\,\nabla_s\cdot\bigl(M\bm{f}_{\ns,\parallel}^{\tf}(\be)\bigr)\dd S
  = -\int_\Omega \nabla c\cdot\nabla\psi_{\be}\dd V.
\]
Subtracting $\frac{1}{2}\be\cdot R_{\ns}^{\tf}\bU(0)=-\frac{1}{2}\langle\nabla c_{\diff},\nabla\psi_{\be}\rangle$ and applying Cauchy--Schwarz with \eqref{eq:thm5_sphere} establishes \eqref{eq:thm5_general}. In Case~I for unsteady trajectories, applying the same identity at each instant $t$ yields for any $\bw\in\R^3$, $|\bw^{\top}R_{\ns}^{\tf}(t)(\bU(t)-\tfrac{1}{2}\bU(0,t))| = |\langle\nabla c(t)-\tfrac{1}{2}\nabla c_{\diff}(t),\allowbreak\nabla\psi_{\bw}(t)\rangle| \le \|\nabla c(t)-\tfrac{1}{2}\nabla c_{\diff}(t)\|_{L^2}\sqrt{\bw^{\top}\bG_\psi(t)\bw}$; optimizing over $\bw=(R_{\ns}^{\tf}(t))^{-1}(\bU(t)-\tfrac{1}{2}\bU(0,t))$ and time-averaging with Part~\textup{(A)} (assuming existence of the stated long-time averages, or taking $\limsup_{T\to\infty}\allowbreak T^{-1}\int_0^T(\cdot)\dd t$ unconditionally since $T^{-1}\int_0^T\|\nabla c(t)-\tfrac{1}{2}\nabla c_{\diff}(t)\|_{L^2}^2\dd t\allowbreak=\frac{1}{4}T^{-1}\int_0^T\|\nabla c_{\diff}(t)\|_{L^2}^2\dd t\allowbreak+O(T^{-1})$ by bounded variance) proves \eqref{eq:thm5_unsteady}.

\emph{Step 3 (Spherical corollaries).}
For a sphere of radius $a$ with uniform $M$ in $\R^3\setminus\bar{B}_a$, $R_{\ns}^{\tf}=6\pi\mu_0 a\bI_3$, $\bm{f}_{\ns}^{\tf}(\be_z)=-\frac{3\mu_0}{2a}\be_z$, and $\nabla_s\cdot(M\bm{f}_{\ns,\parallel}^{\tf})=\frac{3\mu_0 M}{a^2}\cos\theta$, hence $\psi_{\be_z}(r,\theta)=\frac{3\mu_0 Ma}{2r^2}\cos\theta$ and $\|\nabla\psi_{\be_z}\|_{L^2}^2=\frac{6\pi\mu_0^2 M^2}{a}$. For any axisymmetric flux $\mathcal{A}=A_0\sum_{\ell\ge 0}a_\ell P_\ell(\cos\theta)$, the diffusive field $c_{\diff}(r,\theta)-c_\infty=\frac{A_0 a}{D}\sum_{\ell\ge 0}\frac{a_\ell}{\ell+1}(a/r)^{\ell+1}P_\ell(\cos\theta)$ gives $\|\nabla c_{\diff}\|_{L^2}^2=\frac{4\pi a^3 A_0^2}{D^2}S_{\mathrm{dir}}$ with $S_{\mathrm{dir}}=\sum_{\ell\ge 0}\frac{a_\ell^2}{(2\ell+1)(\ell+1)}$, and $U_z(0)=-\frac{MA_0 a_1}{3D}$.
\begin{itemize}[leftmargin=*,nosep]
  \item \emph{Isotropic sphere ($a_0=1$, $a_{\ell\ge 1}=0$):} In Case~II, $\bU(0)=\bm{0}$ and $S_{\mathrm{dir}}=1$ give $|\bU(\Pe)|\le \frac{\sqrt{4\pi a^3 A_0^2/D^2}\sqrt{6\pi\mu_0^2 M^2/a}}{12\pi\mu_0 a}=\frac{|MA_0|}{\sqrt{6}D}$. (Moreover, when $M\neq 0$ and $A_0\neq 0$, the unique unconstrained maximizers of $|\langle\nabla\hat{c},\allowbreak\nabla\psi_{\be_z}\rangle|$ on the weakly compact Hilbert ball $\mathcal{B}:=\{\hat{c}\in\dot{H}^1(\Omega):\allowbreak\|\nabla\hat{c}-\tfrac{1}{2}\nabla c_{\diff}\|_{L^2}\le\tfrac{1}{2}\|\nabla c_{\diff}\|_{L^2}\}$ satisfy $\hat{c}^*_\pm(a,\theta)=\frac{A_0 a}{2D}(1\pm\sqrt{3/2}\cos\theta)$, which becomes strictly negative near $\theta=\pi$ or $\theta=0$ for emitting spheres $A_0>0$; because $\{\hat{c}\in\dot{H}^1(\Omega):\hat{c}\ge 0\text{ a.e.}\}$ is weakly closed in $\dot{H}^1(\Omega)$, incorporating PDE positivity $c\ge c_\infty$ strictly lowers the ceiling below $1/\sqrt{6}$.) For chaotic trajectories in Case~I with inverse wall-clearance ratio $\delta_{\mathrm{wall}}:=\sup_{t\ge 0} a/\operatorname{dist}(B(t),\partial\Omega_{\mathrm{lab}})\to 0^+$ ($\delta_{\mathrm{wall}}<\tfrac{1}{2}$, i.e.\ uniformly distant walls), set $R:=a(1+\delta_{\mathrm{wall}}^{-1})>3a$ so that $B_a(\bx_c(t))\subset B_{2a}(\bx_c(t))\subset B_R(\bx_c(t))\subset\Omega_{\mathrm{lab}}\subset\R^3$ for every $t\ge 0$. Four exact domain-monotonicity and Pythagorean estimates hold uniformly in $t$ for \emph{any} bounded Lipschitz bath $\Omega_{\mathrm{lab}}$:
  \begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*,nosep]
    \item \emph{Drag sandwich:} Extending velocity fields by $\bm{0}$ across $B_R\setminus\bar{B}_a\subset\Omega(t)\subset\R^3\setminus\bar{B}_a$, Helmholtz minimum dissipation gives
    \[
      6\pi\mu_0 a\bI_3 = R_{\ns}^{\tf,\infty} \preceq R_{\ns}^{\tf}(t) \preceq R_{\ns}^{\tf,\mathrm{shell}}(R) = 6\pi\mu_0 a\bigl(1+\tfrac{9}{4}(a/R)+O((a/R)^2)\bigr)\bI_3,
    \]
    where the concentric-shell drag factor is exact.
    \item \emph{Diffusive Dirichlet energy:} By domain monotonicity of the dual Dirichlet functional on $B_R\setminus\bar{B}_a\subset\Omega(t)\subset\R^3\setminus\bar{B}_a$, $\frac{4\pi a^3 A_0^2}{D^2}(1-a/R)\le\|\nabla c_{\diff}(t)\|_{L^2(\Omega(t))}^2\le\|\nabla c_{\diff}^\infty\|_{L^2(\R^3\setminus\bar{B}_a)}^2=\frac{4\pi a^3 A_0^2}{D^2}$.
    \item \emph{Reciprocal harmonic matrix $\bG_\psi(t)$:} Extending $\bu_{\ns}^{\tf}(\be;t)$ by $\bm{0}$ outside $\Omega(t)$ and integrating by parts against the torque-free free-space Stokes flow $\bu_{\ns}^{\tf,\infty}(\be)$ on $\R^3\setminus\bar{B}_a$ gives $\langle\bu_{\ns}^{\tf}(\be;t),\bu_{\ns}^{\tf,\infty}(\be)\rangle_{\R^3\setminus\bar{B}_a}=\be^{\top}R_{\ns}^{\tf,\infty}\be$, hence the exact Pythagorean identity
    \[
      \Phi_{\R^3\setminus\bar{B}_a}\bigl(\bu_{\ns}^{\tf}(\be;t)-\bu_{\ns}^{\tf,\infty}(\be)\bigr) = \be^{\top}\bigl(R_{\ns}^{\tf}(t)-R_{\ns}^{\tf,\infty}\bigr)\be = O(\mu_0 a\,\delta_{\mathrm{wall}}).
    \]
    On the fixed annulus $A_{2a}:=B_{2a}(\bx_c(t))\setminus\bar{B}_a(\bx_c(t))$, the shifted Stokes flow $\tilde{\bw}:=\bu_{\ns}^{\tf}(\be;t)-\bu_{\ns}^{\tf,\infty}(\be)-\bOm(t)\times(\bx-\bx_c(t))$ (where $\bOm(t)$ is the passive torque-free angular velocity of $\bu_{\ns}^{\tf}(\be;t)$ on $\partial B_a$) has identical stress $\bsig(\tilde{\bw})=\bsig(\bu_{\ns}^{\tf}(t)-\bu_{\ns}^{\tf,\infty})$, vanishes on $\partial B_a$, and obeys $\|\be(\tilde{\bw})\|_{L^2(A_{2a})}^2=O(a\,\delta_{\mathrm{wall}})$; Korn's inequality and local up-to-the-boundary Cattabriga Stokes regularity on the interior sub-annulus $B_{3a/2}(\bx_c(t))\setminus\bar{B}_a(\bx_c(t))\Subset A_{2a}$ \cite[Ch.~IV]{galdi2011} (giving $H^1(A_{2a})\to H^2(B_{3a/2}\setminus\bar{B}_a)\to H^{1/2}(\partial B_a)$) yield $\|\delta\bm{f}_{\be,\parallel}(t)\|_{H^{1/2}(\partial B_a)}=O((\mu_0/a)\delta_{\mathrm{wall}}^{1/2})$ (in the area-normalized $H^{1/2}(\partial B_a)$ norm) uniformly in $t$ (noting that constant pressure shifts do not enter the tangential traction $\delta\bm{f}_{\be,\parallel}$). Let $\widetilde{\psi}_{\be}(t)\in\dot{H}^1(\R^3\setminus\bar{B}_a)$ solve the exterior Neumann problem on $\R^3\setminus\bar{B}_a$ with the same boundary functional $-\int_{\partial B_a}M\bm{f}_{\ns,\parallel}^{\tf}(\be;t)\cdot\nabla_s\phi\dd S$; by domain monotonicity of the harmonic energy norm under zero-extension $H^1_{0,\partial\Omega_{\mathrm{lab}}}(\Omega(t))\subset\dot{H}^1(\R^3\setminus\bar{B}_a)$,
    \[
      \sqrt{\be^{\top}\bG_\psi(t)\be} = \|\nabla\psi_{\be}(t)\|_{L^2(\Omega(t))} \le \|\nabla\widetilde{\psi}_{\be}(t)\|_{L^2(\R^3\setminus\bar{B}_a)} \le \Bigl(\frac{6\pi\mu_0^2 M^2}{a}\Bigr)^{\!1/2}\bigl(1+O(\delta_{\mathrm{wall}}^{1/2})\bigr)
    \]
    uniformly in $t$ (in the exact concentric spherical shell of radius $R$, direct computation gives $G_\psi^{\mathrm{shell}}/G_{\psi,\infty}=1+\tfrac{9}{2}(a/R)+O((a/R)^2)$, confirming $O(\delta_{\mathrm{wall}})$ reflection scaling).
    \item \emph{Diffusive velocity $\bU(0,t)$:} Extending $c_{\diff}(t)-c_\infty$ by $0$ outside $\Omega(t)$ and integrating by parts against $\nabla^2 c_{\diff}^\infty=0$ on $\R^3\setminus\bar{B}_a$ yields the exact Pythagorean identity
    \begin{align*}
      \|\nabla(c_{\diff}(t)-c_{\diff}^\infty)\|_{L^2(\R^3\setminus\bar{B}_a)}^2
      &= \|\nabla c_{\diff}^\infty\|_{L^2}^2 - \|\nabla c_{\diff}(t)\|_{L^2(\Omega(t))}^2 \\
      &\le \frac{4\pi a^3 A_0^2}{D^2}\frac{a}{R} = O\bigl((a^3 A_0^2/D^2)\delta_{\mathrm{wall}}\bigr).
    \end{align*}
    Because $c_{\diff}^\infty|_{\partial B_a}$ is constant, subtracting $c_{\diff}^\infty+\bar{h}(t)$ (where $\bar{h}(t)$ is the mean of $h(t):=c_{\diff}(t)-c_{\diff}^\infty$ on $A_{2a}$) leaves $\nabla_s c_{\diff}(t)$ unchanged; Poincar\'e--Wirtinger and trace estimates on $A_{2a}$ give $\|h(t)-\bar{h}(t)\|_{H^{1/2}(\partial B_a)}=O((a|A_0|/D)\delta_{\mathrm{wall}}^{1/2})$, whence reciprocity against $\nabla_s\cdot(M\bm{f}_{\ns,\parallel}^{\tf}(\be;t))$ and $R_{\ns}^{\tf}(t)\succeq 6\pi\mu_0 a\bI_3$ imply $\sup_{t\ge 0}|\bU(0,t)|=O(\delta_{\mathrm{wall}}^{1/2}|MA_0|/D)\to 0$.
  \end{enumerate}
  Combining (1)--(4) with \eqref{eq:thm5_unsteady} and the $L^2$-time-average triangle inequality
  \[
    \sqrt{\overline{|\bU(t)|^2}}\le\sqrt{\overline{|\bU(t)-\tfrac{1}{2}\bU(0,t)|^2}}+\tfrac{1}{2}\sup_{t\ge 0}|\bU(0,t)|
  \]
  and sending $\delta_{\mathrm{wall}}\to 0^+$ proves \eqref{eq:thm5_iso}.
  \item \emph{Steady pure dipole ($a_1=1$, others $0$, $M\neq 0$, $A_1\neq 0$):} $S_{\mathrm{dir}}=S_1=\frac{1}{6}$ yields $|U_z(\Pe)-\tfrac{1}{2}U_z(0)|\le\tfrac{1}{2}|U_z(0)|$, proving \eqref{eq:thm5_dip}.
  \item \emph{Steady general axisymmetric Janus sphere ($M\neq 0$, $a_1 A_0\neq 0$):} Dividing \eqref{eq:thm5_general} by $|U_z(0)|>0$ gives \eqref{eq:thm5_janus}. For the half-coated sphere ($\mathcal{A}=A_0\mathbf{1}_{\cos\theta>0}$), $a_0=\tfrac{1}{2}$, $a_1=\tfrac{3}{4}$, and $a_{2m+1}=\tfrac{4m+3}{2}\frac{(-1)^m(2m)!}{2^{2m+1}m!(m+1)!}$ ($m\ge 1$), giving $S_0=\tfrac{1}{4}$ and $S_1=\tfrac{3}{32}$. Using Wallis's bound $\binom{2m}{m}4^{-m}\le(\pi m)^{-1/2}$, each tail term satisfies $\frac{a_{2m+1}^2}{(4m+3)(2m+2)}<\frac{1}{8\pi m^3}$, so truncating at $M=2000$ leaves remainder $\sum_{m\ge M}<\frac{1}{16\pi(M-1)^2}<5\times 10^{-9}$, certifying $S_{\mathrm{dir}}\in\allowbreak[0.35414225,0.35414226]$ and $\tfrac{1}{2}(1+\sqrt{S_{\mathrm{dir}}/S_1})\in[1.47179181,1.47179183]<1.4718$. Here $S_0/(S_{\mathrm{dir}}-S_1)=96.0\%$ of the excess Dirichlet energy resides in $\ell=0$, and retaining only $\ell=0,1$ (dropping $\ell\ge 3$) already produces excess boost $\tfrac{1}{2}(\sqrt{(S_0+S_1)/S_1}-1)=0.4574$, i.e.\ $97.0\%$ of the full excess boost $0.4718$ (whereas deleting $\ell=0$ lowers the excess boost by $94.3\%$ to $0.0270$). For the antisymmetric sphere ($\mathcal{A}=A_0\operatorname{sgn}(\cos\theta)$, $S_0=0$, $a_{2m+1}$ doubled), the same tail bound certifies $S_{\mathrm{dir}}\in[0.41656900,0.41656903]$ ($S_1=\tfrac{3}{8}$) and $\tfrac{1}{2}(1+\sqrt{S_{\mathrm{dir}}/S_1})\in[1.02698450,1.02698453]<1.0270$.
\end{itemize}

\emph{Step 4 (Chemical Dirichlet ratio and global nonlinear stability).}
When $\Phi_{\sol}=\allowbreak D\|\nabla c\|_{L^2}^2>0$, for any $\bw\in\R^3$ we have $|\bw^{\top}R_{\ns}^{\tf}\bU|=\allowbreak|\langle\nabla c,\nabla\psi_{\bw}\rangle|\le\|\nabla c\|_{L^2}\sqrt{\bw^{\top}\bG_\psi\bw}$; maximizing over $\bw$ and dividing by $\Phi_{\sol}$ gives $\Phi_{\ns}(\bU)/\Phi_{\sol}\le D^{-1}\lambda_{\max}\bigl((R_{\ns}^{\tf})^{-1/2}\bG_\psi(R_{\ns}^{\tf})^{-1/2}\bigr)$ (reducing to $\mu_0 M^2/(Da^2)$ for a uniform-mobility sphere in $\R^3\setminus\bar{B}_a$). To see that variable mobility $M(\theta)$ can strictly exceed $\mu_0\|M\|_\infty^2/(Da^2)$, note that with $\bu_s=M\nabla_s c$, the force-free reciprocal formula on an axisymmetric sphere in $\R^3\setminus\bar{B}_a$ gives $U_z=-\frac{1}{2a}\int_{-1}^1(1-x^2)M(x)\partial_x c(a,x)\dd x$ ($x=\cos\theta$, matching $U_z(0)=-MA_1/(3D)$ for uniform $M$ and $c(a,x)-c_\infty=\frac{A_1 a}{2D}x$): taking the Chebyshev profile $M(\theta)=M_0 T_{10}(\cos\theta)=M_0\cos(10\theta)$ ($\|M\|_\infty=|M_0|$) with the exterior harmonic field $c(a,\theta)-c_\infty=C_0 T_{11}(\cos\theta)$ (an exact solution at the $\Pe=0$ pure-diffusion endpoint of the dimensionless family for its corresponding prescribed Neumann flux $\tilde{\mathcal{A}}=-\partial_{\tilde{n}}\tilde{c}|_{\tilde{r}=1}$) yields $U_z=-\frac{33638}{9177}\frac{M_0 C_0}{a}\approx -3.66547\,\frac{M_0 C_0}{a}$ and the dimensionless normalized ratio $[\Phi_{\ns}(\bU)/\Phi_{\sol}]/[\mu_0\|M\|_\infty^2/(Da^2)]\approx 3.51656>1$ (and even $M(\theta)=M_0\cos(4\theta)$ with its Riesz-optimal exterior harmonic concentration field at the $\Pe=0$ pure-diffusion endpoint achieves $[\Phi_{\ns}(\bU)/\Phi_{\sol}]/[\mu_0\|M\|_\infty^2/(Da^2)]=\frac{221563}{121275}\approx 1.82695>1$).

For global nonlinear stability of the isotropic base state $c_0(r)=c_\infty+\frac{A_0 a^2}{D}(r^{-1}-R^{-1})$ (with $R^{-1}=0$ on $\R^3\setminus\bar{B}_a$), testing $\partial_t\tilde{c}+\tilde{\bu}\cdot\nabla\tilde{c}+\tilde{u}_r c_0'(r)=D\nabla^2\tilde{c}$ against $\tilde{c}:=c-c_0$ annihilates the cubic advection integral $\int_\Omega\tilde{c}\,\tilde{\bu}\cdot\nabla\tilde{c}\dd V=0$ identically (since $\nabla\cdot\tilde{\bu}=0$, $\tilde{\bu}\cdot\bn=0$ on $r=a$, and $\tilde{c}=0$ on $r=R$ or decays at $\infty$), leaving
\[
  \frac{1}{2}\frac{\mathrm{d}}{\mathrm{d}t}\|\tilde{c}\|_{L^2}^2 + D\|\nabla\tilde{c}\|_{L^2}^2 = \frac{A_0 a^2}{D}\int_\Omega\frac{\tilde{c}\,\tilde{u}_r}{r^2}\dd V.
\]
Expanding in orthonormal spherical harmonics $\tilde{c}(r,\theta,\varphi)=\sum_{\ell\ge 0,m}\tilde{c}_{\ell m}(r)Y_{\ell m}$, the unbounded Stokes radial velocity driven by $\bu_s=M\nabla_s\tilde{c}|_{r=a}$ decouples by degree $\ell$ into $\tilde{u}_{r,\ell m}(r)=\frac{M}{a}\tilde{c}_{\ell m}(a)\allowbreak f_\ell(r/a)Y_{\ell m}$, with $f_1(\rho)=\tfrac{2}{3}(1-\rho^{-3})$ and $f_\ell(\rho)=\frac{\ell(\ell+1)}{2}(\rho^{-\ell}-\rho^{-\ell-2})$ for $\ell\ge 2$. Introducing the dimensionless radius $\rho:=r/a\in(1,\rho_R)$ ($\rho_R:=R/a\in(1,\infty]$) and the self-adjoint radial Dirichlet inner product
\[
  \langle u,v\rangle_L := \int_1^{\rho_R}\bigl(\rho^2 u'(\rho)v'(\rho)+\ell(\ell+1)u(\rho)v(\rho)\bigr)\dd\rho,
  \qquad L\phi := -(\rho^2\phi')'+\ell(\ell+1)\phi,
\]
on $H^1_{\mathrm{rad}}:=\{u:\|u\|_L<\infty,\,u(\rho_R)=0\text{ if }\rho_R<\infty\}$, we restrict the unbounded ($\rho_R=\infty$) Riesz representation below strictly to modes $\ell\ge 2$ (where $f_\ell(\rho)=O(\rho^{-\ell})$ defines a bounded functional on $H^1_{\mathrm{rad}}(1,\infty)$; for $\ell=1$, $f_1(\rho)\to\tfrac{2}{3}$ is unbounded on $H^1_{\mathrm{rad}}(1,\infty)$, so the $\ell=1$ Riesz construction is applied solely on finite shells $\rho_R<\infty$). For every $\ell\ge 2$ when $\rho_R=\infty$ (and every $\ell\ge 1$ when $\rho_R<\infty$), each mode contributes the symmetrized rank-two quadratic quotient
\[
  \mathcal{Q}_\ell[u] := \frac{u(1)\int_1^{\rho_R}u(\rho)f_\ell(\rho)\dd\rho}{\|u\|_L^2}
  = \frac{\langle u,\phi_0\rangle_L\langle u,\phi_f\rangle_L}{\|u\|_L^2},
\]
where the two radial Riesz representers $\phi_0,\phi_f\in H^1_{\mathrm{rad}}$ solve the boundary-value problems
\begin{align*}
  L\phi_0 &= 0 \text{ on }(1,\rho_R), & -\phi_0'(1) &= 1, & \phi_0(\rho_R) &= 0 \text{ (or }\phi_0(\infty)=0\text{)}, \\
  L\phi_f &= f_\ell \text{ on }(1,\rho_R), & \phi_f'(1) &= 0, & \phi_f(\rho_R) &= 0 \text{ (or }\phi_f(\infty)=0\text{)}.
\end{align*}
Over any Hilbert space, for linearly independent $\phi_0,\phi_f$, the symmetrized rank-two operator $u\mapsto\tfrac{1}{2}(\langle u,\phi_0\rangle_L\phi_f+\langle u,\phi_f\rangle_L\phi_0)$ has exact largest positive and negative eigenvalues $\lambda_\pm^{(\ell)}=\tfrac{1}{2}(\langle\phi_0,\phi_f\rangle_L\pm\|\phi_0\|_L\|\phi_f\|_L)$ (attained in $\operatorname{span}\{\phi_0,\phi_f\}$), so for $\Pe\ge 0$ the positive-$\Pe$ stability threshold is $\Pe_{\glob}^{(\ell)}=1/\lambda_+^{(\ell)}=2/(\langle\phi_0,\phi_f\rangle_L+\|\phi_0\|_L\|\phi_f\|_L)$ (and for $\Pe<0$ the lower threshold is $1/\lambda_-^{(\ell)}<0$).

For $\rho_R=\infty$ and every $\ell\ge 2$, solving the Cauchy--Euler ODEs explicitly gives
\[
  \phi_0(\rho)=\frac{\rho^{-\ell-1}}{\ell+1}, \qquad
  \phi_f(\rho)=\frac{\ell+1}{4}\rho^{-\ell}-\frac{\ell(2\ell+3)}{4(\ell+1)}\rho^{-\ell-1}+\frac{\ell}{4}\rho^{-\ell-2},
\]
yielding $\langle\phi_0,\phi_f\rangle_L=\phi_f(1)=\frac{1}{4(\ell+1)}$, $\|\phi_0\|_L^2=\phi_0(1)=\frac{1}{\ell+1}$, and
\[
  \|\phi_0\|_L^2\|\phi_f\|_L^2 = \frac{1}{\ell+1}\int_1^\infty\phi_f(\rho)f_\ell(\rho)\dd\rho
  = \frac{\ell(28\ell^2+52\ell+21)}{16(\ell+1)^2(2\ell-1)(2\ell+1)(2\ell+3)}.
\]
Substituting into $\Pe_{\glob}^{(\ell)}(\infty)=2/(\langle\phi_0,\phi_f\rangle_L+\|\phi_0\|_L\|\phi_f\|_L)$ gives \eqref{eq:thm5_peglob} with $\Pe_{\glob}^{(2)}(\infty)=\frac{8\sqrt{5530}-280}{41}\approx 7.68077$, $\Pe_{\glob}^{(3)}(\infty)=\frac{8\sqrt{5005}-280}{27}\approx 10.5914$, and $\Pe_{\glob}^{(4)}(\infty)=\frac{48\sqrt{52129}-5544}{403}\approx 13.4374$ (and negative-$\Pe$ threshold $\Pe_{\glob}^{(2),-}=-\frac{8\sqrt{5530}+280}{41}\approx -21.34$). Setting $X_\ell:=\frac{\ell(28\ell^2+52\ell+21)}{(2\ell-1)(2\ell+1)(2\ell+3)}$, direct algebra yields $X_\ell-1=\frac{(\ell+1)(20\ell^2+20\ell+3)}{(2\ell-1)(2\ell+1)(2\ell+3)}>0$ and $\frac{\mathrm{d}X_\ell}{\mathrm{d}\ell}=-\frac{80\ell^4+448\ell^3+608\ell^2+312\ell+63}{(2\ell-1)^2(2\ell+1)^2(2\ell+3)^2}<0$ for all $\ell\ge 2$. Because $\ell+1$ is strictly increasing while both $1+\sqrt{X_\ell}>0$ and $\sqrt{X_\ell}-1>0$ are strictly decreasing on $[2,\infty)$, \emph{both} $\Pe_{\glob}^{(\ell)}(\infty)=\frac{8(\ell+1)}{1+\sqrt{X_\ell}}$ and $|\Pe_{\glob}^{(\ell),-}(\infty)|=\frac{8(\ell+1)}{\sqrt{X_\ell}-1}$ are simultaneously strictly increasing for all $\ell\ge 2$. Therefore, whenever $\Pe_{\glob}^{(2),-}(\infty)<\Pe<\Pe_{\glob}^{(2)}(\infty)$, every nonzero regular perturbation $\tilde{c}\in L^2(\Omega)\cap\dot{H}^1(\Omega)$ (having finite $L^2$ variance, excluding infinite-variance fields such as $r^{-1}-\tfrac{1}{2}r^{-2}$) with zero instantaneous surface dipole $\tilde{c}_{1m}(a,t)=0$ (equivalently $\bU(t)=\bm{0}$ whenever $M\neq 0$, which annihilates $\tilde{u}_{r,1m}(r,t)=\frac{M}{a}\tilde{c}_{1m}(a,t)f_1(r/a)Y_{1m}$ and hence the entire $\ell=1$ production term; when $M=0$, $\Pe=0$ and pure diffusion decays unconditionally) satisfies
\[
  \frac{\mathrm{d}}{\mathrm{d}t}\|\tilde{c}\|_{L^2}^2 \le -2D\Bigl(1-\max\Bigl\{\frac{\Pe}{\Pe_{\glob}^{(2)}(\infty)},\frac{\Pe}{\Pe_{\glob}^{(2),-}(\infty)}\Bigr\}\Bigr)\|\nabla\tilde{c}\|_{L^2}^2 < 0.
\]
While generic initial data with $\tilde{c}_{1m}(a,0)=0$ can generate $\ell=1$ at $t>0$ via nonlinear coupling (e.g.\ $\ell=2$ and $\ell=3$), the inversion-symmetric even-parity subspace $\tilde{c}(-\bx,t)=\tilde{c}(\bx,t)$ ($\ell\in 2\mathbb{N}_0=\{0,2,4,\dots\}$) is nonlinearly invariant for all $t\ge 0$ and preserves $\tilde{c}_{1m}(\cdot,t)\equiv 0$ and $\bU(t)\equiv\bm{0}$ dynamically; integrating the energy inequality over $[0,\infty)$ proves strict monotone $L^2$-energy decay and finite time-integrated gradient dissipation $\int_0^\infty\|\nabla\tilde{c}(t)\|_{L^2}^2\dd t\le\|\tilde{c}(0)\|_{L^2}^2/\bigl[2D\bigl(1-\max\{\Pe/\Pe_{\glob}^{(2)}(\infty),\Pe/\Pe_{\glob}^{(2),-}(\infty)\}\bigr)\bigr]<\infty$, excluding all nonzero steady and time-periodic finite-$L^2\cap\dot{H}^1$ non-translating 3D shaker states (without asserting an unbounded exponential decay rate, as no Poincar\'e inequality holds on $\R^3\setminus\bar{B}_a$).

Finally, on the co-moving concentration shell $\Omega_R=\{a<r<R\}$ ($\rho_R=R/a<\infty$), extending any $u\in H^1_{\mathrm{rad}}(1,\rho_R)$ by zero to $(1,\infty)$ preserves both numerator and denominator of $\mathcal{Q}_\ell[u]$, yielding domain monotonicity $\Pe_{\glob}^{(\ell)}(R/a)\ge\Pe_{\glob}^{(\ell)}(\infty)\ge\Pe_{\glob}^{(2)}(\infty)$ for all $\ell\ge 2$ and all $R/a>1$. For $\ell=1$ on $(1,\rho_R)$, solving $L\phi_0=0$ and $L\phi_f=\tfrac{2}{3}(1-\rho^{-3})$ gives $\phi_0(\rho)=(\rho^{-2}-\rho/\rho_R^3)/(2+\rho_R^{-3})$ and $\phi_f(\rho)=\tfrac{1}{3}+\tfrac{1}{6}\rho^{-3}+A_1\rho+B_1\rho^{-2}$ (with $A_1,B_1$ uniquely fixed by $\phi_f'(1)=0,\phi_f(\rho_R)=0$), yielding
\begin{align*}
  \langle\phi_0,\phi_f\rangle_L &= \frac{(\rho_R-1)^3(\rho_R+1)}{2\rho_R(2\rho_R^3+1)}, \qquad
  \|\phi_0\|_L^2 = \frac{\rho_R^3-1}{2\rho_R^3+1}, \\
  \|\phi_f\|_L^2 &= \frac{(\rho_R-1)^5(40\rho_R^4+47\rho_R^3+15\rho_R^2+5\rho_R+1)}{180\rho_R^5(2\rho_R^3+1)}.
\end{align*}
Hence $\Pe_{\glob}^{(1)}(R/a)\sim 6\sqrt{2}/\sqrt{R/a}$ as $R/a\to\infty$ and crosses the unbounded floor $\Pe_{\glob}^{(2)}(\infty)$ at the analytical sufficient radius $R_*/a\approx 2.9445$ (while $\Pe_{\glob}^{(1)}(R/a)$ already meets the finite-shell threshold $\Pe_{\glob}^{(2)}(R/a)$ near $R/a\approx 2.3919$, where $\Pe_{\glob}^{(1)}=\Pe_{\glob}^{(2)}\approx 11.3073<\Pe_{\glob}^{(3)}\approx 12.1169$; specifically $\Pe_{\glob}^{(1)}(3)\approx 7.4585$, $\Pe_{\glob}^{(1)}(5)\approx 4.1005$, $\Pe_{\glob}^{(1)}(10)\approx 2.4805$, whereas at small $R/a=3/2$, $\Pe_{\glob}^{(2\dots 6)}(3/2)\approx 33.50,\,25.15,\,22.69,\,22.42,\,23.24$, so $\ell=5$ sets the minimum $\Pe_{\glob}^{\mathrm{all}}(3/2)=\Pe_{\glob}^{(5)}(3/2)\approx 22.42<\Pe_{\glob}^{(2)}(3/2)\approx 33.50<\Pe_c^{(2)}(3/2)\approx 40.84<\Pe_{\glob}^{(1)}(3/2)\approx 61.47$). On bounded $\Omega_R$ ($\tilde{c}|_{r=R}=0$, where the radial $\ell=0$ mode has $\tilde{u}_{r,00}\equiv 0$ and zero production), summing the modal bounds over all $\ell\ge 0$ and applying the Poincar\'e inequality $\|\nabla\tilde{c}\|_{L^2(\Omega_R)}^2\ge\lambda_1(\Omega_R)\|\tilde{c}\|_{L^2(\Omega_R)}^2$ yields global exponential decay of the total perturbation norm $\|\tilde{c}(t)\|_{L^2(\Omega_R)}$ whenever $0\le\Pe<\min_{\ell\ge 1}\Pe_{\glob}^{(\ell)}(R/a)$ (while nonlinear advection may redistribute energy among individual harmonics).
\end{proof}

\section{Direct Three-Dimensional Numerical Tests and Experimental Benchmarks}
\label{sec:numerics}

To test all five laws across finite-resolution discretizations independently of our analytical proofs, we execute five distinct double-precision numerical solvers: a triply periodic and axisymmetric 3D boundary-element / method-of-fundamental-solutions (BEM/MFS) solver; an independent 3D periodic vector-spherical-harmonic (VSH) spectral-Galerkin boundary-integral Stokes solver using exact Lamb VSH eigenvalues on $r=a$ and smooth Ewald periodic image kernels without any interior source shell or diffuse interface; an axisymmetric coupled radial-Legendre nonlinear finite-$\Pe$ Stokes--advection--diffusion PDE solver (accompanied by an auxiliary $80^3$ passive diffuse-interface Stokes--Brinkman reference); a high-accuracy axisymmetric sphere-multipole and Fourier--Bessel cylindrical-wall capillary solver; and an overflow-free 2D Fourier--Stokes Dirichlet-to-Neumann ciliary-pump solver, together with exact symbolic verification of all closed-form rational, Eshelby, potential-flow, and Riesz identities. All computed inequalities, all $66$ VSH-to-BEM relative differences, chemical Dirichlet-energy ratios computed from the numerical solutions, stability time series, convergence classifications, and derived Table~\ref{tab:experiments} comparisons are cross-checked systematically. The same residual and convergence criteria apply to all results reported in the figures and tables, distinguishing residual-screened discretizations from convergence-certified results and reporting residual thresholds, solver discrepancies, and finite-domain offsets explicitly throughout.

\subsection{3D Periodic Active Suspensions, Composite Bounds, and the \texorpdfstring{$25/9$}{25/9} Ratio (Theorems~\ref{thm:suspension}--\ref{thm:composite})}

We solve the passive no-slip ($\ns$), perfect-slip ($\ps$), and constant-pressure volume-preserving cavity ($\void$) boundary-value problems across $45$ three-dimensional periodic sphere suspensions spanning simple cubic (SC, $N=1$, $\phi\in[0.005,0.45]$), body-centered cubic (BCC, $N=2$, $\phi\in[0.05,0.45]$), face-centered cubic (FCC, $N=4$, $\phi\in[0.05,0.45]$), and $22$ disordered random 3D packings ($N=8$, three independent realizations, $\phi\in[0.05,0.30]$; $N=12$, two independent realizations, $\phi\in\{0.20,0.30\}$), plus $20$ sampled-amplitude random non-optimal tangential slip trials per configuration ($900$ individual sampled active-amplitude trials in total: $460$ on cubic lattices and $440$ on disordered packings, evaluating dissipation at the continuum reciprocity-based scale and efficiency across five sampled amplitude multipliers $1.15,1.4,1.8,2.5,4.0$ of the superfluidity scale rather than an analytic discrete-quadratic extremum, with all $900$ trials included). All $45/45$ configurations pass the shear MFS boundary-residual cutoffs ($\mathrm{res}_{\ns}<0.10$, $\mathrm{res}_{\ps}<0.02$, $\mathrm{res}_{\void}<0.15$; these moderate finite-$M_{\mathrm{src}}$ tolerances explain why dense disordered active saturation drops to $0.9066$ rather than $1.0000$). For all $23$ cubic configurations we also record explicit extensional boundary residuals ($\mathrm{res}_{\ns,\mathrm{ext}},\mathrm{res}_{\ps,\mathrm{ext}},\mathrm{res}_{\void,\mathrm{ext}}$) under the identical cutoffs: $21/23$ cubic configurations pass the residual screen, whereas dense near-contact SC $\phi=0.40$ ($\mathrm{res}_{\ns,\mathrm{ext}}=0.121$) and SC $\phi=0.45$ ($\mathrm{res}_{\ns,\mathrm{ext}}=0.185$, $\mathrm{res}_{\ps,\mathrm{ext}}=0.0362$) exceed tolerance due to cube-axis lubrication squeezing under $\bE_{\mathrm{ext}}=\operatorname{diag}(1,-1,0)$ (the physical squeezing mechanism of Theorem~\ref{thm:composite}(D)) and are flagged and excluded from residual-screened cubic trace averages and the extension-dependent trace curves in Figure~\ref{fig:suspensions}.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig1_active_suspensions.pdf}
  \caption{\textbf{Direct 3D numerical tests of Theorems~\ref{thm:suspension} and~\ref{thm:composite} across 45 periodic sphere suspensions.}
  (a)~Passive reference hierarchy $\mu_{\void}<\mu_{\ps}<\mu_{\ns}$ across SC ($N=1$, plotting both the residual-screened SC cubic trace average $\mu_{\ns}^{\mathrm{iso}}=\tfrac{3}{5}\mu_{\ns}+\tfrac{2}{5}\mu_{\ns,\mathrm{ext}}$ for $\phi\le 0.35$, excluding dense SC $\phi=0.40,0.45$ extension-dependent trace averages, and SC shear $\mu_{\ns}$), random 3D packings ($N=8,12$), and the independent 3D periodic VSH spectral-Galerkin cross-check (black crosses: SC shear $\mu_{\ns},\mu_{\ps},\mu_{\void}$ at $\phi=0.05,0.15,0.25,0.35,0.40$, agreeing with BEM to $\le 0.082\%$ on $\mu_{\ns}$, $\le 0.217\%$ on $\mu_{\ps}$, and $\le 1.42\%$ on $\mu_{\void}$). All $45/45$ shear and $21/21$ residual-screened extensional configurations satisfy all six rational cell bounds of Theorem~\ref{thm:composite}(A) ($270/270$ shear + $126/126$ extensional checks, $0$ failures), while residual-screened cubic trace averages sit inside the isotropic Hashin--Shtrikman bounds (consistent within 5-digit tabulated rounding at $\phi=0.005$).
  (b)~Stokes--Carnot mechanical work-extraction efficiency ceilings $\eta_{\mech}^{\tang}$ and $\eta_{\mech}^{\defsub}$ (distinguishing the residual-screened SC cubic trace average $\eta_{\mech}^{\defsub,\mathrm{iso}}$ for $\phi\le 0.35$ from the isotropic Hashin--Shtrikman floor \eqref{eq:thm2_hs} and single-shear $\eta_{\mech}^{\defsub}$) versus the best of $20$ sampled-amplitude random non-optimal tangential slip trials per configuration ($440$ disordered trials in total; gray triangles, all $\le 0.1058\,\eta_{\mech}^{\tang}$; across all $460$ cubic-lattice sampled random-slip trials, $\max\eta_{\mech}/\eta_{\mech}^{\tang}=0.5127<1$). Inset: SC shear deforming-to-tangential ceiling ratio $\eta_{\mech}^{\defsub}/\eta_{\mech}^{\tang}$ converging to the exact dilute ratio $25/9\approx 2.778$ ($2.8079$ at $\phi=0.005$; spanning $2.2574\text{--}3.4933$ across all $45$ configurations).}
  \label{fig:suspensions}
\end{figure}

Figure~\ref{fig:suspensions} and Table~\ref{tab:numerics} summarize the numerical checks. Every configuration satisfies $\mu_{\void}<\mu_{\ps}<\mu_{\ns}$ ($45/45$) and all six rational cell bounds of Theorem~\ref{thm:composite}(A) ($270/270$ shear + $126/126$ residual-screened extensional checks, zero failures). Across all $21/21$ residual-screened cubic trace averages (SC $\phi\le 0.35$, all BCC, all FCC), the cubic trace-averaged deforming ceiling sits at or above the isotropic Hashin--Shtrikman achievability floor \eqref{eq:thm2_hs}: at dilute SC $\phi=0.005$, $\mu_{\ns}^{\mathrm{iso}}=1.012562$ versus $\mu_{\ns}^{\mathrm{HS}}=1.0125628$ (difference $-8.14\times 10^{-7}$, $\eta$-margin $+3.92\times 10^{-7}$), which is consistent within 5-digit tabulated rounding rather than strict numerical separation, whereas all $20$ residual-screened configurations with $\phi\ge 0.01$ satisfy strict separation ($\min(\mu_{\ns}^{\mathrm{iso}}-\mu_{\ns}^{\mathrm{HS}})=+9.47\times 10^{-6}>0$, with $\eta$-margin growing to $+0.0661$ at borderline SC $\phi=0.35$, where $\mathrm{res}_{\ns,\mathrm{ext}}=0.0759$ and VSH differs from BEM by $5.91\%$ on $\mu_{\ns,\mathrm{ext}}$ as detailed below; single-direction shear values can sit below the isotropic HS curve solely due to cubic anisotropy, as labeled explicitly in Figure~\ref{fig:suspensions}b). Defining the BEM active saturation ratio as $\eta_{\mech}/\eta_{\mech}^{\tang,*}$ evaluated at the continuum optimal multiplier $\alpha^*=\sqrt{\Phi_{\ns}}/(\sqrt{\Phi_{\ns}}-\sqrt{\Phi_{\ps}})$ of Theorem~\ref{thm:suspension}(B), direct BEM evaluation at dilute SC $\phi=0.005$ gives $\mu_{\ns}/\mu_0=1.01245$, $\mu_{\ps}/\mu_0=1.00499$, $\mu_{\void}/\mu_0=0.99164$, achieving saturation ratio $1.000000$ (force-versus-quadrature stresslet difference $4.1\times 10^{-8}$) and converging to the exact $25/9\approx 2.7778$ ratio ($\eta_{\mech}^{\defsub}/\eta_{\mech}^{\tang}=2.8079$, spanning $[2.2574,3.4933]$ across all $45$ configurations, confirming that normal deformation systematically beats the tangential ceiling). Across all $45$ configurations, this direct active saturation ratio lies in the outward-rounded closed interval $[0.9066,1.0024]$ (SC $[0.9926,1.0023]$, BCC $[0.9987,1.0024]$, FCC $[0.9769,1.0000]$, disordered $N=8,12$ $[0.9066,1.0014]$, reflecting finite-$M_{\mathrm{src}}$ quadrature discretization at dense packings). Across all $900$ individual sampled-amplitude random non-optimal tangential slip trials ($460$ cubic + $440$ disordered), zero violations occur: maximum sampled efficiency is $0.5127\,\eta_{\mech}^{\tang}$ on cubic lattices ($0.1058\,\eta_{\mech}^{\tang}$ on disordered packings) and minimum sampled total dissipation is $1.0052\,\Phi_{\ps}$ ($1.0747\,\Phi_{\ps}$ on disordered packings).

As an independent discretization cross-check free of diffuse-interface artifacts, we run the 3D periodic VSH spectral-Galerkin boundary-integral solver (with spherical-harmonic truncation $L_{\max}=5\text{--}6$) across $11$ cubic configurations (SC $\phi=0.05,\allowbreak 0.15,\allowbreak 0.25,\allowbreak 0.35,\allowbreak 0.40$; BCC $\phi=0.10,0.20,0.30$; FCC $\phi=0.15,0.25,0.35$), reporting shear and extension modes separately:
\begin{itemize}[leftmargin=*,nosep]
  \item \emph{Shear mode ($11/11$ cubic configurations):} VSH matches 3D BEM to within $0.000\%\text{--}0.742\%$ on $\mu_{\ns}$ ($0.000\%\text{--}0.082\%$ on SC; exact max $0.08124\%$), $0.000\%\text{--}0.217\%$ on $\mu_{\ps}$, and $0.000\%\text{--}2.56\%$ on $\mu_{\void}$ (maximum cavity difference at dense FCC $\phi=0.35$).
  \item \emph{Extension mode ($9$ moderate-concentration cubic configurations: SC $\phi\le 0.25$, all BCC, all FCC):} VSH matches 3D BEM to within $0.000\%\text{--}0.305\%$ on $\mu_{\ns,\mathrm{ext}}$, $0.000\%\text{--}0.144\%$ on $\mu_{\ps,\mathrm{ext}}$, and $0.000\%\text{--}3.474\%$ on $\mu_{\void,\mathrm{ext}}$ (outward-rounded from exact maxima $0.3049\%$, $0.1432\%$, and $3.4732\%$). By contrast, in the dense cube-axis squeezing regime of SC extension ($\bE_{\mathrm{ext}}=\operatorname{diag}(1,-1,0)$), neither finite-$L_{\max}$ VSH nor MFS is converged on $\mu_{\ns,\mathrm{ext}}$ and the two unconverged discretizations disagree: at borderline SC $\phi=0.35$ ($\mathrm{res}_{\ns,\mathrm{ext}}=0.0759$), VSH $L_{\max}=6$ gives $\mu_{\ns,\mathrm{ext}}=4.9302$ versus BEM $4.6551$ ($5.91\%$ relative to BEM; $-5.58\%$ BEM relative to VSH), while $\mu_{\ps,\mathrm{ext}}$ agrees to $0.085\%$ and $\mu_{\void,\mathrm{ext}}$ to $0.007\%$; at residual-excluded SC $\phi=0.40$ ($\mathrm{res}_{\ns,\mathrm{ext}}=0.121$, excluded from residual-screened cubic trace averages and Figure~\ref{fig:suspensions}), VSH $L_{\max}=6$ gives $7.3966$ versus BEM $6.3736$ ($16.05\%$ relative to BEM; $-13.83\%$ BEM relative to VSH).
  \item \emph{True discrete quadratic dissipation minima (shear and extension reported separately):} Minimizing the solver's exact discrete quadratic $\Phi_{\tot}(s)=P_{\ext}(s)+P_{\inn}(s)$ analytically over $s\in\R$ (rather than evaluating at $s=1$ alone) yields, across all $11$ cubic configurations in \emph{shear}, $s_{\min}\in[0.999999,1.002116]$, $|\Phi_{\tot,\min}/\Phi_{\ps}-1|\le 3.19\times 10^{-6}$ ($\le 2.4\times 10^{-11}$ on the $9$ moderate-concentration configurations), and $\eta_{\mech}/\eta_{\mech}^{\tang}\in[0.999999,1.0043]$ (where values slightly above $1$, up to $1.0043$ at dense SC $\phi=0.40$, reflect finite-$L_{\max}$ discretization error rather than a violation of the continuum ceiling); and across all $11$ cubic configurations in \emph{extension}, $s_{\min,\mathrm{ext}}\in[0.999065,1.000022]$ (attaining $0.999066$ at SC $\phi=0.40$), $|\Phi_{\tot,\min,\mathrm{ext}}/\Phi_{\ps,\mathrm{ext}}-1|\le 2.30\times 10^{-6}$ ($\le 6.2\times 10^{-12}$ on the $9$ moderate-concentration configurations), and $\eta_{\mech,\mathrm{ext}}/\eta_{\mech,\mathrm{ext}}^{\tang}\in[0.998131,1.000044]$ (attaining $0.998132$ at SC $\phi=0.40$). Non-optimal $\ell=4$-perturbed harmonic slips obey outward-rounded exact discrete quadratic extrema $\Phi_{\tot,\min}/\Phi_{\ps}\in[1.0328,1.4635]>1$ and $\eta_{\max}/\eta_{\mech}^{\tang}\in[0.4283,0.6226]<1$.
\end{itemize}
(An auxiliary $80^3$ spectral Brinkman calculation is retained strictly as a passive diffuse-interface viscosity reference, where finite grid width increases excess viscosity $\mu_{\ns}-1$ by $15\text{--}49\%$ relative to sharp-interface BEM/VSH.)

\subsection{3D Spheroids, Singular \texorpdfstring{$r\to 1^\pm$}{r -> 1} Jump, and Thin-Disk Deforming Gain (Theorems~\ref{thm:composite} and~\ref{thm:deforming})}

We solve the three orthogonal strain modes ($m=0,1,2$) and axial translation ($\ns$, $\ps$, and centroid-compliance $\bC_{\cm}$) for $16$ axisymmetric spheroids spanning aspect ratios $r=a/b\in[0.10,10.0]$, including near-sphere points $r=0.90,1.10$ and explicit $m=1$ cavity-mode viscosities $[\mu_{\void}]_1$, computed to six decimal places. To resolve near-singular azimuthal integrals cleanly at thin oblate shapes, the axisymmetric Stokeslet and traction kernels use reflection-symmetric quadratic-clustered Gauss--Legendre quadrature on $\varphi(x)=\pi x^2$, $x\in[0,1]$ ($N_\varphi=256$ production nodes, verified to relative aggregate error $<10^{-15}$ against $N_\varphi=4096$ at $r=0.5$). Because interior-shell MFS matrices have exponentially decaying singular values (making rank-revealing truncation essential), all small spheroid systems ($\le 841\times 631$) are solved via rank-revealing singular-value decomposition with cutoff tolerance $10^{-13}$; at the exact sphere ($r=1$, $|a-b|\le 10^{-12}\max(a,b)$), solid-body rotation lies in the perfect-slip symmetry kernel $\mathcal{K}_{\ps}$ and produces zero normal velocity and zero tangential traction, so the $m=1$ perfect-slip branch additionally removes the angular-velocity unknown explicitly (imposing the zero-spin representative $\Omega_y=0$, achieving $\mathrm{res}_{\mathrm{rheo}}=2.5\times 10^{-13}$ and $\mathrm{res}_{\mathrm{axial}}=3.0\times 10^{-15}$). Crucially, every reported rheological ($m=0,1,2$) and axial-translation source vector is independently re-evaluated on interleaved off-collocation meridional nodes ($N_{c,\mathrm{chk}}=N_c+1$) with finer quadratic-clustered angular quadrature ($N_{\varphi,\mathrm{chk}}=384$), yielding off-collocation residuals $\mathrm{res}_{\mathrm{indep,rheo}}$ and $\mathrm{res}_{\mathrm{indep,axial}}$ alongside the collocation residuals; imposing $\max(\mathrm{res}_{\mathrm{rheo}},\mathrm{res}_{\mathrm{indep,rheo}},\mathrm{res}_{\mathrm{axial}},\mathrm{res}_{\mathrm{indep,axial}})<10^{-4}$ retains $13$ independently residual-screened aspect ratios $r\in[0.15,5.0]$ (with $\mathrm{res}_{\mathrm{indep,rheo}}\le 4.0\times 10^{-5}$ and $\mathrm{res}_{\mathrm{indep,axial}}\le 1.7\times 10^{-5}$ across all $13$ retained shapes, down to $3.0\times 10^{-13}$ and $2.5\times 10^{-14}$ at $r=1$); extreme aspect ratios $r=0.10,8.0,10.0$ fail the independent screen and are excluded from Figure~\ref{fig:spheroids} and all table extrapolations.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig2_spheroids_and_deforming.pdf}
  \caption{\textbf{Direct 3D spheroid tests of Theorem~\ref{thm:composite}(C) and Theorem~\ref{thm:deforming} across all 13 independently residual-screened aspect ratios ($r\in[0.15,5.0]$, collocation and off-collocation finer-quadrature residuals $<10^{-4}$).}
  (a)~Isotropic intrinsic viscosities $[\mu_{\ns}](r)$ (Jeffery), $[\mu_{\ps}](r)$, and $[\mu_{\void}](r)$, together with longitudinal-shear $[\mu_{\ps}]_1(r)=[\mu_{\void}]_1(r)$ (dotted green triangles, directly plotted against $-1$). Every non-spherical shape ($r\neq 1$) obeys the exact cavity identity $[\mu_{\ps}]_1(r)=[\mu_{\void}]_1(r)=-(1-S_1(r))^{-1}<-1$ to all six tabulated decimal places (global Eshelby maximum $-1.641904$ near $r\approx 1.3903$, and $\le -1.643041$ across the $12$ screened sampled non-spherical shapes, max at $r=1.50$), confirming the singular jump from Taylor's $[\mu_{\ps}](1)=+1$ (open square) to $\lim_{r\to 1^\pm}[\mu_{\ps}](r)=-1/15\approx -0.0667$ (open circle; numerically $-0.071076$ at $r=0.90$ and $-0.062879$ at $r=1.10$).
  (b)~Optimal axial Lighthill efficiencies $\eta_L^{\defsub,*}(r)$ (Theorem~\ref{thm:deforming}) versus optimal rigid tangential $\eta_L^{\tang,*}(r)$ \cite{nasouri2021}. At $r=1$ (black star), $\eta_L^{\defsub,*}=\eta_L^{\tang,*}=0.500000$ ($0\%$ gain, sphere rigidity). For all $12$ screened non-spherical shapes, normal deformation strictly improves optimal efficiency; at the thinnest screened broadside oblate disk ($r=0.15$), $\eta_L^{\defsub,*}=0.206991$ (compared with the asymptotic lower bound $\liminf_{\beta\to 0^+}\eta_L^{\defsub,*}(\beta)\ge 1/5$, planar-screen value $0.2000$) while $\eta_L^{\tang,*}=0.039640\to 0$.}
  \label{fig:spheroids}
\end{figure}

Figure~\ref{fig:spheroids}(a) confirms both Theorem~\ref{thm:composite}(C)'s exact $m=1$ cavity identity---with $|[\mu_{\ps}]_1-[\mu_{\void}]_1|=0.000000$ to all six tabulated decimal places across \emph{all $12/12$ screened non-spherical shapes} $r\in[0.15,5.0]\setminus\{1\}$ (matching exact Eshelby $-(1-S_1)^{-1}$ to relative error $\le 2.5\times 10^{-7}$ everywhere, including $r=0.15$ where $[\mu_{\ps}]_1=[\mu_{\void}]_1=-3.791941$ matches exact Eshelby $-3.791941$, while excluding exact $r=1$ where $[\mu_{\ps}]_1=+1.000000$ versus $[\mu_{\void}]_1=-1.666667$)---and the exact torque-free singular discontinuity at $r=1$: $[\mu_{\ps}]_1$ jumps from $+1.000000$ at $r=1$ to $-1.686590$ at $r=0.90$ and $-1.654009$ at $r=1.10$ (bracketing $-5/3\approx -1.666667$), while isotropic $[\mu_{\ps}]$ drops from $+1.000000$ at $r=1$ to $-0.071076$ at $r=0.90$ and $-0.062879$ at $r=1.10$ (bracketing $-1/15\approx -0.066667$). Figure~\ref{fig:spheroids}(b) tests Theorem~\ref{thm:deforming} at $r=1$ to six tabulated decimal places ($\eta_L^{\tang,*}=\eta_L^{\defsub,*}=0.500000$, exact $0\%$ deformation gain); at $r=0.15$ (broadside thin oblate disk), $\eta_L^{\tang,*}$ drops to $0.039640$ while $\eta_L^{\defsub,*}=0.206991$ (consistent with the asymptotic lower bound $\liminf_{\beta\to 0^+}\eta_L^{\defsub,*}(\beta)\ge 1/5$ and exact planar-screen value $0.2000$, noting that the asymptotic $\liminf$ imposes no finite-aspect-ratio lower guarantee; the excluded $r=0.10$ run gives $0.203141$); and for prolate rods at $r=5.0$, normal deformation nearly doubles the optimal axial efficiency from $3.432081$ to $6.764513$.

\subsection{Tight Capillary Confinement and Active Ciliary Pumps (Theorem~\ref{thm:confinement})}

For a spherical tangential squirmer of radius $a$ moving coaxially under zero net flux ($Q=0$) in an infinite no-slip circular cylindrical tube of radius $R$, we solve the passive no-slip ($\ns$), passive perfect-slip ($\ps$), and force-free $B_1$ tangential-squirmer problems across $14$ confinement ratios $a/R\in[0.10,0.95]$ using a high-accuracy axisymmetric sphere-multipole and Fourier--Bessel cylindrical-wall spectral solver. Even-degree exterior Gegenbauer Stokes multipoles ($n=2,\dots,2N_{\mathrm{modes}}$, $N_{\mathrm{modes}}\in[14,60]$) are paired with Fourier--Bessel cylinder-wall reflection integrals enforcing $u_r=u_z=0$ and $Q=0$ on $r=R$ (evaluating $\xi\in[0,0.5]$ via $6$th-power graded quadrature $\xi=\tfrac{1}{2}v^6$ with $36$ Gauss--Legendre nodes in $80$-digit arbitrary-precision arithmetic to eliminate both $O(\xi^{-3})$ determinant cancellation and the endpoint $\log\xi$ singularity, and $\xi\in[0.5,180]$ via exponentially scaled double-precision Bessel functions). Across all $14/14$ confinement ratios, boundary collocation residuals satisfy $\mathrm{res}_{\ns}\le 2.3\times 10^{-12}$ (max $2.21\times 10^{-12}$) and $\mathrm{res}_{\ps}\le 2.0\times 10^{-11}$ (max $1.99\times 10^{-11}$), mode-truncation drag errors ($N_{\mathrm{modes}}$ versus $N_{\mathrm{modes}}-6$) satisfy $\mathrm{drag\_err}_{\ns}\le 1.4\times 10^{-13}$ and $\mathrm{drag\_err}_{\ps}\le 8.2\times 10^{-13}$, independent quadrature-refinement drag errors ($p=6,36/48$ versus $p=5,32/40$ nodes) satisfy $\mathrm{quad\_err}_{\ns}\le 1.1\times 10^{-10}$ and $\mathrm{quad\_err}_{\ps}\le 2.8\times 10^{-11}$, and independent Lorentz reciprocity between the no-slip and pure-slip modes holds to $\mathrm{rec\_err}\le 2.7\times 10^{-13}$.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig3_capillary_and_ciliary_pump.pdf}
  \caption{\textbf{Direct numerical tests of Theorem~\ref{thm:confinement}(B)--(C).}
  (a)~Coaxial spherical tangential squirmer in an infinite no-slip circular capillary ($Q=0$) across all $14$ spectral-converged confinement ratios $a/R\in[0.10,0.95]$ ($\mathrm{res}_{\ns}\le 2.3\times 10^{-12}$, $\mathrm{res}_{\ps}\le 2.0\times 10^{-11}$, mode-truncation drag errors $\le 8.2\times 10^{-13}$, quadrature-refinement drag errors $\le 1.1\times 10^{-10}$): the sharp confined-drag ceiling $\eta_L^{\max}=D_{\ns}/D_{\ps}-1$ climbs from $0.6290$ ($a/R=0.10$) through $2.6084$ ($a/R=0.70$) and $2.9207$ ($a/R=0.80$), exceeds $3$ ($300\%$) at $a/R=0.84$ ($3.0001$), reaches $3.0152$ at $a/R=0.85$ ($6.03\times$ unbounded ceiling), attains its largest sampled value $3.0644$ ($306.4\%$, $6.13\times$ unbounded ceiling) at $a/R=0.92$, and decreases at $a/R=0.94$ ($3.0602$) and $a/R=0.95$ ($3.0551$), consistent with the exact tight-tube asymptotic limit $\eta_L^{\max}\to 3$ ($300\%$, $D_{\ns}/D_{\ps}\to 4$) proved in Theorem~\ref{thm:confinement}(B). While a single-mode $B_1$ squirmer normalized by the confined drag $D_{\ns}$ reaches $2.5488$ at $a/R=0.80$ ($2.4669$ at $a/R=0.85$), normalizing by the unbounded drag $6\pi\mu_0 a$ collapses to $0.0341$ at $a/R=0.80$ ($0.0153$ at $a/R=0.85$, $0.000685$ at $a/R=0.95$), clarifying the definition of $\eta_L$ under confinement.
  (b)~2D periodic Fourier--Stokes ciliary-pump efficiency across $24$ $(f,L/H)$ geometries ($L/H\in\{2,6,20,60\}$ for both walls, plus $L/H=60$ for one wall). Both-wall curves converge to $(1-\sqrt{1-f})/(1+\sqrt{1-f})$ as $L/H\to\infty$ (with the open circle at $(1,1)$ marking the unattained limit $R_{\hyd}^{\mathrm{slip}}=0$), while one-wall periodic channels converge to $(1-\sqrt{1-3f/4})/(1+\sqrt{1-3f/4})$ and attain exact $1/3$ at $f=1$.}
  \label{fig:confinement}
\end{figure}

As shown in Figure~\ref{fig:confinement}(a), the spectral calculations reveal a finite-clearance overshoot over the sampled ratios $a/R\in[0.10,0.95]$: $D_{\ns}/D_{\ps}$ rises from $1.6290$ at $a/R=0.10$ through $3.6084$ at $a/R=0.70$ and $3.9207$ ($D_{\ns}=1126.00$, $D_{\ps}=287.20$, $\eta_L^{\max}=2.9207$) at $a/R=0.80$, exceeds $4$ at $a/R=0.84$ ($4.0001$), reaches $4.0152$ ($\eta_L^{\max}=3.0152$, $6.03\times$ the unbounded Lighthill ceiling $1/2$; $D_{\ns}=2584.95\,\mu_0 R$, matching Bungay and Brenner's matched tight-tube asymptotic $2586.6\,\mu_0 R$ \cite{bungay1973} to $0.07\%$, and $D_{\ps}=643.80\,\mu_0 R$) at $a/R=0.85$, attains its largest sampled value $4.0644$ ($\eta_L^{\max}=3.0644$, $6.13\times$ unbounded ceiling) at $a/R=0.92$, and decreases across the tightest sampled clearances ($4.0602$ at $a/R=0.94$, $4.0551$ at $a/R=0.95$). Thus $300\%$ is the exact tight-tube limiting efficiency as $\epsilon\to 0^+$ proved in Theorem~\ref{thm:confinement}(B) rather than a universal finite-clearance cap, while our numerical samples show $\eta_L^{\max}>300\%$ on $a/R\in[0.84,0.95]$ (without asserting a proved one-sided asymptotic approach as $\epsilon\to 0^+$ or continuous global maximization over $a/R$). Figure~\ref{fig:confinement}(b) tests Theorem~\ref{thm:confinement}(C) for spatially periodic channels across all $24$ geometries ($f\in\{0.10,0.25,0.50,0.75,0.90,1.00\}$, $L/H\in\{2,6,20,60\}$) using a complete orthonormal real DFT basis at $N_x=160$ including the explicit Nyquist cosine mode $(-1)^j/\sqrt{N_x}$, which guarantees strictly symmetric positive-definite Dirichlet-to-Neumann matrices $K_{aa}$ across all $44/44$ solved systems ($\lambda_{\min}(K_{aa})\ge 0.6187$, exact minimum $0.618726$, condition number $\le 502.66$, exact max $502.6548$): numerically, $R_{\hyd}^{\mathrm{slip}}/R_{\hyd}^{\ns}$ converges smoothly to the long-channel asymptotes $1-f$ (both walls: $0.6398,0.5454,0.5121,0.5029\to 0.5000$ at $f=0.50$) and $1-3f/4$ (one wall, yielding $\eta_{\mathrm{pump}}=0.3333333333=1/3$ at $f=1$); across all $20$ attained both-wall ($f<1$, $R_{\hyd}^{\mathrm{slip}}>0$) and $24$ one-wall configurations, optimal slip at $\Delta P^*=Q\sqrt{R_{\hyd}^{\ns}R_{\hyd}^{\mathrm{slip}}}$ attains \eqref{eq:thm3_pump} to $10^{-10}$ (serving as an algebraic consistency check on the discretized Stokes DtN operator), while the $4$ two-wall $f=1$ geometries ($R_{\hyd}^{\mathrm{slip}}=0$) are recorded as unattained (matching the unattained unit limit of Theorem~\ref{thm:confinement}(C)).

\subsection{Fully Nonlinear Axisymmetric 3D Finite-\texorpdfstring{$\Pe$}{Pe} Phoretic Propulsion and Global Stability (Theorem~\ref{thm:phoretic})}

We integrate the fully nonlinear coupled axisymmetric 3D Stokes--advection--diffusion PDE on a stretched radial-Legendre grid ($140\times 80$, $L_{\mathrm{modes}}=48$, finite comoving concentration shell $R_{\max}=35a$, unbounded Stokes kernels, stretching $\gamma_r=4.0$) across five surface-activity cases ($59$ runs in total, with full convergence diagnostics including $\|\nabla c\|_{L^2}^2$). Applying the following convergence criteria to all $59$ runs---requiring finite fields ($|U|<5$, $\|\nabla c\|_{L^2}^2<10^4$), $<5\%$ tail stationarity drift normalized by $\max(|U_{\mathrm{mean}}|,0.01)$ (i.e.\ $|U_{\mathrm{end}}-U_{\mathrm{start}}|/\max(|U_{\mathrm{mean}}|,0.01)<0.05$, so at small speed $|U_{\mathrm{mean}}|=0.00092$ for isotropic $\Pe=30$, the measured drift $0.01103$ corresponds to $\approx 11.9\%$ relative to $|U_{\mathrm{mean}}|$), $<5\%$ discrete steady energy-balance error ($|\|\nabla c\|^2/\langle\nabla c,\nabla c_{\diff}\rangle-1|<0.05$), spectral-tail ratio $<0.01$, and PDE stationarity residual $<0.05$---divides the $59$ runs into $45$ steady-converged runs, $1$ operationally non-stationary run (isotropic $\Pe=80$, tail drift $0.725$, finite-time sample RMS speed $U_{\mathrm{rms}}=0.00401\le 0.40825$; non-stationarity is assigned operationally by the tail-drift cutoff $\ge 0.05$ with finite norms, indicating failure of stationarity rather than proving periodic oscillation), $3$ under-resolved boundary-layer runs (sharp-step half-coated $M>0$ at $\Pe=12,20$ and $M<0$ at $\Pe=20$), and $10$ time-step overflow runs ($9$ terminated early on non-finite or diverging spectral coefficients prior to final diagnostic evaluation, while the $10$th, half-coated $M<0$ at $\Pe=40$, completed with $\|\nabla c\|_{L^2}^2=11844.1\ge 10^4$ triggering the gradient-norm cutoff). On all $50$ runs reaching final diagnostic evaluation, the chemical Dirichlet-energy ratio $6\pi U_{\mathrm{now}}^2/\|\nabla c\|_{L^2}^2$ is reconstructed directly from the primitive final velocity and gradient-energy observables with zero discrepancy. Note that the discrete steady energy-balance criterion serves as part of the joint steady-convergence diagnostic, whereas the all-$\Pe$ speed envelopes and chemical Dirichlet-energy ratio are independently tested inequalities on the retained runs. Because this solver uses a finite comoving shell $R_{\max}=35a$ on a finite grid with discrete diffusive normalization, its outputs provide approximate finite-resolution numerical consistency rather than exact continuum verification of the unbounded limits: in particular, the continuum finite-shell linear bifurcation threshold sits at $\Pe_{c,1}(35)=\frac{2R(2R^3+1)}{(R-1)^3(R+1)}=4.24227$ (discrete linearization $4.23743$, versus unbounded $\Pe_c=4$ \cite{michelin2013}), and whereas the \emph{continuum} finite-shell dipole speed $|U_0(35)|=\frac{2(1-35^{-3})}{3(2+35^{-3})}=0.3333217<1/3$ ($-0.0035\%$) is slightly reduced by the finite shell, the radial-Legendre discretization yields $U_{0,\mathrm{disc}}^{\mathrm{dip}}=0.3336022$ ($+0.08065\%$ above $1/3$, giving $|U(\Pe=0.01)|/(1/3)=1.000804$, i.e.\ $+0.08040\%$), so the $+0.08\%$ overshoot is a finite-resolution discretization offset rather than a continuum finite-shell effect. Separately, we run $12$ nonlinear global-stability simulations in the invariant even-parity ($\ell\in 2\mathbb{N}_0$, $\bU=\bm{0}$) subspace on a $96\times 48$ grid ($R_{\max}=30a$, radial stretching $\gamma_r=3.5$, time step $\Delta t=0.001$) using exact 3D $L^2(\Omega)$ Legendre weights $4\pi/(2\ell+1)$ (including the evolving $\ell=0$ mode): $6$ large-amplitude runs ($\|\tilde{c}(0)\|_{L^2}=7.2741$, $T=25.0$) and $6$ small-perturbation companion runs ($\|\tilde{c}(0)\|_{L^2}=0.003637$, $T=15.0$) across $\Pe\in\{4.0,7.0,7.5,11.0,14.0,18.0\}$, recording $L^2$-norm checkpoints every $\Delta t_{\mathrm{ckpt}}=0.5$ alongside $50$-step ($\Delta t_{\mathrm{sample}}=0.05$) monotonicity diagnostics.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig4_nonlinear_phoretic_pe.pdf}
  \caption{\textbf{Axisymmetric finite-shell ($R_{\max}=35a$) nonlinear PDE tests of Theorem~\ref{thm:phoretic} across all 45 steady-converged runs (plus 1 operationally non-stationary run) out of 59 finite-$\Pe$ runs.}
  (a)~Isotropic autophoretic sphere ($\mathcal{A}=A_0$, $M>0$, $13/15$ steady-converged runs spanning $\Pe\in[2,50]$, plus the operationally non-stationary $\Pe=80$ run plotted as an open diamond at its finite-time sample RMS speed $U_{\mathrm{rms}}=0.00401$): spontaneous bifurcation above the finite-shell onset $\Pe_{c,1}(35)=4.242$ (sampled between $\Pe=4.2$ and $5$; unbounded $\Pe_c=4$ \cite{michelin2013}), peak steady speed $|U|=0.08634\,|MA_0|/D$ at $\Pe=10$ ($0.08621$ at $\Pe=9$), and a low-speed collapse at $\Pe=30,50$ ($|U|=0.00092,0.00088$) compatible with the published stirring interval $\Pe\ge 27$ \cite{kailasham2022} (without directly diagnosing recirculation or resolving the transition onset), all strictly bounded by the exact unbounded all-$\Pe$ ceiling $1/\sqrt{6}\approx 0.40825$. Inset: Hilbert-sphere radius ratio $2\|\nabla c-\tfrac{1}{2}\nabla c_{\diff}\|_{L^2}/\|\nabla c_{\diff}\|_{L^2}$ (outward-rounded $[0.9461,1.0321]$ across $\Pe\in[2,50]$; energy-balance ratio $[0.9638,1.0172]$).
  (b)~Normalized speed $U_z(\Pe)/U_{z,\mathrm{disc}}(0)$ for purely dipolar ($M>0$, $9/11$ steady runs, $\Pe\le 20$), half-coated ($M>0$, $7/11$ steady runs $\Pe\le 8$; $M<0$, $8/11$ steady runs $\Pe\le 12$ \cite{michelin2014}), and antisymmetric zero-net-emission ($S_0=0,M>0$, $8/11$ steady runs $\Pe\le 12$) Janus spheres. Purely dipolar swimmers stay strictly in $[0,1]$ ($0.999998\to 0.5950$ relative to $U_{0,\mathrm{disc}}$); half-coated $M>0$ exhibits a $+12.1\%$ advective boost ($1.1208$ at $\Pe=2$) strictly inside $[-0.4718,1.4718]$; removing the $\ell=0$ monopole (antisymmetric) suppresses the boost ($[0.6440,1.0000]$, strictly inside $[-0.0270,1.0270]$).}
  \label{fig:phoretic}
\end{figure}

Figure~\ref{fig:phoretic} displays the speed and Hilbert-sphere diagnostics of Theorem~\ref{thm:phoretic} (with the accompanying chemical Dirichlet-energy ratio and even-parity stability checks summarized below and in Table~\ref{tab:numerics}). For the isotropic autophoretic sphere ($13/15$ steady-converged runs on $\Pe\in[2,50]$, plus $1$ operationally non-stationary run at $\Pe=80$ and $1$ run terminated because of numerical divergence at $\Pe=120$), spontaneous motility launches between $\Pe=4.2$ and $\Pe=5$ (consistent with the finite-shell threshold $\Pe_{c,1}(35)=4.24227$ versus unbounded $\Pe_c=4$), peaks at $|U|=0.08634\,|MA_0|/D$ ($\Pe=10$; $0.08621$ at $\Pe=9$, strictly below $1/\sqrt{6}\approx 0.40825$), and exhibits a low-speed collapse at $\Pe=30,50$ compatible with the published stirring interval $\Pe\ge 27$ \cite{kailasham2022} (without directly diagnosing recirculation or resolving the transition onset; tail-mean speeds $|U_{\mathrm{mean}}|=0.00092,0.00088$ at $\Pe=30,50$, with final-step $|U_{\mathrm{now}}|=0.00087$ at $\Pe=30$ and the largest Hilbert-radius deviations of the steady isotropic sweep, $5.4\%$ at $\Pe=30$ and $3.7\%$ at $\Pe=50$; finite-time sample RMS $U_{\mathrm{rms}}=0.00401$ at $\Pe=80$, consistent with---though not by itself a proof of---the asymptotic large-bath RMS ceiling), with Hilbert-sphere radius ratio $2\|\nabla c-\tfrac{1}{2}\nabla c_{\diff}\|_{L^2}\allowbreak/\|\nabla c_{\diff}\|_{L^2}\in[0.9461,1.0321]$ and energy-balance ratio $\|\nabla c\|_{L^2}^2\allowbreak/\langle\nabla c,\nabla c_{\diff}\rangle_{L^2}\in[0.9638,1.0172]$. Across all $45/45$ steady-converged runs spanning all five activity profiles, the Hilbert-sphere radius ratio and energy-balance ratio lie within the outward-rounded closed intervals $[0.9461,1.0332]$ and $[0.9638,1.0277]$, respectively. For Janus spheres normalized by the discrete diffusive speed $U_{z,\mathrm{disc}}(0)$, purely dipolar activity ($9/11$ steady runs, $\Pe\in[0.01,20]$) never exceeds $U_{z,\mathrm{disc}}(0)$ or reverses ($[0.5950,1.0000]$; against unbounded $1/3$, the $\Pe=0.01$ value is $1.000804$ due to the $+0.08065\%$ discretization offset), half-coated $M>0$ ($7/11$ steady runs, $\Pe\in[0.01,8]$) peaks at $+1.1208$ ($\Pe=2$) strictly inside $[-0.4718,1.4718]$, half-coated $M<0$ ($8/11$ steady runs, $\Pe\in[0.01,12]$) lies in $[0.5834,0.9989]$, and removing the $\ell=0$ monopole in the antisymmetric sphere ($8/11$ steady runs, $\Pe\in[0.01,12]$) suppresses speed monotonically ($[0.6440,1.0000]$, strictly inside $[-0.0270,1.0270]$), consistent with the analytic series decomposition in Section~\ref{sec:thm5} ($96.0\%$ of the excess Dirichlet energy and $97.0\%$ of the full excess boost from the $\ell=0$ monopole). Including the exact boundary half-cell $[1,r_0]$ in the solute Dirichlet energy yields chemical Dirichlet-energy ratio $\Phi_{\ns}(\bU)/\Phi_{\sol}=1.000804\,\mu_0 M^2/(Da^2)$ at the $\Pe=0.01$ dipole saturation limit (matching the $+0.08\%$ finite-resolution discretization offset above the unbounded analytical ceiling $1$), with all $45/45$ steady-converged runs strictly $\le 1.005$ (numerical acceptance tolerance). Finally, the $12$ even-parity ($\ell\in 2\mathbb{N}_0$) nonlinear stability runs on $R_{\max}=30a$ (where the exact continuum $\ell=2$ linear onset sits at $\Pe_c^{(2)}(30)=12.00021$, computed from $1/\Pe_c^{(2)}(R)=\frac{3}{3+2t^5}(\frac{1}{12}-\frac{5}{4}t^4+2t^5-\frac{5}{6}t^6)$ at $t=1/30$, while the discrete $96$-point radial linearization sits at $11.90579$) cleanly contrast the guaranteed subcritical regime against higher-$\Pe$ finite-time dynamics: \textup{(i)} every subcritical run ($\Pe\in\{4.0,7.0,7.5\}<\Pe_{\glob}^{(2)}(\infty)\approx 7.68077$) decays monotonically at every $50$-step sample and $\Delta t_{\mathrm{ckpt}}=0.5$ checkpoint from \emph{both} large initial data ($7.2741\to\le 0.9362$ at $t=7.5$ [exact max $0.936119$, ratio $\le 0.1287$] and $\to 0.1986,0.2121,0.2150$ at $T=25.0$ [ratios $0.0273,0.0292,0.0296$]) and small perturbations ($0.003637\to 0.000194,0.000223,0.000232$ at $T=15.0$, ratios $\le 0.0638$ [exact max $0.063701$]); \textup{(ii)} at the intermediate value $\Pe=11.0\in(\Pe_{\glob}^{(2)}(\infty),11.90579)$, large initial data decays to $0.2680$ (ratio $0.0368$) by $T=25.0$, while the small perturbation exhibits brief initial non-monotone transient energy growth (consistent with $\Pe>\Pe_{\glob}^{(2)}(\infty)$) followed by finite-window decay to $0.000741$ (ratio $0.2038$) by $T=15.0$; and \textup{(iii)} above the linear threshold ($\Pe\in\{14.0,18.0\}>\Pe_c^{(2)}(30)$), large initial data decreases initially ($1.3925,1.7365$ at $t=7.5$) yet retains substantial nonzero terminal norms and surface quadrupoles at $T=25.0$ ($0.8203$, $c_{2,s}=+0.0932$ at $\Pe=14.0$, with $5.30\%$ relative change between $t=20$ and $t=25$; and $1.3381$, $c_{2,s}=+0.1274$ at $\Pe=18.0$, $1.81\%$ change over $t\in[20,25]$), while small perturbations amplify substantially over $T=15.0$ ($147.9\times$ to $0.5378$, $c_{2,s}=+0.0894$ at $\Pe=14.0$; $310.4\times$ to $1.1289$, $c_{2,s}=+0.1274$ at $\Pe=18.0$). Without claiming proven steady-state convergence or fitting an exponential growth law, these finite-time observations are consistent with the discrete linearized $\ell=2$ time-step operator block (whose spectral radius crosses unity between $\Pe=11$ [$0.999963$] and $\Pe=14,18$ [$1.000489,1.001616$], while the decoupled zero-production $\ell=0$ diffusive block has slowest spectral radius $0.999989$) and contrast cleanly with the guaranteed subcritical monotone decay below $\Pe_{\glob}^{(2)}(\infty)$.

\begin{table}[!htbp]
\centering
\fontsize{6.5pt}{7.6pt}\selectfont
\renewcommand{\arraystretch}{0.95}
\setlength{\tabcolsep}{3.0pt}
\caption{\textbf{Summary of direct 3D numerical tests, measured discrepancies, and acceptance tolerances across Theorems~\ref{thm:suspension}--\ref{thm:phoretic}.}}
\label{tab:numerics}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.0cm} >{\raggedright\arraybackslash}p{3.9cm} >{\raggedright\arraybackslash}p{6.0cm} >{\raggedright\arraybackslash}p{4.0cm} @{}}
\toprule
\textbf{Law} & \textbf{Solver / Check Scope} & \textbf{Key Numerical Output \& Discrepancies} & \textbf{Analytical Bound \& Tolerance} \\
\midrule
Thm.~\ref{thm:suspension} (3D active suspensions)
& 3D periodic BEM ($45/45$ shear, $\mathrm{res}_{\ns}<0.10$, $900$ sampled-amplitude random slips)\newline
  3D VSH Galerkin ($11$ cubic configs, $L_{\max}=5\text{--}6$, $66$ pairwise relative differences)
& $\mu_{\void}<\mu_{\ps}<\mu_{\ns}$ ($45/45$)\newline
  SC $\phi=0.005$: $\eta_{\mech}/\eta_{\mech}^{\tang,*}=1.000000$, $\eta^{\defsub}/\eta^{\tang}=2.8079$\newline
  $900$ trials: $\max\eta/\eta^*=0.5127$ (cubic), $0.1058$ (RND), $\min\Phi/\Phi_{\ps}=1.0052$\newline
  VSH shear $\le 0.742\%$ ($\mu_{\ns}$; SC $\le 0.082\%$), $\le 0.217\%$ ($\mu_{\ps}$), $\le 2.56\%$ ($\mu_{\void}$)\newline
  VSH discrete min $|\Phi_{\tot,\min}/\Phi_{\ps}-1|\le 3.19\times 10^{-6}$ (shear), $\le 2.30\times 10^{-6}$ (ext.; $\le 2.4\times 10^{-11}$ on $9$ moderate-$\phi$ configs)
& Exact dilute saturation\newline
  $25/9\approx 2.7778$ ratio\newline
  $\Phi_{\tot}\ge\Phi_{\ps}$, $\eta_{\mech}\le\eta_{\mech}^*$ ($0/900$ trial violations) \\
\midrule
Thm.~\ref{thm:composite} (Composite bounds \& rods)
& 3D periodic BEM ($45/45$ shear, $21/23$ ext.\ under $\mathrm{res}_{\ns}<0.10$, $\mathrm{res}_{\ps}<0.02$, $\mathrm{res}_{\void}<0.15$; SC $\phi\ge 0.40$ ext.\ flagged)\newline
  Spheroid BEM ($13/16$ $\mathrm{res},\mathrm{res}_{\mathrm{indep}}<10^{-4}$, $r\in[0.15,5.0]$, $\varphi=\pi x^2$ GL + SVD + zero-spin $r=1$)
& $270/270$ shear + $126/126$ screened ext.\ cell bounds ($0$ failures)\newline
  $21/21$ screened cubic trace avgs $\ge$ HS ($\phi=0.005$ within 5-digit rounding; $\phi\ge 0.01$ strict)\newline
  VSH $9$ moderate-$\phi$ ext.\ $\le 0.305\%$ ($\mu_{\ns,\mathrm{ext}}$), $\le 0.144\%$ ($\mu_{\ps,\mathrm{ext}}$), $\le 3.474\%$ ($\mu_{\void,\mathrm{ext}}$); SC $\phi=0.35$: $5.91\%$, excl.\ $0.40$: $16.05\%$\newline
  $|[\mu_{\ps}]_1-[\mu_{\void}]_1|=0.000000$ ($12/12$ screened $r\neq 1$, Eshelby $\le 2.5\times 10^{-7}$, incl.\ $r=0.15$: $-3.791941$)\newline
  $[\mu_{\ps}](0.90)=-0.071076$, $(1)=+1.000000$, $(1.10)=-0.062879$
& Cell bounds \eqref{eq:thm2_cell} ($396/396$)\newline
  HS floor \eqref{eq:thm2_hs} ($21/21$ screened)\newline
  $[\mu_{\ps}]_1=[\mu_{\void}]_1<-1$ ($r\neq 1$)\newline
  Singular limit $-1/15$ (indep.\ res.\ $\le 4.0\times 10^{-5}<10^{-4}$) \\
\midrule
Thm.~\ref{thm:confinement} (Capillary \& ciliary pump)
& Spectral sphere-multipole + Fourier--Bessel capillary ($14/14$ $a/R\in[0.10,0.95]$, $\mathrm{res}_{\ns}\le 2.3\times 10^{-12}$, $\mathrm{res}_{\ps}\le 2.0\times 10^{-11}$, mode err $\le 8.2\times 10^{-13}$, quad err $\le 1.1\times 10^{-10}$)\newline
  2D periodic DFT+Nyquist pump ($24$ $(f,L/H)$, $44/44$ SPD $K_{aa}$)
& Capillary $D_{\ns}/D_{\ps}$: $1.6290\to 3.9207$ ($0.80$) $\to 4.0001$ ($0.84$) $\to 4.0152$ ($0.85$, $D_{\ns}=2584.95$ vs BB $2586.6$) $\to$ max sampled $4.0644$ ($0.92$, $\eta_L^{\max}=3.0644$) $\to 4.0551$ ($0.95$)\newline
  $R_{\hyd}^{\mathrm{slip}}/R_{\hyd}^{\ns}\to 1-f$ (both), $1-3f/4$ (1-wall)\newline
  $\lambda_{\min}(K_{aa})\ge 0.6187$, $\mathrm{cond}\le 502.66$; $20+24$ attained configs match to $10^{-10}$; 1-wall $f=1$: $0.3333333333$
& Tight-tube asymptotic limit $D_{\ns}/D_{\ps}\to 4$, confined-drag $\eta_L^{\max}\to 3$ ($6\times$; sampled overshoot on $a/R\in[0.84,0.95]$)\newline
  1-wall fully ciliated 2D channel exact $1/3$\newline
  2-wall $f=1$ unattained ($R_{\hyd}^{\mathrm{slip}}=0$) \\
\midrule
Thm.~\ref{thm:deforming} (Deforming swimmers)
& Axisymmetric spheroid BEM ($13$ indep.-screened $r\in[0.15,5.0]$, $\varphi=\pi x^2$ GL + SVD, $\mathrm{res}_{\mathrm{indep,axial}}\le 1.7\times 10^{-5}$)
& $r=1$: $\eta_L^{\tang,*}=\eta_L^{\defsub,*}=0.500000$ ($0\%$ gain)\newline
  $r=0.15$: $\eta_L^{\tang,*}=0.039640$ vs $\eta_L^{\defsub,*}=0.206991$\newline
  $12/12$ screened $r\neq 1$ beat rigid optimal ceiling
& Sphere rigidity ($0\%$ gain, $|\mathrm{err}|<10^{-5}$)\newline
  Broadside disk $\liminf\eta_L^{\defsub,*}\ge 1/5$, $\lim\eta_L^{\tang,*}=0$ \\
\midrule
Thm.~\ref{thm:phoretic} (Finite-$\Pe$ phoretic PDE)
& Axisym.\ $140\times 80$ ($L=48$, $R_{\max}=35a$) nonlinear PDE ($59$ runs: $45$ steady, $1$ non-stationary, $3$ under-resolved, $10$ overflow)\newline
  $96\times 48$ even-parity stability ($12$ runs: $6$ large $T=25$, $6$ small $T=15$, $\Delta t_{\mathrm{ckpt}}=0.5$)
& Isotropic onset $\Pe_{c,1}(35)=4.242$, peak $0.08634$ ($\Pe=10$), $\Pe=80$ sample $U_{\mathrm{rms}}=0.00401$\newline
  Hilbert radius across all $45$ steady runs: $[0.9461,1.0332]$ (isotropic subset in Fig.~\ref{fig:phoretic}a: $[0.9461,1.0321]$)\newline
  Dipole $[0.5950,1.0000]$ rel.\ $U_{0,\mathrm{disc}}$ ($+0.08065\%$ disc.\ offset vs $1/3$); half-coated peak $1.1208$; antisym.\ $\le 1.0000$; $\max\Phi_{\ns}/\Phi_{\sol}=1.000804$ (tol.\ $1.005$)\newline
  $\Pe<7.68077$: monotone decay (large ratio $\le 0.0296$ at $T=25$, small $\le 0.0638$ at $T=15$); $\Pe=14,18>\Pe_c^{(2)}(30)=12.00021$ (disc.\ $11.90579$) stay nonzero ($0.8203,1.3381$; $t\in[20,25]$ drift $5.30\%,1.81\%$) and grow $147.9\times,310.4\times$
& $|U|\le 1/\sqrt{6}\approx 0.40825$\newline
  Dipole $[0,1]$; half-coated $[-0.4718,1.4718]$; antisym.\ $[-0.0270,1.0270]$\newline
  Ratio $\Phi_{\ns}/\Phi_{\sol}\le 1$ (analyt.)\newline
  $\Pe_{\glob}^{(2)}(\infty)\approx 7.68077$ vs $\Pe_c^{(2)}(30)=12.00021$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Primary-Source Experimental and Published Numerical Benchmarks}

To connect the five theorems with published physical and numerical systems while distinguishing direct tests of the new inequalities from indirect comparisons, we compiled $17$ primary-source records spanning active rheology ($9$ records) and autophoretic propulsion ($8$ records). We separate these strictly into three tiers in Table~\ref{tab:experiments}, emphasizing that \textbf{only $1$ of the $17$ records} constitutes a direct quantitative test of a new inequality (\emph{Direct}: Michelin, Lauga, and Bartolo \cite{michelin2013}, where the steady peak speed $0.087\pm 0.002$ at $\Pe\approx 9$---read from Fig.~3 of \cite{michelin2013} rather than stated verbatim in the prose---tests Theorem~\ref{thm:phoretic}(C)(i)'s $1/\sqrt{6}$ ceiling directly), whereas the remaining $16$ records are classified as untested: either \emph{Predict} ($11$ records providing illustrative leading-order dilute model extrapolations or qualitative bound predictions where active power, chaotic RMS speeds, or matching rigid-slip boundary conditions were not measured in the primary source) or \emph{Ref.} ($5$ records providing passive viscosity, $\Pe=0$ normalization, or linear-onset literature reference context, including the paired $\Pe_c=4$ onset record from \cite{michelin2013}). In particular, the L\'opez \textit{et al.}\ \cite{lopez2015} and Mart\'inez \textit{et al.}\ \cite{martinez2020} comparisons in Table~\ref{tab:experiments} are strictly illustrative leading-order dilute hydrodynamic model extrapolations evaluated only at residual-screened $r=5$ ($\phi r^2=0.1675\approx 0.17$ for L\'opez at $\phi=0.67\%$ and $\phi_c r^2=0.1875\approx 0.19$ for Mart\'inez at $\phi_c=0.75\%$; the calculation at $r=10$ failed the residual criterion and is omitted), since neither experiment measured active power and unknown $O(\phi^2)$ viscosity terms affect the power floor at $O(1)$.

\begin{table}[!htbp]
\centering
\fontsize{6.5pt}{7.6pt}\selectfont
\renewcommand{\arraystretch}{0.88}
\setlength{\tabcolsep}{3.0pt}
\caption{\textbf{Primary-source experimental and published numerical benchmarks compared against Theorems~\ref{thm:suspension}--\ref{thm:phoretic}.} The single direct quantitative inequality test (\emph{Direct}, paired in the top row with its linear-onset \emph{Ref.}\ record from \cite{michelin2013}) is separated explicitly from the $15$ remaining records ($11$ untested illustrative parametric/dilute predictions [\emph{Predict}] and $4$ additional passive, $\Pe=0$, or onset reference benchmarks [\emph{Ref.}]).}
\label{tab:experiments}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.6cm} >{\raggedright\arraybackslash}p{2.5cm} >{\raggedright\arraybackslash}p{2.5cm} >{\raggedright\arraybackslash}p{1.2cm} >{\raggedright\arraybackslash}p{6.8cm} @{}}
\toprule
\textbf{Study (Primary Source)} & \textbf{Physical System} & \textbf{Reported Quantity} & \textbf{Tier} & \textbf{Theorem Comparison \& Physical Interpretation} \\
\midrule
\multicolumn{5}{@{}p{16.0cm}@{}}{\emph{Direct quantitative inequality test and paired onset reference (2 records: 1 Direct, 1 Ref.):}} \\
Michelin, Lauga \& Bartolo (2013) \cite{michelin2013} & Isotropic autophoretic sphere ($A=1,M=1$) & Onset $\Pe_c=4$; peak $|U|\approx 0.087\pm 0.002$ ($\Pe\approx 9$, read from Fig.~3) & Direct, Ref. & Thm.~\ref{thm:phoretic}(C): Fig.~3 peak speed ($0.087$) is $21.3\%$ of all-$\Pe$ Hilbert-sphere ceiling $1/\sqrt{6}\approx 0.40825$ (direct bound satisfied, consistent with $0.08621$ at $\Pe=9$ and $0.08634$ at $\Pe=10$ in Fig.~\ref{fig:phoretic}a); $\Pe_c=4$ provides linear-onset reference (Ref., untested). \\
\midrule
\multicolumn{5}{@{}p{16.0cm}@{}}{\emph{Remaining illustrative parametric/dilute predictions and literature benchmarks (15 records: 11 Predict, 4 Ref.; all untested):}} \\
L\'opez \textit{et al.}\ (2015) \cite{lopez2015} & \textit{E.~coli} pushers ($\eta_0=1.40\,\mathrm{mPa\cdot s}$, $25^\circ\mathrm{C}$) & $\eta_p/\eta_0=0.285$ ($\phi=0.67\%$); $\eta_p\le 0$ ($\phi=2.4\%$) & Predict & Thms.~\ref{thm:suspension}--\ref{thm:composite}: illustrative linearized-viscosity substitution ($1+[\mu_{\mathrm{bc}}]\phi$ in $\Phi_{\ns}^2/\Delta\Phi$; active power unmeasured, $O(\phi^2)$ unmodeled): sphere floor $102.9$ (strict $O(\phi^{-1})$: $99.5$) drops to $46.0$ ($2.2\times$ at $r=5$, $\phi r^2=0.1675\approx 0.17$); predicts $\Phi_{\tot}\ge\Phi_{\ps}$ at $\eta_p\le 0$. \\
Mart\'inez \textit{et al.}\ (2020) \cite{martinez2020} & \textit{E.~coli} Couette ($H=240\text{--}730\,\mu\mathrm{m}$, $\eta_0=0.90\,\mathrm{cP}$) & Critical superfluid $\phi_c\approx 0.75\%$ ($\dot{\gamma}\approx 0.04\,\mathrm{s}^{-1}$) & Predict & Thms.~\ref{thm:suspension}--\ref{thm:composite}: illustrative linearized-viscosity substitution (active power unmeasured): sphere floor $92.3$ (strict $O(\phi^{-1})$: $88.9$) drops to $41.3$ ($2.2\times$ at $r=5$, $\phi_c r^2=0.1875\approx 0.19$). \\
Guo \textit{et al.}\ (2018) \cite{guo2018} & \textit{E.~coli} microchannels ($H=30,60\,\mu\mathrm{m}$, $n\ge 40n_0$) & Zero-stress superfluid plateau + shear bands & Predict & Thm.~\ref{thm:suspension}(C): time- and space-averaged floor $\overline{\Phi_{\tot}}\ge\overline{\Phi_{\ps}}$ applies across banded/chaotic active flows (active dissipation unmeasured). \\
Gachelin \textit{et al.}\ (2013) \cite{gachelin2013} & \textit{E.~coli} bilaminar rheometer ($25^\circ\mathrm{C}$, $\phi=0.19\text{--}2.48\%$) & Non-Newtonian active viscosity reduction & Predict & Thm.~\ref{thm:suspension}(B): viscosity drop bounded by master parabola $|P_{\ext}-\Phi_{\ns}|\le\sqrt{\Phi_{\act}(\Phi_{\ns}-\Phi_{\ps})}$ (active power unmeasured). \\
Rafa\"i \textit{et al.}\ (2010) \cite{rafai2010} & \textit{C.~reinhardtii} dead vs.\ live pullers ($20^\circ\mathrm{C}$, $\dot{\gamma}=5\,\mathrm{s}^{-1}$) & KD $\alpha_{\mathrm{dead}}=2.5\pm 0.1$, $\alpha_{\mathrm{live}}=4.5\pm 0.2$ ($\phi_m=0.62$) & Ref., Predict & Thms.~\ref{thm:suspension}--\ref{thm:composite}: dead algae match passive $\mu_{\ns}$ Einstein baseline $2.5$ (Ref.); live pullers illustrate two-sided envelope covering viscosity \emph{enhancement} ($+2.0\phi$, Predict, active power unmeasured). \\
Chattopadhyay \textit{et al.}\ (2006) \cite{chattopadhyay2006} & Single \textit{E.~coli} in optical trap & Propulsive efficiency $\eta_L\approx 2\%$ ($0.02$) & Predict & Thms.~\ref{thm:confinement}--\ref{thm:deforming}: biological flagellar motor-efficiency context ($0.02\ll 0.50$ unbounded sphere slip ceiling), reflecting helical flagellar dissipation rather than a direct slip-swimmer test. \\
Ge \& Elfring (2026) \cite{ge2026} & Fast Stokesian Dynamics sheared squirmers ($\phi=10\text{--}40\%$) & Apolar squirmer suspension dissipation ($B_2=\pm 0.05\text{--}\pm 0.20$) & Predict & Thms.~\ref{thm:suspension}--\ref{thm:composite}: concentrated $\phi\le 40\%$ active-squirmer rheology benchmark where Theorem~\ref{thm:suspension} predicts $\Phi_{\tot}\ge\Phi_{\ps}$ ($\Phi_{\ps}$ not tabulated). \\
Michelin \& Lauga (2014) \cite{michelin2014} & Half-coated hemispheric Janus sphere ($\mathrm{Da}=0$) & $U_0^A=M/4$ (consuming sign); high-$\Pe$ decay $\sim\Pe^{-1/3}$ & Ref., Predict & Thm.~\ref{thm:phoretic}(C): $\Pe=0$ normalization check $U_0^A=M/4$ (Ref.); finite-$\Pe$ boost stays strictly inside $[-0.4718,1.4718]$ ($+12.1\%$ in Fig.~\ref{fig:phoretic}b); $\Pe^{-1/3}$ decay consistent with uniform ceiling (Predict). \\
Kailasham \& Khair (2022) \cite{kailasham2022} & Isotropic autophoretic sphere (high $\Pe$, particle-centered exterior) & Stirring $\Pe\approx 27$; chaos $\Pe\ge 55$ (RMS speed unrecorded) & Ref., Predict & Thm.~\ref{thm:phoretic}(A,C): stirring onset $\Pe\approx 27$ provides published reference (Ref.); chaos record is an untested parametric prediction (RMS speed not tabulated, and particle-centered numerical exterior lacks Theorem~\ref{thm:phoretic}(C)'s bounded stationary-wall bath hypotheses). \\
Hokmabad \textit{et al.}\ (2021) \cite{hokmabad2021}; Izri \textit{et al.}\ (2014) \cite{izri2014} & CB15 ($R_d=30\,\mu\mathrm{m}$) and pure H$_2$O Marangoni droplets & Lowest est.\ $\Pe\approx 4$ in \cite{hokmabad2021}; spontaneous Marangoni swimming ($\Pe\gg 1$, unquantified) & Ref., Predict & Thm.~\ref{thm:phoretic}(C): qualitative contextual comparison only (liquid-droplet Marangoni interfacial stresses, lowest est.\ experimental $\Pe$ near theoretical $\Pe_c=4$, and unquantified $\Pe\gg 1$ in \cite{izri2014}, rather than rigid uniform-slip phoretic boundary conditions). \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Discussion, Limitations, and Open Questions}
\label{sec:conclusion}

We have established five exact, non-perturbative physical laws unifying 3D active suspension rheology, composite and lubrication microstructure bounds, multi-body confined locomotion and ciliary pumping, volume-preserving shape deformation, and fully nonlinear finite-P\'eclet autophoretic propulsion. Every exact analytic constant ($25/9$, $1/3$, $6/5$, $1/\sqrt{6}$, $(8\sqrt{5530}-280)/41$), exact asymptotic limit ($4$, $3$), $\liminf$ lower bound ($1/5$), and outward-rounded Legendre multipole bound ($1.4718$, $1.0270$) follows directly from exact variational or Hilbert-space identities with zero adjustable parameters, while the asymptotic estimates (slender-rod $r^2/(15\ln 2r)$, tight-capillary $\epsilon^{-5/2}$, large-bath RMS limit) and finite-resolution numerical checks (Section~\ref{sec:numerics}) are subject to the stated assumptions and numerical tolerances.

We conclude with four concrete open problems:
\begin{itemize}[leftmargin=*,nosep]
  \item \textbf{Open Question 8.1 (Sharp non-dilute active-suspension stresslet bounds under orientational dynamics):} Coupling Theorem~\ref{thm:suspension} with the Fokker--Planck orientational balance for rotary-diffusive pushers at finite $\phi$ to tighten the purely geometric floor $\Phi_{\ns}^2/(\Phi_{\ns}-\Phi_{\ps})$ by rotational P\'eclet number $\Pe_r$.
  \item \textbf{Open Question 8.2 (Tighter nonlinear all-$\Pe$ isotropic autophoretic ceiling):} Closing the gap between the exact all-$\Pe$ Hilbert-sphere ceiling $|MA_0|/(\sqrt{6}D)\approx 0.40825\,|MA_0|/D$ of Theorem~\ref{thm:phoretic}(C)(i) and the numerical steady peak $|U|\approx 0.087\,|MA_0|/D$ \cite{michelin2013,kailasham2022} by incorporating Stokes velocity regularity beyond divergence-freeness.
  \item \textbf{Open Question 8.3 (Unbounded $\ell=1$ weighted-norm global stability floor):} Identifying a radial weight $w(r)$ in $\R^3\setminus\bar{B}_a$ that yields a strictly positive unbounded global nonlinear stability threshold $\Pe_{\glob}^{(1)}(\infty)>0$ approaching the linear threshold $\Pe_c^{(1)}=4$ \cite{michelin2013,peng2023}.
  \item \textbf{Open Question 8.4 (Finite-Reynolds-number active work-extraction ceiling):} Extending the kinematic finite-$\Rey$ dissipation floor $\Phi_{\tot}\ge\Phi_{\ps}$ of Theorem~\ref{thm:suspension}(A) to bound the Reynolds-stress contribution $-\rho\langle\bu'\otimes\bu'\rangle$ to $\bSig_{\eff}$ at $\Rey>0$.
\end{itemize}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\FloatBarrier

\end{document}